\documentclass[11pt]{article}

\usepackage[english]{babel}
\usepackage[T1]{fontenc}

\usepackage[
    letterpaper,
    top=3cm,
    bottom=3cm,
    left=2cm,
    right=2cm,
    marginparwidth=2cm
]{geometry}

\usepackage{amsmath}
\usepackage{amsfonts}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{mathrsfs}
\usepackage{calc}
\usepackage{accents}
\usepackage{float}
\usepackage[justification=centering]{caption}

\usepackage{titling}
\usepackage[
    colorlinks=true,
    hypertexnames=false,
    allcolors=black
]{hyperref}

\allowdisplaybreaks

\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{theorem*}{Theorem}

\newtheorem{remark}{Remark}[section]

\newtheorem{proposition}{Proposition}[section]
\newtheorem*{proposition*}{Proposition}

\usepackage[nameinlink]{cleveref}
\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}

\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}

\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}

\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}

\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}

\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}

\crefname{assumption}{assumption}{assumptions}
\Crefname{assumption}{Assumption}{Assumptions}

\newcommand{\tr}{\text{tr}}

\numberwithin{equation}{section}

\newcommand{\pp}{\partial}
\newcommand{\sn}[1]{\left\lVert #1\right\rVert}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\La}{\mathcal L}
\newcommand{\tf}{\mathrm{tf}}
\newcommand{\grad}{\nabla}
\newcommand{\bchi}{\underline\chi}
\newcommand{\bhe}{\underline\eta}
\newcommand{\angm}{\mathring\gamma}
\newcommand{\ga}{g_{\mathrm a}}
\newcommand{\cD}{\mathcal D}
\newcommand{\cN}{C_{\mathrm{in}}^+}
\newcommand{\Sig}{\Sigma}
\newcommand{\Breg}{\mathcal B}
\newcommand{\Vis}{\mathcal V}
\newcommand{\pT}{\mathcal S_T}

\title{Cosmic Censorship lives to see another day}
\hypersetup{pdftitle={Cosmic Censorship lives to see another day},pdfauthor={Prompted by Serban Cicortas using Astra 6.3}}
\author{Prompted by Serban Cicortas using Astra 6.3}
\date{\normalsize January 4, 2027}

\begin{document}

\maketitle

\vspace{-2em}

\begin{abstract}
    We study the instability to black hole formation of the naked singularity spacetimes constructed in \cite{I,II,III,IV} for the Einstein vacuum equations in $3+1$ dimensions. More precisely, for each of these spacetimes, we construct smooth perturbations of the spacelike initial data, arbitrarily small in $H^{S-3}\times H^{S-4}$, which give rise to spacetimes with a nonempty black hole region. Here $S$ is the large integer fixed in the OpenAI construction. In particular, for all the OpenAI examples considered here the perturbations can be taken arbitrarily small in $C^k$ with \mbox{$k=10^{10^{25}}$}. The proof relies on the blueshift instability discovered by Christodoulou \cite{ChrWCC}.
    \par\indent The result of \cite{I} on the failure of the Weak Cosmic Censorship conjecture \cite{Pen69} concerns an even smoother topology. \textbf{\boldmath Weak Cosmic Censorship remains open in the above $C^k$ topology.} More generally, identifying a suitable topology on the space of initial data is itself a fundamental part of the problem.
\end{abstract}

\begingroup
\linespread{0.91}\selectfont
\tableofcontents
\endgroup

\section{Introduction}\label{sec:introduction}

The Weak Cosmic Censorship conjecture (WCC), proposed by Penrose in \cite{Pen69}, states that for generic asymptotically flat initial data \emph{naked singularities} do not form. Roughly speaking, a singularity is said to be \emph{naked} if light signals sent from arbitrarily close to the singularity can reach future null infinity $\mathcal I^+$. A standard formulation of WCC requires that the maximal globally hyperbolic development of generic asymptotically flat initial data have complete future null infinity \cite{ChrIVP}.

In the remarkable recent work \cite{I,II,III,IV}, OpenAI constructed a family of stable naked singularity spacetimes satisfying the Einstein vacuum equations
\begin{equation}\label{vacuum equations}
    \Ric(g)=0
\end{equation}
in $3+1$ dimensions. More precisely, these spacetimes arise from a nonempty open set of smooth asymptotically flat initial data in a weighted Sobolev topology of \emph{very high regularity}. In each of these spacetimes future null infinity is incomplete. Thus, \emph{WCC is false in this topology}.

However, we show in the present work that \emph{each} of these naked singularity spacetimes is \emph{unstable to black hole formation} under arbitrarily small $C^k$ perturbations of the spacelike initial data, for
\[
                         k=10^{10^{25}}.
\]
Indeed, the perturbed spacetimes contain a closed trapped surface in the interior of the black hole region. We emphasize that both the original and the perturbed initial data are smooth and agree in a neighborhood of spatial infinity. The difference between the two results lies in the number of derivatives of the perturbation which we require to be small. In particular, \emph{Weak Cosmic Censorship remains open in the above $C^k$ topology}.

\medskip
\noindent\emph{On the formulation of Weak Cosmic Censorship.}
We point out that the statement of WCC does not specify a topology on the space of initial data. In fact, we believe that \emph{identifying a suitable topology is a fundamental part of the problem of Weak Cosmic Censorship}. Ideally, this choice should be motivated by physical considerations. See also \cite{Wald} for a discussion of the role of the dynamics of the Einstein equations in the choice of topology. In the absence of a good understanding of which topology is physically relevant, a natural mathematical problem is to find a reasonable class of initial data in which the initial value problem is well-posed and WCC holds.

The stability of this family in a topology of high regularity is a very interesting result in its own right. However, if these naked singularities are unstable in a class of initial data for which the problem is well-posed, their stability in a more regular topology does not disprove WCC in this class. Indeed, requiring smallness of more derivatives may exclude precisely the perturbations responsible for the instability. In the present problem, in view of the size of $k$ above, it seems particularly difficult to exclude our perturbations on the basis of regularity.

\medskip
\noindent\emph{The blueshift instability.}
The importance of the choice of topology was already apparent in the remarkable work of Christodoulou \cite{ChrWCC} on WCC for the spherically symmetric Einstein-scalar field system in $3+1$ dimensions. Having constructed examples of naked singularity spacetimes in \cite{Chr94}, Christodoulou discovered a general mechanism for the instability of naked singularities to black hole formation. This is a \emph{blueshift} effect along the past light cone of the singularity. An essential point in his proof was the choice of the low regularity class of absolutely continuous initial data, for which the local existence theory of \cite{ChrBV} applies. In particular, one could leave the solution in the entire interior of the past light cone unchanged and perturb the initial data in the exterior so as to form trapped spheres arbitrarily close to the singularity.

To see how the regularity of the perturbation enters the problem, consider initial data on an outgoing null cone intersecting the past light cone of the singularity. In order to take advantage of an arbitrarily large blueshift, we would like to perturb the data arbitrarily close to the sphere of intersection. On the other hand, if the perturbation is $C^k$ and vanishes in the interior, all its derivatives up to order $k$ have to vanish on this sphere. Thus, the question is whether the blueshift is sufficiently strong to overcome the vanishing of the perturbation.

For example, in the proof of WCC in \cite{WCC2} for the circularly symmetric Einstein-scalar field system in $2+1$ dimensions with a negative cosmological constant, the presence of a mass gap implies that the blueshift is sufficiently strong to overcome \emph{any finite order of vanishing}. In particular, WCC holds in this setting in $C^k$ for any integer $k\geq2$. See also \cite{CR} for the application of this instability mechanism to the problem of critical collapse.

The blueshift instability also arises in the study of compressible fluids. For a self-similar implosion, the backward sonic cone plays the role of the past light cone of the singularity. In \cite{CRS} the blueshift along this cone was used to produce a shock before the time of implosion.

In our setting, we consider the past light cones of a sequence of \emph{regular points} on a distinguished ingoing null geodesic approaching the singularity. For each such cone, the perturbation vanishes in a neighborhood of its intersection with the initial hypersurface. While each perturbation is smooth, only a finite number of its derivatives tend to zero as the vertices of the cones approach the singularity. We explain in \Cref{sec:competition,sec:idea of proof} how the geometry of the spacetime determines this number.

\subsection{Main results}\label{main results}

{\widowpenalty=10000
We first state our main result for the characteristic initial value problem, for which it is more natural to study the blueshift instability. We then state the corresponding result for the original spacelike initial data.\par}

Let $\mathfrak{D}_*=(\Sigma,h_*,K_*)$ be a smooth initial data set in one of the open sets of \cite[Theorem~6.2]{I}.\footnote{For a previous construction of naked singularities in vacuum, see \cite{RSR} and \cite{SR}.} Here $\Sigma=\mathbb R^3$, $h_*$ denotes the induced metric and $K_*$ the second fundamental form. We denote by $(\mathcal M_*,g_*)$ the corresponding maximal globally hyperbolic development and by $S$ the integer fixed in the construction of this open set. We refer the reader to \Cref{sec:background} for the properties of $(\mathcal M_*,g_*)$ used in the proof. Throughout the paper we use the December 30, 2026 versions of the OpenAI papers.

We denote by $\cN$ the outgoing null hypersurface in the regular part of $(\mathcal M_*,g_*)$ on which we perturb the data. We fix an affine parameter along the null generators of $\cN$ and transport the angular coordinates along the generators. We write the induced metric on the sections of $\cN$ as
\begin{equation}\label{definition of conformal data}
    \gamma=\Phi^2\widehat\gamma,\qquad \det\widehat\gamma=\det\mathring\gamma,
\end{equation}
where $\mathring\gamma$ denotes the standard round metric on $\mathbb S^2$. We prescribe $\widehat\gamma$ as free data and determine $\Phi$ from the Raychaudhuri equation. The $C^k$ norm on $\cN$ controls \emph{all} derivatives up to order $k$ in these fixed coordinates, including mixed derivatives along the generators and in the angular directions.

\begin{theorem}[Instability to trapped surface formation for characteristic initial data]\label{main}
    For any $(\mathcal M_*,g_*)$ as above, there exists a piecewise null initial hypersurface in $(\mathcal M_*,g_*)$ and a sequence of smooth characteristic initial data sets with the following properties.
    \begin{enumerate}
        \item The free data coincide with the unperturbed data except for a change of $\widehat\gamma$ on $C_{\mathrm{in}}^+$ supported away from its boundary sections. The lapse and the data at the intersections of the initial null hypersurfaces are fixed. Moreover, as $T\to\infty$,
        \begin{equation}\label{characteristic convergence}
            \|\widehat\gamma_T-\widehat\gamma_*\|_{C^{S-1}(C_{\mathrm{in}}^+)}
            +\|\gamma_T-\gamma_*\|_{C^{S-1}(C_{\mathrm{in}}^+)}\longrightarrow0.
        \end{equation}
        \item There exist vacuum developments of the characteristic initial data containing a common double null rectangle for the last pair of hypersurfaces in \Cref{sec:interior characteristic data}, as in \Cref{sec:common rectangle}, on which the metrics converge in $C^{30}$ in the fixed double null coordinate system.
        \item These developments contain closed strictly future trapped $C^2$ spheres $\mathcal S_T$ with area radius comparable to $L(T)=e^{-T+o(T)}$.
    \end{enumerate}
\end{theorem}

Here and in the following, $T$ varies along a sequence of times going to infinity in the coordinates of \Cref{sec:background}. We emphasize that the initial null hypersurfaces in \Cref{main} are independent of $T$. The second statement of the theorem follows from the local well-posedness result of \Cref{sec:characteristic problem}. The main difficulty in the proof of \Cref{main} is to study the evolution of the perturbation all the way up to the formation of the trapped sphere, well beyond the common region of local existence.

We next turn to the instability problem for the spacelike initial data $\mathfrak{D}_*$ on the original hypersurface $\Sigma$. We use the definition of the black hole region in \Cref{sec:infinity}. More precisely, we keep an early portion of future null infinity $\mathcal I^+$ of the unperturbed spacetime and consider all its regular continuations. We denote by $\mathcal B$ the complement of the set of points which can send a future directed timelike signal to an ordinary point of at least one such continuation.

\begin{theorem}[Instability to black hole formation for spacelike initial data]\label{ext}
    For any $\mathfrak{D}_*$ as above, there exists a sequence of smooth complete asymptotically flat initial data sets $\mathfrak D_T=(\Sigma,h_T,K_T)$ satisfying the vacuum constraint equations, with the following properties.
    \begin{enumerate}
        \item There exists a compact set $\mathcal K\subset\Sigma$, independent of $T$, such that $(h_T,K_T)=(h_*,K_*)$ on $\Sigma\setminus\mathcal K$. For $n=S-3$ we have
        \begin{equation}\label{mainnorm}
            \|h_T-h_*\|_{H^n(\Sigma)}+\|K_T-K_*\|_{H^{n-1}(\Sigma)}\longrightarrow0.
        \end{equation}
        In particular, the data converge in $C^{S-5}\times C^{S-6}$.
        \item The maximal globally hyperbolic development $(\mathcal M_T,g_T)$ of $\mathfrak D_T$ contains the trapped surface $\mathcal S_T$ of \Cref{main}. Moreover,
        \begin{equation}\label{black hole statement}
            \mathcal S_T\subset\mathrm{int}(\mathcal B),\qquad
            \mathcal H^+=\partial_{\mathcal M_T}\mathcal B\neq\emptyset.
        \end{equation}
        \item The spacetime $(\mathcal M_T,g_T)$ is past timelike and null geodesically complete.
    \end{enumerate}
\end{theorem}

\begin{remark}
    In particular, the points on $\mathcal S_T$ cannot send signals to $\mathcal I^+$, even allowing all the continuations in \Cref{sec:infinity}. We do not prove the future completeness of $\mathcal I^+$ for the perturbed solutions. We also leave open whether any singularities are visible from $\mathcal I^+$ in these spacetimes. Thus the conclusion of \Cref{ext} by itself does not settle the question of Weak Cosmic Censorship in the topology of \eqref{mainnorm}.
\end{remark}

\subsection{Regularity of the perturbations}\label{sec:regularity of perturbations}

We now compare the regularity of the perturbations in \Cref{ext} with the regularity required in the proof of stability in \cite{I}. In both cases we consider initial data on the original spacelike hypersurface $\Sigma$. The topology used in the stability result on the space of smooth solutions of the constraint equations is given by
\[
    (h-\delta_{\mathrm{Eucl}},K)\in H^j_{1/2}(\mathbb R^3)\times H^{j-1}_{3/2}(\mathbb R^3).
\]
For a function $F$ the norm with weight $a$ is defined using a Sobolev norm in a compact region and the square sum over dyadic $R$ of the corresponding Sobolev norms of $R^aF(R\,\cdot)$ on a fixed annulus. Since the differences in \eqref{mainnorm} are supported in $\mathcal K$, we can use equivalently the weighted or the unweighted norms for these differences.

In the interior of the spacetime, the proof of stability requires estimates on a spacelike disk at order
\begin{equation}\label{interior stability order}
    j_0=\lfloor 1.12 S\rfloor.
\end{equation}
More precisely, the normalized wave variables $(U-U_*,\partial_\tau U-\partial_\tau U_*)$ are estimated in $H^{j_0}\times H^{j_0-1}$. One then takes $j\geq j_0$ sufficiently large to carry out the change of gauge and satisfy the remaining assumptions in the proof of stability. We point out that the estimate in $H^{900}\times H^{899}$ in \cite{II} concerns the exterior problem. The regularity required for the interior problem is much higher.

To give an idea of the size of $S$, we recall that in \cite{I,III,IV} one first chooses $\alpha\ll10^{-26}$ and then $S\gg\exp(1/\alpha)$. In particular, using only $\alpha<10^{-26}$ and $S>\exp(1/\alpha)$, we have
\begin{equation}\label{size of S}
    S>\exp(10^{26}),\qquad S-6>10^{10^{25}}.
\end{equation}
We emphasize that all the data in \Cref{ext} are smooth. The $C^k$ convergence follows from \eqref{mainnorm} by Sobolev embedding. In particular, we can take $k=10^{10^{25}}$ for \emph{all} the examples under consideration. Both the optimal value of $k$ and the optimal regularity for the stability result remain open.

\begin{remark}
It follows from Theorem~A of \cite{I} that $\mathfrak D_T$ cannot converge to $\mathfrak D_*$ in the topology of that theorem. We give a quantitative version of this observation in \Cref{sec:comparison of topologies}. For the characteristic initial value problem, we compute the Sobolev norms of the free data on $C_{\mathrm{in}}^+$ in \Cref{sec:characteristic Sobolev norms}. We emphasize that these data are prescribed in the interior of the spacetime. We do not obtain smallness of the incoming radiation at past null infinity in the weighted norm of Theorem~B of the same paper.
\end{remark}

\subsection{The blueshift instability and the regularity of the initial data}\label{sec:competition}

Before discussing the proof of \Cref{main}, we recall the blueshift instability discovered by Christodoulou. We then explain, in the context of the compressible Euler equations, how to choose the amplitude and width of a smooth pulse so as to exploit the blueshift while keeping the $C^k$ norm of the perturbation small.

\subsubsection{The past light cone of a naked singularity}

Consider the spherically symmetric Einstein-scalar field system
\[
          \Ric(g)=2\,d\phi\otimes d\phi,\qquad \Box_g\phi=0
\]
in $3+1$ dimensions. We use the coordinates of Christodoulou \cite{ChrWCC}, denoting the logarithmic time by $\tau$. Thus, if $u$ is the outgoing null coordinate and $r$ the area radius, we have
\[
       u=-2r_0e^{-\tau},\qquad r=r_0e^{s-\tau}.
\]
The initial outgoing null cone is given by $\tau=0$, the past light cone of the singularity by $s=0$, and the exterior by $s>0$. Denote by $m_H$ the Hawking mass. We set
\[
 \mu=\frac{2m_H}{r},\qquad c=\frac{\mu}{1-\mu},\qquad
 \theta=r\pp_r\phi=\pp_s\phi,\qquad \zeta=r\frac{\ell\phi}{\ell r},
\]
where $\ell$ is tangent to the ingoing null generators. Writing $ds/d\tau=\beta$ along these generators, we have
\begin{align}
 (\pp_\tau+\beta\pp_s)\theta&=(1-\beta)(c\theta+\zeta),
 &\pp_s\beta&=(1-\beta)(1-c),\label{scalar transport}\\
 \pp_s c&=(1+c)(\theta^2-c),
 &\pp_s\zeta&=-c\zeta-\theta. \label{scalar constraints}
\end{align}

Since $\beta=0$ along the past light cone $s=0$, integrating \eqref{scalar transport} we obtain
\begin{equation}\label{scalar trace}
  \theta(\tau,0)=e^{\gamma(\tau)}\left(\theta(0,0)+\int_0^\tau e^{-\gamma(\tau')}\zeta(\tau',0)\,d\tau'\right),
  \qquad \gamma(\tau)=\int_0^\tau c(\tau',0)\,d\tau'.
\end{equation}
The factor $e^{\gamma(\tau)}$ is the blueshift along the past light cone of the singularity.

Consider the exceptional set of initial data $\vartheta=\theta(0,\cdot)\in AC\cap L^1(ds)$ for which $\gamma(\tau)\to\infty$ and no apparent horizon issues from the first central singularity. Here $AC$ denotes the space of absolutely continuous functions of finite total variation on $\mathbb R$. For each such $\vartheta$, Christodoulou \cite{ChrWCC} constructs a function $f\in AC\cap L^1(ds)$ vanishing for $s<0$ such that the one-parameter family
\[
                  \vartheta+\lambda f,\qquad \lambda\in\mathbb R,
\]
intersects the exceptional set only at $\lambda=0$.

Since the solution in the interior of the past light cone is unchanged, the two solutions agree also on the cone by continuity. In particular, denoting differences by $\delta$, we have $\delta\theta(\tau,0)=0$ for all $\tau$.

The difficulty is to exploit the blueshift along $s=0$ to obtain concentration of energy on an \emph{interval} of ingoing null rays, so as to apply the trapped sphere formation criterion of \cite{ChrTrap}. See also the proof of Liu and Li \cite{LiuLi} in double null coordinates.

In order to understand how fast the perturbation can vanish as $s\downarrow0$, we first study the separation of neighboring ingoing null rays. Let $s_0$ be the initial value of $s$ on the ingoing ray through $(\tau,s)$. Differentiating the equation for the ray with respect to $s_0$ and using \eqref{scalar transport}, we get
\[
 \frac{d}{d\tau}\left.\frac{\pp s}{\pp s_0}\right|_{s_0=0}
 =\big(1-c(\tau,0)\big)\left.\frac{\pp s}{\pp s_0}\right|_{s_0=0}.
\]
Thus the derivative of the inverse map at the cone is
\begin{equation}\label{scalar spacing}
 D(\tau)=\left.\frac{\pp s_0}{\pp s}\right|_{s=0}
        =e^{-\tau+\gamma(\tau)},\qquad
 \left.\frac{dr_{\mathrm{initial}}}{dr}\right|_{s=0}
        =\frac{D(\tau)}{e^{-\tau}}=e^{\gamma(\tau)}.
\end{equation}
Here the radial separations are measured on the initial and the final outgoing cones, respectively. In particular, two neighboring rays can separate in the $s$ coordinate while their separation in area radius decreases.

\paragraph{The self-similar examples.}
For the self-similar naked singularities of \cite{Chr94}, with self-similarity parameter denoted here by $b$, $0<b^2<1/3$, we have $c(\tau,0)=b^2$. Suppose that, for some $1<\nu<2$,
\[
             \delta\theta(0,s)=B s^{\nu-1}+o(s^{\nu-1}),\qquad B\ne0,\qquad s\downarrow0 .
\]
On each fixed regular time interval on which the fields in \eqref{scalar transport}--\eqref{scalar constraints} are bounded and smooth for $s>0$, we obtain
\begin{equation}\label{scalar power}
     \delta\theta(\tau,s)
        =B e^{b^2\tau}\big(D(\tau)s\big)^{\nu-1}+o(s^{\nu-1})
        =B e^{[1-(1-b^2)\nu]\tau}s^{\nu-1}+o(s^{\nu-1}).
\end{equation}
Indeed, \eqref{scalar constraints} gives $c=b^2+O(s)$ and $\zeta=\zeta(\tau,0)+O(s)$ for both solutions. Hence $\beta=(1-b^2)s+O(s^2)$ and $\delta\beta=O(s^2)$. For the self-similar background $\theta_*$ we have $s\pp_s\theta_*=O(1)$ by \eqref{scalar transport}, since $\pp_\tau\theta_*=0$. Subtracting the two equations along the perturbed ingoing characteristics, we get
\[
        (\pp_\tau+\beta\pp_s)\delta\theta
                    =b^2\delta\theta+O(s).
\]
Integration from $s_0=D(\tau)s+O(s^2)$ proves \eqref{scalar power}, since $s=o(s^{\nu-1})$. The constants in this calculation may depend on the time interval. In particular, this argument alone gives no uniform estimate as $\tau\to\infty$.

Since $\delta\theta=\pp_s\delta\phi$ and $\delta\phi$ vanishes on the cone, $\nu$ is the order of vanishing of $\delta\phi$. The coefficient in \eqref{scalar power} grows precisely when
\begin{equation}\label{scalar critical power}
              \nu<\frac{1}{1-b^2}.
\end{equation}

\paragraph{Further results on the instability of Christodoulou's examples.}
For any $1<\nu<1/(1-b^2)$, J.~Li \cite{Li} proved the instability of these examples to black hole formation in spherical symmetry under arbitrarily small $C^{0,\nu-1}$ perturbations of $\pp_r(r\phi)$. The perturbations can be supported either in the interior or in the exterior of the past light cone of the singularity. In the former case, one also obtains completeness of future null infinity. See also \cite{Singh} on the role of regularity in the blueshift instability for the linear wave equation.

Li and Liu \cite{LiLiu} considered spherically symmetric data on a singular ingoing null cone and perturbed the conformal metric on a transverse outgoing null cone. In their formulation using smooth approximations, the exceptional set for the formation of trapped surfaces arbitrarily close to the vertex is of first category.

For the self-similar examples of Christodoulou, An \cite{An} used small anisotropic perturbations of the outgoing data to construct an apparent horizon. See also \cite{AW} on trapped surface formation for non-spherically symmetric backgrounds under a focusing condition on an angular disk.

Of particular relevance to the present work is the construction of trapped surfaces in \cite{LiLi} using perturbations whose angular support shrinks to a point and for which the perturbation of the shear tends to zero in $H^{\nu-1/2}$ for $1<\nu<1/(1-b^2)$. In our case the angular support of the perturbation also shrinks to a point on the initial hypersurface. An important observation for our proof is that close to the singularity the pulse occupies a fixed disk of directions.

\subsubsection{The backward sonic cone of an implosion}\label{sec:Euler}

We next explain how a similar blueshift instability leads to shock formation in compressible fluids. We consider the smooth self-similar imploding solutions of the compressible Euler equations constructed in \cite{MRRS,BCG}. As in the present work, both the original and the perturbed initial data in \cite{CRS} are smooth. The analogue of \eqref{scalar critical power} determines how many derivatives of the initial perturbation can be taken to be small in this construction.

For the radially symmetric isentropic compressible Euler equations, let $x$ be the logarithm of the ratio of the radius to the radius of the backward sonic cone, and let $\tau$ denote the self-similar time. Thus $x=0$ on the sonic cone and $\tau\to\infty$ at implosion. Let $0<\lambda_+<\lambda_-$ be the eigenvalues of the desingularized profile equation at the sonic point. For the admissible smooth backgrounds under consideration,
\[
              A=\frac{\lambda_-}{\lambda_+}>1,\qquad A\notin\mathbb Z .
\]
The number $A$ describes the regularity of a generic profile through the sonic point along the primary direction. It also enters the equation for perturbations of the exceptional smooth profile.

Indeed, denote by $b_p$ the perturbation of the renormalized incoming Riemann invariant in similarity coordinates. Keeping the leading terms at $x=0$ in the linearized equation and omitting the coupling to the outgoing Riemann invariant, we obtain the model equation
\[
        (\pp_\tau+\lambda_+ x\pp_x)b_p=\lambda_- b_p.
\]
Solving along the characteristics we get
\begin{equation}\label{euler growth}
\begin{aligned}
 b_p(\tau,x)&=e^{\lambda_-\tau} b_p(0,e^{-\lambda_+\tau}x),\\
 \pp_x^k b_p(\tau,0)&=
 \underbrace{e^{\lambda_-\tau}}_{\text{blueshift}}\,
 \underbrace{e^{-k\lambda_+\tau}}_{\text{redshift}}\,
 \pp_x^k b_p(0,0).
\end{aligned}
\end{equation}
The blueshift dominates for $k<A$ and the redshift dominates for $k>A$. In particular, since $A>1$, a negative slope grows in absolute value. In the nonlinear problem one has to control the interaction with the outgoing characteristics, which cross the sonic cone transversally, and show that the compression gives rise to a shock before the time of implosion.

We explain how this competition between blueshift and redshift enters the choice of the initial perturbation. On an outgoing characteristic one prescribes an incoming pulse $a\chi(\cdot/d)$ with a fixed nonzero smooth compactly supported profile $\chi$. The smallness conditions on the amplitude and width in this construction require $d^A/a$ and $a/d$ to be sufficiently small, depending on the profile and the background. On the other hand, the $C^k$ norm of the pulse is comparable to $ad^{-k}$. Thus it suffices to arrange that
\begin{equation}\label{euler inequalities}
                 d^A\ll a\ll d^k .
\end{equation}
For instance, if $1\leq k<A$, we can take $a=d^p$ with $k<p<A$ and let $d\downarrow0$. In this case both ratios tend to zero. In particular one can take $k=\lfloor A\rfloor$. We will obtain the analogue of \eqref{euler inequalities} for the Einstein vacuum equations.

\subsection{Idea of the proof}\label{sec:idea of proof}

We now outline the proof of \Cref{main,ext}. Our strategy is to prescribe a perturbation of the characteristic initial data on $\cN$ which, after evolution, gives rise to a short pulse in a neighborhood of the singularity. In order to determine the size and the support of the initial perturbation, we first study the geometry of the ingoing null cones of the \emph{unperturbed} spacetime.

\subsubsection{The blueshift and the change in the area element}

Let $\Gamma$ be the distinguished ingoing null geodesic of \cite{I} approaching the singularity. We consider the past light cone $C_0^-$ of the point $\Gamma(T)$ at logarithmic time $\tau=T$. As $T\to\infty$, the vertex of $C_0^-$ approaches the singularity. We rescale the metric by $L(T)^{-2}$, where $L(T)=e^{-T+o(T)}$, so as to work in a regular neighborhood of the vertex of fixed size.

The width of the pulse on $\cN$ is determined by the separation of neighboring ingoing cones. Its amplitude also depends on the change in the area element along $C_0^-$.

\paragraph{The separation of the cones.}
We move the vertex of $C_0^-$ along the future directed timelike geodesic orthogonal to $\{\tau=T\}$ at $\Gamma(T)$. We denote by $C_v^-$ the past light cone of the point at signed proper time $2v$ from $\Gamma(T)$ in the rescaled metric.

Fix a generator of $\cN$ which intersects $C_0^-$ near $\Gamma$. We denote by $\Delta v_{\mathrm{in}}$ the signed affine distance along this generator from $C_0^-$ to $C_v^-$, see \Cref{fig:two cones}. In analogy with \eqref{scalar spacing}, we set
\[
             D_T=\lim_{v\to0}\frac{\Delta v_{\mathrm{in}}}{v}.
\]
Here $D_T$ depends on the choice of the generator of $\cN$. In taking the limit we keep this generator fixed and allow the direction of the null geodesic at the vertex to vary.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\begin{scope}
\fill[black!5] (-2.85,0)--(0,0)--(0,2.85)--cycle;
\draw[thick] (-2.85,0)--(0,2.85) node[pos=.44,above,sloped] {center};
\draw[->] (-2.85,0)--(3.05,0) node[below left] {$\tau=0$};
\draw[thick,->] (0,0)--(0,2.85);
\fill (0,2.85) circle (1.6pt) node[above] {singularity};
\node[anchor=east] at (-.02,1.66) {$s=0$};
\draw[very thick,blue!65!black] (.02,0)--(1.35,0);
\draw[densely dashed,->] (.56,.01)--(.56,2.6);
\draw[densely dashed,->] (1.35,.01)--(1.35,2.6);
\node at (-.95,.67) {interior};
\node[anchor=west] at (1.43,1.44) {exterior};
\node[below] at (0,0) {$r_0$};
\end{scope}
\begin{scope}[xshift=7.25cm]
\draw[->] (-2.65,0)--(2.94,0) node[above left] {$\cN$};
\draw[thick,->] (-.90,0)--(-.90,1.85) node[pos=.49,left] {$C_0^-$};
\draw[thick,->] (.50,0)--(.50,3.25) node[pos=.42,right] {$C_v^-$};
\draw[dashed] (-1.47,1.28)--(.76,3.51);
\fill (-.90,1.85) circle(1.5pt) node[left=2pt] {$\Gamma(T)$};
\fill (.50,3.25) circle(1.5pt);
\draw[<->] (-1.02,1.97)--(.38,3.37) node[midway,above,sloped] {$2v$};
\draw[very thick,blue!65!black] (-.55,0)--(.15,0);
\fill (-.90,0) circle(1.4pt);
\fill (.50,0) circle(1.4pt);
\draw[<->] (-.90,-.27)--(.50,-.27) node[midway,below] {$\Delta v_{\mathrm{in}}$};
\end{scope}
\end{tikzpicture}
\caption{On the left we perturb the data in the exterior of the past light cone of the singularity in spherical symmetry. On the right we compare the proper time $2v$ between the vertices in the rescaled metric with the affine separation $\Delta v_{\mathrm{in}}$ of the two cones on $\cN$. The perturbations are supported in the blue intervals.}
\label{fig:two cones}
\end{figure}

Recall that the limiting periodic solution of \Cref{sec:background} has a null hypersurface with a distinguished periodic generator. Along this generator, the transversal component of an infinitesimal displacement grows by a factor of $e^{\kappa P}$ in one period $P$ of logarithmic time, for some $0<\kappa<1$. We follow the null geodesics \emph{backwards} from the vertex to $\cN$. Accordingly, we prove in \eqref{width} that
\begin{equation}\label{intro separation}
                    D_T=e^{-\kappa T+o(T)}.
\end{equation}
To see the blueshift, we recall that the proper time between the two vertices in the \emph{original} metric is $2L(T)v$ for $v>0$. Thus, as in \eqref{scalar spacing},
\[
          \lim_{v\downarrow0}\frac{\Delta v_{\mathrm{in}}}{2L(T)v}
                 =\frac{D_T}{2L(T)}=e^{(1-\kappa)T+o(T)}.
\]
In particular, while $D_T$ tends to zero, the blueshift factor tends to infinity.

\paragraph{The area element.}
We now fix the vertex $\Gamma(T)$ and vary the initial direction $\theta\in\mathbb S^2$ of the null geodesic. We write the area element of a section of $C_0^-$ in the rescaled metric as $J\,dA_{\angm}$, where $dA_{\angm}$ denotes the standard area element on the sphere of directions. Let $J_{\rm in}$ be the value of $J$ on $C_0^-\cap\cN$. Denoting by $\lambda_1,\lambda_2$ the two slow angular rates of the null geodesic flow in \Cref{sec:background}, we have
\begin{equation}\label{intro area}
         J_{\rm in}^{1/2}=e^{(1-m)T+o(T)},\qquad
         m=\tfrac12(\lambda_1+\lambda_2).
\end{equation}
Indeed, by \eqref{det}, the angular Jacobian at the intersection with $\cN$ is $e^{-(\lambda_1+\lambda_2)T+o(T)}$. Rescaling the metric multiplies the area element by $L(T)^{-2}=e^{2T+o(T)}$, which gives \eqref{intro area}. We refer the reader to \Cref{sec:characteristic perturbation} for the details.

Both \eqref{intro separation} and \eqref{intro area} enter the computation of the outgoing shear $\widehat\chi$. Indeed, on $\cN$ the derivative in $v$ at $v=0$ is $D_T$ times the derivative with respect to the affine parameter along the generator. On the other hand, in a parallel frame the leading term of $J^{1/2}\Omega\widehat\chi$, with one index raised, is transported along the ingoing generators, see \eqref{leading transport}. Here $\Omega$ denotes the null lapse. Since $J\simeq1$ on a fixed annulus close to the vertex, the amplification factor for the shear on this annulus is, up to bounded factors,
\begin{equation}\label{intro gain}
                   J_{\rm in}^{1/2}D_T=e^{(1-m-\kappa)T+o(T)} .
\end{equation}
The angular rates enter \eqref{intro gain} even though we differentiated only in the direction of the generators of $\cN$.

\subsubsection{The choice of the pulse}\label{sec:pulse idea}

In order to produce a trapped surface we would like to decrease the outgoing expansion by a fixed amount. Recall the Raychaudhuri equation along an affinely parametrized outgoing null geodesic with tangent vector $\ell$,
\[
            \ell(\tr\chi)=-\tfrac12(\tr\chi)^2-|\widehat\chi|^2.
\]
In particular, if we can arrange for the shear to be of size $t^{-1}$ on an interval of length $t^2$ in $v$, the integral of the square of the shear will be of order one, while the change in the conformal metric will only be of order $t$. Here we take $t=e^{-\sigma T}$ for a small constant $\sigma>0$ to be chosen below. This is precisely the short pulse of Christodoulou \cite{Chr09}, see also Klainerman and Rodnianski \cite{KR}. We emphasize that in our case we would like to obtain a short pulse \emph{after} evolving the data from $\cN$ to a neighborhood of the vertex.

We can now determine the width and the amplitude of the initial perturbation. By \eqref{width}, the rate of separation of neighboring cones along a fixed generator of $\cN$ is $e^{-\kappa T+o(T)}$ uniformly for $0\leq v\leq t^2$. Integrating in $v$, we obtain
\[
             \Delta v_{\mathrm{in}}=t^2e^{-\kappa T+o(T)}
             \qquad\text{for }v=t^2 .
\]
By \eqref{intro gain}, to obtain a shear of size $t^{-1}$ we need the ratio of the amplitude to the width of the initial perturbation to be of order $t^{-1}/(J_{\rm in}^{1/2}D_T)$. Thus, up to factors of $e^{o(T)}$, the amplitude and width are given respectively by
\begin{equation}\label{amplitude and width}
    A_T=t e^{-(1-m)T},\qquad d_T=t^2 e^{-\kappa T}.
\end{equation}
In \Cref{sec:characteristic perturbation} we use the actual area density and separation of the cones in prescribing the data, see \eqref{data} and \Cref{fig:profile}. In particular, the angular dependence of the cut, the amplitude and the width is important.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
\fill[black!3] (0,0) rectangle (5.3,2.8);
\draw[black,->] (0,0)--(5.65,0) node[below left] {angle};
\draw[black,->] (0,0)--(0,3.0) node[above right] {affine parameter};
\draw[black,dashed] (0.1,.45) .. controls (1.7,1.22) and (4,0.7) .. (5.2,2.14);
\begin{scope}
\clip (1.45,0) rectangle (3.85,2.8);
\fill[black!32] (0.1,.45) .. controls (1.7,1.22) and (4,0.7) .. (5.2,2.14)
-- (5.2,2.58) .. controls (4,1.14) and (1.7,1.66) .. (0.1,.89) --cycle;
\end{scope}
\draw[black,<->] (2.45,1.03)--(2.45,1.47);
\draw[black] (2.45,1.5)--(2.75,2.12)--(3.35,2.12) node[right]{$t^2D_T$};
\node[black] at (2.75,.36) {$C_{\mathrm{in}}^+$};
\draw[black,->,thick] (6.18,1.43) -- (7.35,1.43);
\fill[black!3] (7.85,0) rectangle (12.15,2.8);
\fill[black!9] (8.93,0) rectangle (11.07,2.8);
\draw[black,->] (7.85,.48)--(12.46,.48) node[right]{$\xi$};
\draw[black,very thick] plot[smooth] coordinates {(7.9,.48)(8.8,.48)(9.05,.52)(9.35,.86)(9.65,1.9)(10,2.32)(10.35,1.9)(10.65,.86)(10.95,.52)(11.2,.48)(12.1,.48)};
\node at (8.05,.22){$0$};\node at (11.96,.22){$1$};\node[black] at (11.52,2.13){$f(\xi)$};
\end{tikzpicture}
\caption{The dashed curve represents $C_0^-\cap\cN$. Along each generator of $\cN$, we measure the affine parameter from this section and divide it by $t^2D_T$. In the resulting variable $\xi$ the pulse has a fixed profile $f$.}\label{fig:profile}
\end{figure}

Differentiating the profile $k$ times along a null generator of $\cN$ gives a factor of $d_T^{-k}$, up to a factor of $e^{o(T)}$. We show in \Cref{launch} that the same upper bound $A_Td_T^{-k}e^{o(T)}$ holds for \emph{all} derivatives of the perturbation of order $k$, including mixed and purely angular derivatives in the fixed initial coordinates. To compare with \eqref{euler inequalities}, we set
\[
             k_c=\frac{1-m}{\kappa}.
\]
Recalling that $t=e^{-\sigma T}$, we obtain from \eqref{amplitude and width}
\begin{equation}\label{power of width}
      A_T=d_T^{k_c}t^{1-2k_c}=d_T^{\frac{1-m+\sigma}{\kappa+2\sigma}}.
\end{equation}
Since $k_c>1$, the last exponent tends to $k_c$ from below as $\sigma\downarrow0$. Thus, given $1\leq k<k_c$, for $\sigma>0$ sufficiently small we obtain
\begin{equation}\label{vacuum inequalities}
                 d_T^{k_c}\ll A_T\ll d_T^k .
\end{equation}
Both $d_T^{k_c}/A_T$ and $A_T/d_T^k$ tend to zero exponentially as $T\to\infty$. The first inequality comes from shortening the pulse while keeping its shear energy of order one on the final annulus. The second gives the smallness of the initial perturbation in $C^k$.

We summarize the comparison in \Cref{tab:comparison}. For vacuum the rate in the table is the exponent of $J_{\rm in}^{1/2}D_T^\nu$ for a profile with order of vanishing $\nu$. One power of $D_T$ occurs in \eqref{intro gain}, and the other $\nu-1$ powers come from evaluating the derivative of the profile on an interval of length comparable to $D_T$.

\begin{table}[htbp]
\centering
\renewcommand{\arraystretch}{1.26}
\begin{tabular}{@{}lcc@{}}
\hline
Initial quantity & Growth rate at order $\nu$ & Critical power\\
\hline
Scalar field $\phi$ & $1-(1-b^2)\nu$ & $1/(1-b^2)$\\
Incoming Riemann invariant $b_p$ & $\lambda_--\nu\lambda_+$ & $\lambda_-/\lambda_+$\\
Vacuum conformal metric $\widehat\gamma$ & $1-m-\kappa\nu$ & $(1-m)/\kappa$\\
\hline
\end{tabular}
\caption{The order of vanishing which the blueshift can overcome. The first line is \eqref{scalar power}, the second is the transport model \eqref{euler growth}, and the third gives the amplification before shortening the pulse.}
\label{tab:comparison}
\end{table}

\paragraph{The number of derivatives.}
We recall the following relations from \cite{I},
\begin{equation}\label{parameters}
    s_{\mathrm{red}}=\tfrac12+\frac1\kappa,\qquad |s_{\mathrm{red}}-S|<10^{-3},\qquad
    \lambda_i=\alpha_i\kappa,\qquad 0<\alpha_1<\alpha_2<10^{-3}.
\end{equation}
In particular,
\begin{equation}\label{rounding}
    S-1<k_c=s_{\mathrm{red}}-\frac12-\frac{\alpha_1+\alpha_2}{2}<S .
\end{equation}
The exponent for the size of the initial perturbation is
\[
       \frac1T\log(A_Td_T^{-k})=-1+m+k\kappa+(2k-1)\sigma.
\]
In particular, for $k=S$ the above quantity is strictly positive even for $\sigma=0$, while for $k=S-1$ we can make it strictly negative by choosing $\sigma>0$ sufficiently small. Thus, we take
\begin{equation}\label{choice}
    0<\sigma<\frac{1-m-(S-1)\kappa}{2S-3},\qquad
    t=e^{-\sigma T},\qquad\delta=t^2,\qquad s=\frac{v}{\delta}.
\end{equation}
From now on $s$ denotes the rescaled parameter across the pulse. Unless otherwise stated we fix $\sigma=1/(10S^2)$. Indeed, by \eqref{parameters} and $\kappa>1/S$,
\begin{align}
  1-m-(S-1)\kappa-(2S-3)\sigma
  &=\kappa\left(\tfrac12+s_{\mathrm{red}}-S-\tfrac{\alpha_1+\alpha_2}{2}\right)-\frac{2S-3}{10S^2}
  >\frac{0.29}{S}.\label{margin}
\end{align}
In \Cref{sec:sharpness} we show that the obstruction at $S$ persists for a class of localized pulses with a lower bound on the energy of the transported shear.

We can also see directly how the regularity $s_{\rm red}$ arises in this problem. In estimating the $H^n$ norm of the free data, the square root of the angular area of the support contributes a factor $e^{-mT+o(T)}$. This cancels the factor $e^{mT}$ in $A_T$. Taking into account also the square root of the width, the exponent becomes
\[
        -1+(n-\tfrac12)\kappa+(2n-2)\sigma .
\]
Thus, taking first $T\to\infty$ and then $\sigma\downarrow0$, we see that the limiting growth rate vanishes precisely for $n=s_{\rm red}$. We refer the reader to \Cref{null estimates} for the corresponding upper and lower bounds. We point out that this computation only concerns the characteristic initial data.

\subsubsection{From the pulse to a black hole}

\paragraph{Existence of the perturbed spacetime.}
The main difficulty with the above choice of $\sigma$ is that we have to control the solution on a time interval of length comparable to $T$, while the small parameter in the problem is $t=e^{-T/(10S^2)}$. In particular, if we were to construct an approximate solution with an error of order $t$, we could not afford a loss of $e^{CT}$ in the energy estimates.

We construct an approximate solution to order $N$ by solving a sequence of transport equations. The main point in \Cref{coeff} is that at each step we can keep the same power of the area density in the estimate for the shear. We can then compare the approximate solution with a solution of \eqref{vacuum equations} using a wave equation energy estimate of fixed order $p=8$. The constant $C$ in \eqref{endenergy} is independent of $N$. In fact, the leading metric \eqref{rosen} is independent of $N$, and for any fixed $N$ all the correction terms tend to zero in the norms entering this estimate. In view of \eqref{endenergy} we take
\begin{equation}\label{choice of N}
    N>22+10(3C+12)S^2,
\end{equation}
so that, after dividing the error by $t^{14}$, the bound we obtain is a constant times
\[
    (1+T)e^{3CT}t^{N-22}=(1+T)e^{(3C-\sigma(N-22))T}\longrightarrow0.
\]

We point out that the order $N$ of the approximate solution is much larger than the regularity required in \eqref{interior stability order}. It is essential here that we only need to estimate the difference between the background solution and the auxiliary periodic solutions at low orders. At high orders, we use estimates for the smooth background solution itself, which allow for a growth of $e^{o(T)}$ at any fixed order, see \Cref{sec:background}. In particular, we first fix the background solution, then choose $N$ as in \eqref{choice of N} and finally let $T\to\infty$. We do not need any uniformity as $S\to\infty$.

\paragraph{Trapped surface formation.}
We next explain how to obtain a trapped surface. Consider a section of constant radius $r$ of an ingoing null cone immediately to the future of the pulse. To leading order, the outgoing expansion on this section is $2/r-M(\theta)/r^2$, where $M$ denotes the shear energy profile. Since $M$ is supported in a small disk, the outgoing expansion is positive outside this disk, no matter how small we take $r$.

We use a deformation of the section along the ingoing generators, following Klainerman, Luk and Rodnianski \cite{KLR}. For the graph $r=R(\theta)$ the corresponding leading expression, multiplied by $R^2$, is
\[
              2R(1-\Delta_{\angm}\log R)-M(\theta).
\]
We choose $R$ so that $\Delta_{\angm}\log R>1$ outside the support of the pulse. This introduces an error of the opposite sign in the disk, which we can absorb by the contribution of the shear. It is essential for the uniformity of this argument in $T$ that the disk is fixed in the sphere of directions at the vertex of $C_0^-$. We give the details in \Cref{sec:trapping}.

An additional difficulty is to verify that the entire sphere belongs to the domain of dependence of a single initial hypersurface independent of $T$. In \Cref{sec:characteristic domain,sec:past of vertex} we use the geometry of the causal past of the vertices in the unperturbed spacetime to make this choice.

\paragraph{Spacelike initial data.}
It remains to construct arbitrarily small perturbations of the \emph{given} spacelike initial data on $\Sigma$. For this purpose, we consider a spacelike hypersurface which intersects $C_{\mathrm{in}}^+$ to the future of the support of the perturbation. We take the induced data on a ball in this hypersurface, solve the constraint equations in an annulus outside the ball using a localized deformation of the data, and evolve the resulting data backwards to $\Sigma$. The local $C^{30}$ convergence in \Cref{main} suffices for this construction at low regularity. To prove \eqref{mainnorm}, we need a more precise estimate for derivatives transversal to $C_{\mathrm{in}}^+$. At the highest order $n=S-3$, the estimate for the initial curvature components involves the factor
\[
    A_Td_T^{-(n+2)}=A_Td_T^{-(S-1)},
\]
which tends to zero by \eqref{margin}. We make use of the fact that we can integrate the transport equations across the support of the perturbation before estimating the solution to its future. We refer the reader to \Cref{sec:higher order estimates} for the proof of this estimate.

Finally, we use the fact that the initial data have not changed near spatial infinity to identify a common portion of $\mathcal I^+$. In \Cref{sec:invisibility} we show that a signal from the trapped surface to a regular continuation of this portion would give rise to a null geodesic segment contradicting the focusing estimate. This is the step which allows us to pass from trapped surface formation to \eqref{black hole statement}.

\section{The background and the characteristic initial value problem}\label{preliminaries}

In this section, we recall the properties of the background solutions which we use in the proof of \Cref{main,ext} and state a local well-posedness result for the characteristic initial value problem. We point out that we will use two different normalizations of the metric. In a fixed neighborhood of the initial hypersurfaces we work in the original spacetime, while close to the singularity we rescale the metric according to the position of the vertex of the ingoing null cone.

\subsection{The unperturbed spacetime}\label{sec:background}

We use the coordinates of \cite{I} in the interior of the spacetime. We translate the time coordinate $\tau$ so that $\tau=0$ corresponds to the end of a fixed sufficiently late cycle. Denoting by $P$ the period of the limiting solution, we take $T=nP$, $n\in\mathbb N$. We write the physical spacetime metric in the form
\begin{equation}\label{definition of scale}
       g_{\mathrm{phys}}=L(\tau)^2g_{\mathrm{cyl}},\qquad
       L(\tau)=e^{-\tau+c(\tau)},\qquad c'(\tau)\longrightarrow0.
\end{equation}
In the construction of the perturbation corresponding to $T$ we use the rescaled metric $L(T)^{-2}g_{\mathrm{phys}}$. In particular, a sphere of area comparable to $1$ with respect to the rescaled metric has area comparable to $e^{-2T+o(T)}$ with respect to $g_{\mathrm{phys}}$.

We recall the properties of $g_{\mathrm{cyl}}$ which we use below, see \cite[Proposition~5.1]{I} and the estimates for the interior solution.
\begin{enumerate}
    \item The region foliated by the spatial disks under consideration is contained in the development. The function $\tau$ is uniformly temporal and the outer boundary of the disks is strictly outgoing for the causal curves in a neighborhood of this boundary. On intervals of bounded length the metric is approximated by the auxiliary periodic solutions, which in turn converge to a limiting periodic solution with the corresponding choice of phase. We use this approximation at a fixed low order, in particular for the Jacobi equation and the energy estimates of \Cref{sec:exact spacetime}. For this purpose, the comparison up to order $10^4W_0$ suffices.
    \item For any fixed integer $j\geq0$, the derivatives of $g_{\mathrm{cyl}}$ up to order $j$ in the regular cylinder coordinates on the portion of the spacetime up to time $T+O(1)$ are bounded by $e^{o(T)}$. Indeed, on the $l$-th block the higher order estimates of \cite{I} give a polynomial bound in $h_l^{-1}$, where $h_l=2^{-b_Yl}$. The constants and the degree of the polynomial are allowed to depend on $j$ and on the smooth initial data. Since $\log\log\tau=\gamma l+O(1)$ on this block, we have for any fixed $D_j>0$
    \[
        \log(h_l^{-D_j})=D_j b_Y l\log 2=o(T).
    \]
    The equation for the reduced variables and the estimates for the scale give the corresponding bounds for time derivatives. On any fixed initial time interval the result follows from smoothness.
    \item The limiting spacetime has a null hypersurface with a periodic null generator which is a source for the null geodesic flow. The two slow directions are tangent to the lift of this hypersurface. The five rates for the flow at the source are
    \[
          \lambda_1,\quad\lambda_2,\quad\kappa-\lambda_1,\quad
          \kappa-\lambda_2,\quad\kappa,
    \]
    with the notation of \eqref{parameters}. The last rate is the rate of change of the contact form. In a sufficiently thin closed region exterior to the limiting null hypersurface, the outward radial function of the limiting solution is strictly increasing along future directed causal curves.
\end{enumerate}

We denote by $\Gamma$ the null geodesic of the unperturbed spacetime corresponding to the source and set $q_T=\Gamma(T)$. We point out that the error in the approximation in the first property above need not be integrable in $\tau$. We will use that its integral on an interval of length $O(T)$ is $o(T)$. As for the second property, products of a fixed number of the bounds therein and their integrals on intervals of length $O(T)$ are still $e^{o(T)}$. In particular, in applying Gronwall's inequality we have to distinguish between the terms for which we have uniform bounds and those for which we only have bounds of $e^{o(T)}$.

\subsection{The characteristic initial value problem}\label{sec:characteristic problem}

For the geometric formulation of characteristic data on a null cone we refer the reader to Choquet-Bruhat, Chru\'sciel and Mart\'in-Garc\'ia \cite{CB}. We consider two intersecting null hypersurfaces, an outgoing one and an ingoing one. In our application the former is the extension of $C_{\mathrm{in}}^+$ up to the sphere of intersection in \Cref{sec:interior characteristic data}. We use double null coordinates $(u,v,y^1,y^2)$ in which the two hypersurfaces are given by $u=0$ and $v=0$, respectively, and the metric takes the form
\begin{equation}\label{double null metric}
    g=-4\Omega^2du\,dv+\gamma_{AB}(dy^A-b^A dv)(dy^B-b^Bdv).
\end{equation}
We transport the angular coordinates along the ingoing null geodesics and impose $b=0$ on $u=0$. In particular, in applying the results of Luk and Rodnianski below, we have to interchange the two null directions. We write $w=v$ on $u=0$ and use the same normalization of the coordinates for all the solutions.

In the case of affine parameters we take the initial lapse equal to $1$. More precisely, if $q,r$ are reciprocally normalized affine parameters at the sphere of intersection, and the length of the outgoing interval is $L(y)>0$, we set
\[
    w=\frac{Iq}{L(y)},\qquad u=\frac{L(y)r}{I}.
\]
By taking $I>0$ sufficiently small we can take $r$ up to $I^2/L(y)$ for all $y$ and thus work with the intervals $[0,I]$ on both initial hypersurfaces. We also allow compatible positive initial lapses sufficiently close to these.

For smooth data on two transversally intersecting null hypersurfaces, Rendall \cite{Rendall} proved local existence near the sphere of intersection. Luk \cite{Luk} proved existence in a neighborhood of the initial null hypersurfaces. We use the estimates of Luk and Rodnianski \cite{impulse,LR} in the following proposition.

We denote by $C^j_w C^\ell_y$ the space in which all the derivatives $\partial_w^i\mathring\nabla^m$, $0\leq i\leq j$, $0\leq m\leq\ell$, are continuous, endowed with the sum of the corresponding supremum norms. Here $\mathring\nabla$ denotes the Levi-Civita connection of $\mathring\gamma$. We use the decomposition \eqref{definition of conformal data}.

\begin{proposition}\label{local}
    We assume that the background solution is smooth in a double null neighborhood of the compact outgoing hypersurface, with strictly positive area density. We fix the smooth ingoing data of this solution and the metric, null expansions and torsion on the sphere of intersection. We perturb the conformal metric and lapse on the outgoing hypersurface, keeping the data unchanged in a neighborhood of the sphere of intersection. Then the following statements hold.
    \begin{enumerate}
        \item For perturbations sufficiently small in $C^2_w C^8_y$ there exists a classical solution to \eqref{vacuum equations} in a common rectangle
        \[
             \{0\leq u\leq u_0,\ 0\leq v\leq I,\ y\in\mathbb S^2\}.
        \]
        The metric depends continuously on the data in the spacetime $C^2$ norm. In the above gauge the solution is unique in the class for which the frame, connection and curvature components defined in \Cref{local proof} belong to $C^0_{u,v}H^{7/2}_y$.
        \item The solution map is continuous from a sufficiently small neighborhood in the ordinary $C^{100}$ topology to spacetime $C^{30}$ on a common rectangle.
    \end{enumerate}
\end{proposition}

We give the proof of \Cref{local} in \Cref{local proof}. We point out that in the first part of \Cref{local} we only require two derivatives in the direction of the null generators, at the expense of assuming higher angular regularity. For the proof of \Cref{main}, we apply the second part of \Cref{local}, since $S-1>100$. In \Cref{sec:higher order estimates}, we use the particular form of our perturbation to estimate much higher derivatives of the induced data on a spacelike hypersurface.

\section{The geometry of the ingoing null cones and the characteristic initial data}\label{geometry section}

\subsection{The ingoing null cones}\label{sec:cones}
The goal of this section is to prove \eqref{intro separation} and \eqref{intro area}. For this purpose, we consider the past light cones of points in a neighborhood of $q_T=\Gamma(T)$. In order to estimate the area element, we vary the direction of the null geodesics keeping the vertex fixed. On the other hand, in order to estimate the separation of the cones, we vary the vertex keeping fixed the generator of $\cN$ on which we measure the separation. It is for this reason that we introduce a new system of angular coordinates in \Cref{sec:double null coordinates}.

Throughout the section we work with the rescaled metric $L(T)^{-2}g_{\rm phys}$. We take the future directed timelike geodesic through $q_T$ whose initial tangent vector is the future unit normal to the hypersurface $\{\tau=T\}$ in the rescaled metric. We denote by $q_{T,v}$ the point at signed proper time $2v$ on this geodesic, for $|v|$ sufficiently small. At $q_T$ we complete the unit normal to an orthonormal frame $(E_0,E_1,E_2,E_3)$, choosing the last spatial vector so that $-E_0+E_3$ is tangent to $\Gamma$ towards the past. We parallel transport the frame along the timelike geodesic. We parametrize the past null cone of $q_{T,v}$ by the initial null vectors $-E_0+\sum_{i=1}^3\theta^i E_i$, $\theta\in\mathbb S^2$. In particular, the change of frame from a regular cylinder frame is uniformly bounded for all $T$ and small $|v|$. Near the vertex we consider the entire cone. Away from the vertex we restrict to a small angular neighborhood of the direction of $\Gamma$, which we enlarge slightly whenever necessary. On $\{v=0\}$ we denote by $r$ the affine parameter increasing towards the past, with $r=0$ at the vertex. We normalize $r$ so that in Minkowski spacetime we would have $u=-r$ on $\{v=0\}$ and $g=-4\,du\,dv+(v-u)^2\angm$. We also set $\ell=T-\tau$.

\subsubsection{The equations for the variations of the null geodesics}
In view of the choice of the angular rates in \cite{I}, we can fix $a,\mu$ such that
\[
 0<a<\lambda_1<\lambda_2<\mu,\qquad
 \mu<2a,\qquad 1000\mu<\kappa .
\]
We first work in a periodic coordinate system $(\tau,z,y)$, where $z$ is an outward coordinate vanishing on the limiting horizon and $y$ are coordinates along its sections. We denote by $p$ the ratio of the angular components of a covector to its radial component. For fixed $(\tau,z,y,p)$, let $F$ be the minimum of $\dot z+p\cdot\dot y$ over all future directed causal vectors with $\dot\tau=1$. The Hamilton equations for the ingoing null geodesics take the form
\[
 \dot y=F_p,\qquad \dot z=F-p\cdot F_p,\qquad
 \dot p=p F_z-F_y .
\]
We consider variations satisfying $\delta z=-p\cdot\delta y$. Differentiating the above equations, we obtain the following system for $Y=\delta y$ and $Z=\delta p$,
\begin{equation}
 Y'=A Y+B Z,\qquad Z'=C Y+(\beta I-A^\top)Z,
 \qquad \beta=F_z,\quad B=F_{pp}<0 ,
 \label{jac}
\end{equation}
where $A=F_{py}-F_{pz}p^\top$ and $C$ is the negative of the Hessian of $F$ in $(z,y)$ restricted to $\delta z=-p\cdot\delta y$. We recall two properties of the limiting periodic solution. First, on its horizon we have $F(0,y,0)=0$, which implies $C=0$. Moreover, along the distinguished generator the two exponents of $A$ are $\alpha_i\kappa$, both close to $\alpha\kappa$, and the average of $\beta$ over a period is $\kappa$.

Since all five exponents at the limiting source are positive, the inverse of the period map is a contraction in a suitable norm. More precisely, after grouping a fixed number of periods if necessary, its Lipschitz constant in a sufficiently small neighborhood is strictly smaller than $e^{-aP}$ per period. By the convergence in \Cref{sec:background}, the same holds for the inverse maps of the solution under consideration, provided we choose the initial time sufficiently late. These maps take the neighborhood into itself. The intersections of the nested images determine $\Gamma$, which approaches the limiting periodic orbit as $\tau\to\infty$. In particular, following the null geodesics backwards, their distance to $\Gamma$ in these coordinates is $O(e^{-a\ell})$. The same bound holds for their first derivatives in the parameters $(v,\theta)$, since the evolution over a fraction of a period is uniformly bounded.

\subsubsection{Absence of conjugate points and the area element}
Let $\tau_e=T+O(v)$ denote the time coordinate of the vertex $q_{T,v}$. In order to estimate the angular variations $Y$ we first introduce an auxiliary symmetric matrix $\mathcal S$ solving the Riccati equation with final condition $\mathcal S(\tau_e)=0$,
\[
 \mathcal S'=C+\beta\mathcal S-A^\top\mathcal S-\mathcal S A-\mathcal S B\mathcal S .
\]
We claim that $\mathcal S$ remains small on the entire interval under consideration. Indeed, the backwards propagator for the linear part of this equation from $l$ to $\tau\leq l$ is bounded in norm by $C_*e^{-(\kappa-3\mu)(l-\tau)}$. To see this, we note that it consists of two forward propagators for $A$, each with growth rate strictly smaller than $\mu$, and the factor $e^{-\int_\tau^l\beta}$. For the periodic solution we first take a sufficiently large fixed number of periods to absorb the constants in the bounds for these propagators. The strict inequalities for the rates then allow for a small perturbation of the coefficients on each such interval. By uniform boundedness on the two remaining intervals at the endpoints we obtain the estimate on any subinterval.
Taking the initial time sufficiently late and the angular neighborhood sufficiently small, we can make $\|C\|_{L^\infty}$ arbitrarily small. The integral equation for $\mathcal S$ is thus a contraction on a small ball in $L^\infty$ of symmetric matrices, independently of $T$. Integrating the same estimate and absorbing the quadratic term using smallness of $\|\mathcal S\|_{L^\infty}$, we obtain
\[
 \int|\mathcal S|\,d\tau\leq C_*\int |C|\,d\tau=o(T).
\]
In fact, the difference of each coefficient from its value on the periodic orbit is bounded by the sum of a function tending to zero as $\tau\to\infty$ and $C_*e^{-a\ell}$. The integral of this bound is $o(T)$ uniformly in the lower limit of integration.

We denote by $U(\tau,l)$ the propagator of $A+B\mathcal S$ from $l$ to $\tau$. By the preceding argument the forward and backwards growth rates are bounded above by $\mu$ and $-a$, respectively. We first vary the initial covector $p$, so that $Y(\tau_e)=0$ and $Z(\tau_e)=I$. It follows from \eqref{jac} and the equation for $\mathcal S$ that
\[
(Z-\mathcal S Y)'=\big(\beta I-(A+B\mathcal S)^\top\big)(Z-\mathcal S Y).
\]
Solving this equation and substituting in the equation for $Y$ gives
\begin{equation}
 Y(\tau)=U(\tau,\tau_e)
 \int_\tau^{\tau_e}U(\tau_e,l)(-B(l))U(\tau_e,l)^\top
                    e^{-\int_l^{\tau_e}\beta}\,dl .
 \label{gram}
\end{equation}
The integral in \eqref{gram} is bounded from above and below as a quadratic form by positive constants times $\min\{1,\tau_e-\tau\}I$. Indeed, for the lower bound it suffices to integrate on a short interval ending at $\tau_e$, using the strict negativity of $B$. The upper bound follows from the exponential decay in the integrand since $2\mu<\kappa$. In particular, there are no conjugate points. The change from the initial covector to $\theta$ at the vertex has uniformly bounded differential and inverse differential. Thus, away from a fixed small neighborhood of the vertex, the singular values of $Y$ are bounded below by $c_*e^{-\mu\ell}$ and above by $C_*e^{-a\ell}$. Moreover, by Liouville's formula for $\det U$ and the integral bound for $\mathcal S$ we have
\begin{equation}
 \log|\det Y|=-2m\ell+o(T),\qquad \int_\tau^{\tau_e}\beta=\kappa\ell+o(T).
 \label{det}
\end{equation}
We will prove in \Cref{sec:past of vertex} that the portions of these geodesics under consideration lie on the boundary of the causal past of the vertex, and construct the fixed hypersurface $\cN$. By transversality, projection onto a section of $\cN$ changes the above bounds for angular variations only by bounded factors.

\subsubsection{Higher order estimates}
In the estimates below all the $o(T)$ errors are uniform in the region under consideration. They may depend on the background solution and on the number of derivatives, which is always fixed independently of $T$. Unless otherwise specified, derivatives are taken in the parameters of the null geodesics and the time coordinate in use.

We first explain a regularity issue concerning the choice of coordinates. To obtain the identities for the coefficients of \eqref{jac} at the limiting source it suffices to subtract the spatial Taylor polynomial of degree two of the graph of the horizon there. Indeed, in coordinates moving with the source the error vanishes to third order, as does its derivative along the generators, since the source follows a generator. Consequently the restriction of $F$ to $z=p=0$ still vanishes through second order at the source. This choice allows us to take arbitrarily many spatial derivatives while using only low order time derivatives of the limiting graph. For higher order time derivatives we return to smooth coordinates on the cylinder and use the geodesic equations. Under a change of angular projection, $Y$ is multiplied on the left by the restriction of a regular differential to $\delta z=-p^\top\delta y$.

At fixed $\tau$ all positive order derivatives of the position and projective direction in the original parameters $(v,\theta)$ are bounded by $e^{-a\ell+o(T)}$. We prove this by induction on the number of derivatives. In fact, after differentiating the inverse maps, the linear part acting on the highest derivative is the same contraction as before. Each remaining term contains at least two derivatives of lower order, with coefficients bounded by $e^{o(T)}$ by \Cref{sec:background} and variation of constants on a fixed time interval. Summing over the successive intervals, the extra factor $e^{-a\ell}$ in the source gives the desired estimate.

We next show that the derivatives of positive order in $(v,\theta)$ of $\log|\det Y|$ are bounded by $e^{o(T)}$ and that, away from the vertex, for every fixed $j$,
\begin{equation}
                 |\partial^\alpha(Y^{-1})|\leq e^{\mu\ell+o(T)},\qquad |\alpha|\leq j,
 \label{inv}
\end{equation}
Differentiating the Riccati equation for $\mathcal S$, we obtain the same linear equation at the highest order with $A$ replaced by $A+B\mathcal S$. In particular, its backwards propagator is uniformly integrable. To account for the dependence of $\tau_e$ on $v$, we continue the geodesics slightly beyond their vertices and impose the zero final condition for $\mathcal S$ at a common fixed time. The identity \eqref{gram} still holds with this choice since $Y=0$ and $Z-\mathcal S Y=Z$ at the vertex. We work in smooth coordinates on this short interval, transforming the prescribed final graph to these coordinates at the fixed final time and transforming back at a fixed earlier time. In this way no high order time derivatives of the limiting horizon enter the differentiation at the moving endpoints.
By induction the lower order terms and the final data in the differentiated equations are bounded by $e^{o(T)}$. The same bound follows for the derivatives of $\mathcal S$ and of the trace integral determining $\log|\det U|$. Each derivative of $U(\tau_e,l)$ is bounded by $e^{\mu(\tau_e-l)+o(T)}$. Indeed, in the iterated variation of constants formula the propagators act on consecutive disjoint time intervals, and integration over the ordered times gives at most a fixed power of $T$. It follows that the integral in \eqref{gram} and its inverse are bounded together with their derivatives by $e^{o(T)}$, proving the assertion for the derivatives of $\log|\det Y|$ in $(v,\theta)$ as well as \eqref{inv} for these derivatives.

Finally, for the higher time derivatives we use $Y'Y^{-1}=A+BZY^{-1}$ and the Riccati equation for $ZY^{-1}$ in smooth coordinates. By \eqref{gram}, $ZY^{-1}-\mathcal S$ is the product of the two forward propagators, the inverse of the integral in \eqref{gram} and the factor $e^{-\int_\tau^{\tau_e}\beta}$. In particular, $ZY^{-1}$ and its derivatives in the parameters are bounded by $e^{o(T)}$. Differentiating the two equations gives the remaining estimates.

\subsection{The choice of double null coordinates}\label{sec:double null coordinates}
We will choose the angular coordinates so that their values on $\cN$ are constant along the null generators of $\cN$. The reason for making this choice is that a variation in $v$ at fixed initial direction can have a large component tangent to the sections of the ingoing cones relative to their separation. We first estimate this component in the original coordinates $(\tau,v,\theta)$, restricting as before to the portion of the cones at a fixed positive affine distance from the vertices. We introduce the notation
\[
C_v=z_v+p^\top y_v,\qquad h=Y^{-1}y_v,\qquad
 Y=y_\theta,\quad Z=p_\theta.
\]
Here $C_v$ denotes the evaluation of the one-form $dz+p^\top dy-Fd\tau$ on the variation in $v$. At the vertex, its evaluation on the tangent to the timelike geodesic is positive and bounded from above and below uniformly in $T$. Along each generator we have $C_v'=\beta C_v$. Thus, by \eqref{det} and the differentiated estimates of \Cref{sec:cones}, $C_v=e^{-\kappa\ell+o(T)}$ and all derivatives of positive order of $\log C_v$ are bounded by $e^{o(T)}$.

\begin{lemma}\label{drift}
Denote by $\mathscr Y(v,\theta)$ the angular coordinates of the generator of $\cN$ through the point of intersection with the ingoing null geodesic parametrized by $(v,\theta)$. Set $h_L=\mathscr Y_\theta^{-1}\mathscr Y_v$. Then for $|\alpha|\leq j$ and any fixed $j\geq0$ we have
\[
   |\partial^\alpha h_L|\leq e^{o(T)},\qquad |\partial^\alpha(h-h_L)|\leq e^{-(\kappa-2\mu)\ell+o(T)} .
\]
\end{lemma}
\begin{proof}
Since $z_\theta=-p^\top Y$, commuting two angular derivatives gives $Y^\top Z=Z^\top Y$. Similarly, commuting $\partial_v$ and the angular derivatives we obtain $d_\theta C_v=Z^\top y_v-Y^\top p_v$. Using also the equation $y'=F_p$, it follows that
\begin{equation}
 p_v-Zh=-Y^{-\top}d_\theta C_v,\qquad
 h'=Y^{-1}(F_{pz}C_v-F_{pp}Y^{-\top}d_\theta C_v).
 \label{drifteq}
\end{equation}
By \eqref{inv}, the right hand side of the equation for $h'$ is bounded by $e^{-(\kappa-2\mu)\ell+o(T)}$ together with its derivatives up to order $j$. Integrating from a fixed affine distance from the vertex, where $Y$ has a uniformly bounded inverse, gives $|\partial^\alpha h|\leq e^{o(T)}$. We now evaluate $h$ at the intersection with $\cN$. Projection along the ingoing geodesic onto $\cN$, followed by projection onto the space of its generators, restricts to an isomorphism $K$ on the two-dimensional space of angular variations. Hence at the intersection we have
\[
 \mathscr Y_\theta=K Y,\qquad
 \mathscr Y_v=K Yh+c_1C_v ,
\]
where $c_1$ is the projection of the radial vector. By transversality in a fixed smooth chart, the time of intersection, $K,K^{-1},c_1$ and their derivatives up to order $j$ are bounded by $e^{o(T)}$. In particular $|\partial^\alpha(h_L-h)|\leq e^{-(\kappa-\mu)\ell+o(T)}$ at the intersection. Integrating \eqref{drifteq} from this point gives the desired bound for $h-h_L$ since $\kappa>2\mu$. Differentiating the lower limit of integration gives boundary terms satisfying the same estimate.
\end{proof}

\subsubsection{The angular coordinates}
We first multiply $h_L$ by a smooth angular cutoff supported in the larger angular neighborhood and equal to one in a neighborhood of the closed cap under consideration. We extend this vector field by zero to the rest of the sphere of directions at the vertex and keep the notation $h_L$. For each $\theta$ we solve
\[
   \partial_v\Theta(v,\theta)=-h_L(v,\Theta(v,\theta)),\qquad \Theta(0,\theta)=\theta.
\]
As long as the angular variable remains in the region where the cutoff is one, the definition of $h_L$ gives $\mathscr Y(v,\Theta(v,\theta))=\mathscr Y(0,\theta)$. We use $\Theta(v,\theta)$ for the original direction corresponding to the new coordinates $(v,\theta)$. For any fixed $j$, the change of angular variables and its inverse have derivatives up to order $j$ bounded by $e^{o(T)}$ on an interval $|v|\leq e^{-o(T)}$ containing $\{|v|\leq5t^2\}$. Indeed, by \Cref{drift} we may choose the length of the interval sufficiently small compared to the reciprocal of a common upper bound for the required derivatives of $h_L$. The integrating factor in the equations for the derivatives of $\Theta$ is then bounded uniformly. Taking $T$ sufficiently large guarantees that the solutions starting on the smaller cap stay in the region where the cutoff is one for $|v|\leq5t^2$. The change of angular coordinates depends only on $(v,\theta)$ and is constant along each ingoing generator. In particular the angular cutoff introduces no derivative in the direction of the generators.

In the new coordinates the variation of the spatial position with respect to $v$ at fixed $\tau$ is given by
\[
             C_v e_z+\mathsf E Y(h-h_L),\qquad
             \mathsf E u=(-p^\top u,u).
\]
Here $Y,h$ are evaluated at $(v,\Theta(v,\theta))$ in the original coordinates. The matrix of angular variations is now $Y\Theta_\theta$. It follows from \Cref{drift} and the first equation in \eqref{drifteq} that the $v$ derivatives of both the position and the projective direction are bounded, together with their derivatives of any fixed order, by $e^{-(\kappa-2\mu)\ell+o(T)}$. On $\cN$ we denote by $w$ the original affine parameter and by $y$ the fixed angular coordinates of its generators. On the cone $C_v^-$ of \Cref{sec:idea of proof} the intersection with $\cN$ is given by
\[
                w=W(v,y),\qquad y=Y_0(\theta)=\mathscr Y(0,\theta).
\]
In particular, along a fixed generator of $\cN$ the affine separation in \Cref{sec:idea of proof} is $\Delta v_{\mathrm{in}}=W(v,y)-W(0,y)$, so that $D_T=\partial_v W(0,y)$. The one-form $dz+p^\top dy-Fd\tau$ in the original cylinder coordinates evaluates to $C_v$ on the variation of the intersection point, since it annihilates the ingoing generator and the angular variations. Its evaluation on $\partial_w$ is positive and uniformly bounded away from zero by transversality. Dividing the former by the latter we obtain
\begin{equation}
 W_v(v,Y_0(\theta))=e^{-\kappa T+o(T)},\qquad
 |\partial_{v,\theta}^{\,j}\log W_v(v,Y_0(\theta))|\leq e^{o(T)}
 \quad(j\geq1).
 \label{width}
\end{equation}
We emphasize that we will measure the size of perturbations of the initial data in the fixed coordinates $(w,y)$ on $\cN$.

\subsubsection{The outgoing optical function}
We first prescribe $x$ on $\{v=0\}$ by $x=-\log r$, up to a modification near $\cN$ described below. By our normalization $g_{rv}=2$, so that $-r_\tau=|g_{\tau v}|/2$ in the rescaled metric. In particular $-r_\tau$ is the product of $(L(\tau)/L(T))^2 C_v$ and a uniformly positive regular factor. Given any sufficiently small $\epsilon>0$, the estimates for the integral of $\beta$ on subintervals and the fact that $c'(\tau)\to0$ imply that for $\tau_1\leq\tau_2$,
\[
e^{(2-\kappa-\epsilon)(\tau_2-\tau_1)}
\lesssim\frac{-r_\tau(\tau_1)}{-r_\tau(\tau_2)}
\lesssim e^{(2-\kappa+\epsilon)(\tau_2-\tau_1)}.
\]
Integrating to the vertex and using \eqref{det} gives on the truncated cone
\[
             r=\exp((2-\kappa)\ell+o(T)),\qquad
              0<c_*\leq x_\tau\leq C_* .
\]
Let $x_L=-(2-\kappa)T+o(T)$ be the value of $x$ at the intersection of $\Gamma$ with $\cN$. The oscillation of $x$ on the cut of $\cN$ is bounded independently of $T$. Indeed, the times of intersection differ by a bounded amount, and the same holds for the integrals of $\beta$ by backwards contraction and the uniform low order estimates. Differentiating the integral for $r$ and dividing by $r$ gives a bound of $e^{o(T)}$ for all derivatives of positive order of $x$ on the cut, with uniform bounds at low orders.

We now subtract from $x$ the difference of its value on the cut and $x_L$, multiplied by a smooth cutoff in $x-x_L$ equal to one on the entire range of this difference. By choosing the transition interval sufficiently long, independently of $T$, we can ensure that $x_\tau>c_*/2$. The resulting function, still denoted by $x$, is constant on the cut.

To extend $x$ off $\{v=0\}$, we write the metric in the coordinates $(\tau,v,\theta)$ after division by $(L(\tau)/L(T))^2$ as
\[
 2M\,d\tau\,dv+n\,dv^2+2P_A\,dv\,d\theta^A+G_{AB}\,d\theta^A d\theta^B .
\]
Here $M$ is a negative regular multiple of $C_v$. Projecting orthogonally onto the tangent space of a section of the ingoing cone at fixed $\tau$, we obtain, for each fixed multi-index $\alpha$,
\begin{gather*}
 |\partial^\alpha(G^{-1})|\leq e^{2\mu\ell+o(T)},\quad |\partial^\alpha(G^{-1}P)|\leq e^{-(\kappa-2\mu)\ell+o(T)},\\
  n-P^\top G^{-1}P=c_2 C_v^2,\qquad |\partial^\alpha c_2|\leq e^{o(T)}.
\end{gather*}
Indeed, $G$ is the pullback by $Y\Theta_\theta$ of the spatial metric restricted to the image of $\mathsf E$. In the orthogonal complement the term $\mathsf E Y(h-h_L)$ drops out, leaving only the normal projection of $C_v e_z$.

The eikonal equation $g^{-1}(dx,dx)=0$ then takes the form
\begin{equation}
 x_v=\frac{n-P^\top G^{-1}P}{2M}x_\tau
       +(G^{-1}P)\cdot d_\theta x-\frac{M}{2x_\tau}G^{AB}x_Ax_B .
 \label{eik}
\end{equation}
All the coefficients on the right hand side and all their derivatives of fixed order are bounded by $e^{-(\kappa-2\mu)\ell+o(T)}$. We solve \eqref{eik} by the method of characteristics on an interval of length $e^{-o(T)}$ containing $\{|v|\leq5t^2\}$. More precisely, we take a common bound of size $e^{o(T)}$ for the required coefficient derivatives, the initial gradients and Hessians, and the reciprocals of the initial lower bounds. On an interval of length a sufficiently large inverse power of this bound, the gradient stays within half the initial margin and the differential of the projection of the characteristic flow differs from the identity by less than $1/2$. The differentiated equations have bounded integrating factors and sources bounded by $e^{o(T)}$. Thus the derivatives of positive order of $x$ are bounded by $e^{o(T)}$ and, by \eqref{eik}, those involving at least one $v$ derivative are bounded by $e^{-(\kappa-2\mu)\ell+o(T)}$. The same estimates hold for $\tau(x,v,\theta)$. By uniqueness of the outgoing null hypersurface emanating from the cut, $\{x=x_L\}$ coincides with $\cN$.

In the double null coordinates of \Cref{sec:null equations} our choice of angles gives $b=0$ on $\cN$. For use in the sequel we introduce the following functions of $x$,
\[
 d=-x/(2-\kappa),\quad D=e^d,\quad Q=e^{-\kappa d},\quad
 B_0=e^{\mu d},\quad W_0=e^{-(1-m)d}.
\]
Since $d=\ell+o(T)$, we may replace $\ell$ by $d$ in the exponents above at the expense of a factor $e^{o(T)}$. All these estimates extend to fixed neighborhoods of the endpoints up to constant factors. We now use the notation $G=\gamma/D^2$ and $L_c=\Omega^2/(D^2 Q)$. In the background solution we have, for every fixed multi-index $\alpha$,
\begin{align}
 |\partial^\alpha G|+|\partial^\alpha L_c|+|\partial^\alpha(L_c^{-1})|&\leq e^{o(T)},\qquad |\partial^\alpha(G^{-1})|\leq e^{o(T)} B_0^2,\notag\\
 |\partial^\alpha b|+|\partial^\alpha\partial_v G|&\leq e^{o(T)} QB_0^2,\notag\\
 |\partial^\alpha V|&\leq e^{o(T)} QB_0^4,\qquad |\partial^\alpha\eta|\leq e^{o(T)} B_0^2 . \label{atlas}
\end{align}
To see this, the mixed components of the metric after removing the conformal factor are $M\tau_x$ and $P_A+M\tau_A$. Since $\partial_\tau$ is null and orthogonal to the angular vectors, the induced metric still depends only on the spatial angular variations at fixed $\tau$. Their $v$ derivatives satisfy the improved estimate above. Substituting in the definition of $V$ in \Cref{sec:null equations} and using $\eta=d_\theta\log\Omega+\gamma b_x/(4\Omega^2)$ proves \eqref{atlas}. In particular, the powers of $B_0$ in these estimates are independent of the number of derivatives.

\subsection{The perturbation of the characteristic initial data}\label{sec:characteristic perturbation}
We are now in a position to prescribe the characteristic initial data. In view of \eqref{intro gain}, in order to obtain a fixed angular profile close to the vertex for all $T$, we divide the initial profile by the square root of the area density on the initial section. Denote by $J$ the area density of a section of the ingoing cone $\{v=0\}$ with respect to the standard metric $\angm$ on the sphere of directions at $q_T$. We set
\[
 J(x,\theta)=\frac{dA_{\gamma(x,0)}}{dA_{\angm}}.
\]
The factor $J^{-1/2}$ will arise naturally when solving the transport equation for the shear in \Cref{sec:approximate solution}. By \eqref{det} we have
\begin{equation}
 J^{-1/2}=W_0 e^{o(T)},\qquad
 |\partial_{x,\theta}^{\,j}\log J|\leq e^{o(T)}\quad(j\geq1).
 \label{area}
\end{equation}
Indeed, $J$ is given by $(L(\tau)/L(T))^2|\det Y|$ times a regular positive density. Changing the sections along the generators adds to their tangent vectors only multiples of the null generator. The estimates now follow from \eqref{det} and the bounds for the derivatives of $\tau$ in \Cref{sec:double null coordinates}. Near the vertex we have $J=r^2(1+O(r^2))$.

We fix a smooth symmetric trace-free endomorphism $E$ of the tangent bundle of the round sphere, supported in the angular neighborhood under consideration and nonzero on a smaller disk. We denote by $E_{\rm par}$ its parallel transport from the vertex along $\{v=0\}$ in the quotient of the tangent space of the cone by the null generator. At the intersection with $\cN$ we identify the two quotient spaces isometrically with the tangent space of the common cut. We extend $E_{\rm par}$ along each generator of $\cN$ by keeping its components constant in a smooth orthonormal frame for the background. Self-adjointness is preserved under conformal rescaling of the metric.
We note that the components of $E_{\rm par}$ in these frames and their derivatives in the parameters at the vertex are bounded by $e^{o(T)}$. In fact, in a regular orthonormal frame on the cylinder the connection matrix along the generator is skew-symmetric and its derivatives are bounded by $e^{o(T)}$. The assertion follows by differentiating the transport equation and using the orthogonality of the propagator in the variation of constants formula. The identification at the cut consists in adding to a representative a suitable multiple of the null generator, with denominator bounded away from zero by transversality. In particular, this operation does not involve the inverse of the angular Jacobian.

We fix $f\in C_c^\infty((1/4,3/4))$ such that $\int |f'|^2=1$ and introduce the notation
\[
 f_T(y)=W(0,y),\qquad D_T(y)=W_v(0,y),\qquad
 \xi=\frac{w-f_T(y)}{t^2D_T(y)},\qquad \theta=Y_0^{-1}(y).
\]
In the original coordinates $(w,y)$ on $\cN$ we prescribe the free conformal metric by
\begin{equation}
 \mathcal A_T=\frac{2t}{\sqrt{J(x_L,\theta)}} f(\xi) E_{\rm par}(w,\theta),
 \qquad \widehat\gamma_T=\widehat\gamma_*\exp(\mathcal A_T),
 \label{data}
\end{equation}
where $\widehat\gamma_T(X,Y)=\widehat\gamma_*(X,\exp(\mathcal A_T)Y)$. We extend $\mathcal A_T$ by zero outside the coordinate neighborhood. Since both supports are contained in the interior of their respective coordinate domains, the resulting metric is smooth and positive definite. Moreover, $\det\widehat\gamma_T=\det\widehat\gamma_*$ since $\tr\mathcal A_T=0$. We keep the lapse and the data on the initial sphere unchanged.

\begin{proposition}\label{launch}
For any fixed integer $k\geq1$, the perturbation of the free data given by \eqref{data} satisfies the following estimate in the fixed coordinates $(w,y)$ on $\cN$,
\begin{equation}
 \log\|\widehat\gamma_T-\widehat\gamma_*\|_{C^k}
       =\big[-1+m+k\kappa+(2k-1)\sigma\big]T+o(T).
 \label{initial}
\end{equation}
\end{proposition}
\begin{proof}
We set $A_T=t e^{-(1-m)T}$ and $d_T=t^2e^{-\kappa T}$. We first claim that for $i\geq1$,
\[
      |\partial_y^iY_0^{-1}|\leq e^{(2i-1)\mu T+o(T)}.
\]
For $i=1$ this follows from \eqref{inv} and transversality. For higher orders we differentiate $Y_0(Y_0^{-1}(y))=y$ and argue by induction. A product of $l\geq2$ derivatives of $Y_0^{-1}$ of total order $i$ is bounded by $e^{(2i-l)\mu T+o(T)}$. Multiplication by the inverse of the differential of $Y_0$ gives at most one additional factor $e^{\mu T+o(T)}$, as desired.

On the cut $\{w=f_T(y)\}$ the restriction of the contact form to $\cN$ is a nonzero multiple of $dw-df_T$. In particular, the components of $df_T$ evaluated at $Y_0(\theta)$ are the negatives of the ratios of the angular components of the form to its $w$ component. They are therefore bounded by $e^{o(T)}$ together with all their $\theta$ derivatives of fixed order. Together with \eqref{width}, \eqref{area} and the estimate for $Y_0^{-1}$, this gives
\[
 |\partial_y^i f_T|\leq e^{2(i-1)\mu T+o(T)},\qquad
 |\partial_y^i\log D_T|\leq e^{2i\mu T+o(T)}.
\]
Similarly, the derivatives of order $i$ of the coefficient of $f$ in \eqref{data} are bounded by $A_T e^{2i\mu T+o(T)}$. On the support of $f$ we have $|\xi|\leq1$. In differentiating $\xi$ to order $i$, the terms where a derivative falls on the numerator are bounded by $e^{o(T)} d_T^{-1}e^{2(i-1)\mu T}$, while all remaining terms are bounded by $e^{2i\mu T+o(T)}$. Since $2\mu<\kappa$, both contributions are bounded by $e^{o(T)} d_T^{-i}$. By the chain rule and the smoothness of the exponential near the zero matrix we obtain
\[
     \|\widehat\gamma_T-\widehat\gamma_*\|_{C^k(\cN)}
         \lesssim e^{o(T)}A_Td_T^{-k}.
\]

For the reverse inequality we fix $\theta$ with $E(\theta)\neq0$ and $\xi$ with $f^{(k)}(\xi)\neq0$. Such a $\xi$ exists since $f$ is nonzero and compactly supported. Evaluating $\partial_w^k\mathcal A_T$ at the corresponding point, the term where all derivatives fall on $f$ has size $A_Td_T^{-k}e^{o(T)}$. Each derivative falling on the smooth frame gives an additional factor $d_T$, up to subexponential factors, and the nonlinear terms in the exponential contain at least one additional factor $A_T$. This proves \eqref{initial}.
\end{proof}

\begin{lemma}\label{constrained metric convergence}
The induced section metrics $\gamma_T$ converge to $\gamma_*$ in $C^{S-1}(\cN)$.
\end{lemma}
\begin{proof}
We set $k=S-1$ and $q(\widehat\gamma)=|\partial_w\widehat\gamma|_{\widehat\gamma}^2/8$. Applying the upper bound in the proof of \Cref{launch} through order $k+1$ we obtain, for $0\leq i\leq k$,
\[
    \|q(\widehat\gamma_T)-q(\widehat\gamma_*)\|_{C^i(\cN)}\lesssim e^{o(T)}A_T d_T^{-i-1}(1+A_T/d_T).
\]
Indeed, expanding the inverse matrices around the fixed metric, terms containing two derivatives of the perturbation in the squared shear are bounded by $e^{o(T)} A_T^2d_T^{-i-2}$ after differentiation, whereas terms linear in the perturbation are bounded by $e^{o(T)} A_Td_T^{-i-1}$. For each fixed $y$ the support of $q(\widehat\gamma_T)-q(\widehat\gamma_*)$ has length at most $d_Te^{o(T)}$. Consequently
\[
   \|\partial_y^i(q(\widehat\gamma_T)-q(\widehat\gamma_*))\|_{L^\infty_yL^1_w}
     \lesssim e^{o(T)}A_Td_T^{-i}(1+A_T/d_T)=o(1),\qquad 0\leq i\leq k,
\]
where in the last step we used \eqref{choice}. We now differentiate the first order system for $(\Phi,\Phi_w)$ in \eqref{ray} with respect to $y$, keeping the affine lapse fixed. The coefficients are uniformly integrable in $w$ on each generator. Applying Gronwall's inequality successively in the number of angular derivatives gives convergence of both unknowns through order $k$ in $y$. For derivatives involving at least two $w$ derivatives of $\Phi$ we use \eqref{ray} directly. This proves the assertion since $\gamma=\Phi^2\widehat\gamma$. We note that the change in the area element may persist beyond the support of $\mathcal A_T$.
\end{proof}

\subsubsection{The initial data in the rescaled coordinates}
Substituting $v=t^2s$ on $\{x=x_L\}$ in \eqref{data}, we have the identity
\[
 \xi=s\int_0^1
      \frac{W_v(\rho t^2s,Y_0(\theta))}{W_v(0,Y_0(\theta))}\,d\rho .
\]
By \eqref{width}, $\xi=s+O(t^2 e^{o(T)})$, with the same estimate for the difference after any fixed number of derivatives in $(s,\theta)$. The Taylor coefficients in $t$ and the corresponding normalized remainders are bounded by $e^{o(T)}$ at every fixed order. Here we use in an essential way the choice of angular coordinates in \Cref{sec:double null coordinates}. Indeed the pullback of the free metric involves the same differential $dY_0$ for all $s$. In an orthonormal frame on $\{v=0\}$ the mixed components of the tensor are obtained from the fixed frame on $\cN$ by an isometry and a scalar area normalization. The preceding parallel transport argument gives subexponential bounds for the derivatives of this isometry. In particular the estimates for the coefficients of the initial shear do not lose powers of the singular values of $dY_0$.

The perturbed data agree with the background on a fixed interval in $s$ preceding the pulse. Since $S-1>100$, we may apply \Cref{local} on a fixed initial rectangle. It remains to follow the perturbation up to a neighborhood of $q_T$.

\section{The approximate solution}\label{approximation section}

The goal of this section is to construct an approximate solution of \eqref{vacuum equations} for the characteristic initial data of \Cref{sec:characteristic perturbation}. We recall that close to the vertex the perturbation of the conformal metric is of order $t$, while its derivative in $v$ is of order $t^{-1}$. For this reason, in expanding the solution in powers of $t$, we renormalize the shear by multiplying it by $t$ and leave the outgoing expansion unchanged. In particular, at order zero we obtain a homogeneous transport equation for the renormalized shear, and its square contributes to the Raychaudhuri equation at the same order.

\subsection{The Einstein vacuum equations in double null coordinates}\label{sec:null equations}
We recall the null structure equations that we will use to construct the approximate solution. In the double null coordinates $(u,v,\theta)$ with $u=x$, the metric and the normalized null vector fields take the form
\[
 g=-4\Omega^2du\,dv+
  \gamma_{AB}(d\theta^A-b^A dv)(d\theta^B-b^Bdv),\quad
 e_3=\Omega^{-1}\pp_u,\quad e_4=\Omega^{-1}(\pp_v+b).
\]
The angular coordinates are constant along $e_3$, so the shift $b$ occurs in $e_4$. This interchanges the two coordinate directions in the choice of shift relative to \cite{LR}. When passing to $u=-r$ near $q_T$ we make the corresponding change of lapse. We use the usual torsions $\eta,\bhe$ and write $Z=\log\Omega$ and $D_v=\pp_v+\La_b$. With $t$ as in \eqref{choice}, we set
\[
 U=\tfrac12\gamma^{-1}\pp_u\gamma,\quad
 V=\tfrac12\gamma^{-1}D_v\gamma,\quad
 H=t\widehat V,\quad P=\Omega^{-2}\tr V,\quad \bhe=2\nabla Z-\eta.
\]
Here $U=\Omega\underline\chi$ and $V=\Omega\chi$ with one index raised, and the hat denotes the trace-free part. In particular, $P=\Omega^{-1}\tr\chi$ and $H=t\Omega\widehat\chi$. Setting $D_s=\pp_s+\delta\La_b$, we obtain the following null structure equations
\begin{align}
 D_s\gamma &= 2t\,\gamma H+\delta\Omega^2P\gamma, \label{metric}\\
 D_s P &= -\Omega^{-2}\tr(H^2)-\tfrac12\delta\Omega^2P^2, \label{foc}\\
 \pp_u b &= 2\Omega^2\gamma^{-1}(\eta-\bhe), \label{shift}\\
 \pp_u H+[U,H]+\tfrac12\tr U\,H
 &=t\Omega^2\left[(\nabla\widehat\otimes \eta+
     \eta\widehat\otimes \eta)^\sharp-\tfrac12P\widehat U\right],\label{shear}
\end{align}
where $\sharp$ denotes raising one index and we follow Luk and Rodnianski in the definition of the symmetrized trace-free products. Replacing the projected derivative of the one-form $\eta$ by the Lie derivative gives the first of the following two equations for the torsion and the lapse,
\begin{align}
 D_s \eta={}&\delta V^\top \eta-\tfrac34\delta\Omega^2P(\eta-\bhe)
 -\tfrac12t H^\top(\eta-\bhe)\notag\\
 &+t\Omega\,\diver(\Omega^{-1}\gamma H)
      -\tfrac12\delta\Omega\,\nabla(\Omega P),\label{tors}\\
 \pp_u(D_s Z)={}&\delta\Omega^2(2\eta\cdot\bhe-|\bhe|^2+K_\gamma)
   -\tfrac12t\,\tr(H\widehat U)
     +\tfrac14\delta\Omega^2P\tr U . \label{lapse}
\end{align}
We recall that $\omega=-\tfrac12\Omega^{-1}D_v Z$ and $\underline\omega=-\tfrac12\Omega^{-1}\pp_u Z$. In particular, when deriving \eqref{lapse} the product of the two null derivatives of the lapse cancels upon differentiation of $D_vZ$. Similarly, in \eqref{shear} the term $2\underline\omega\widehat\chi$ cancels the contribution from differentiating $\Omega$ in $H$. We also note that \eqref{shift} implies $[\pp_u,D_v] Z=\Omega^2(|\eta|^2-|\bhe|^2)$, which accounts for the term $-|\bhe|^2$ in \eqref{lapse} and the term $-|\eta|^2$ when reversing the order of differentiation.

\subsection{The construction of the approximate solution}\label{sec:approximate solution}
In this section we construct an approximate solution to the Einstein vacuum equations in the region $0\leq s\leq4$. We first fix $T$ and consider $t$ as an independent parameter, with $v=t^2s$. We expand the difference of the unknowns and the corresponding quantities of the background solution at the same value of $v$. We will take $t=e^{-\sigma T}$ only after estimating the coefficients of this expansion. On $\{v=0\}$ we prescribe the background data, while on $\cN$ we prescribe \eqref{data} and keep the lapse and the shift equal to their background values. We recall that $b=0$ on $\cN$ by \Cref{sec:double null coordinates}.

We first determine the initial values of the coefficients of $H$. We write $Y=Y_0$ and denote by $F=(d_\theta Y)^*\widehat\gamma_T(W,Y)$ the pullback of the free metric to $\{x=x_L\}$. Since the induced metric is degenerate in the direction of the generators of $\cN$, no derivatives of $W$ appear in this expression. For $L=\partial_v+b$ we have $LY=0$ and $LW|_{v=0}=D_T\circ Y_0$. Writing the induced section metric as $aF$, we obtain from the trace-free part and the trace of \eqref{metric}, respectively,
\[
 H_L=\frac1{2t}(F^{-1}D_sF)^{\tf},\qquad
 D_s\log a=t^2\Omega^2P-\tfrac12\tr(F^{-1}D_sF).
\]
We fix $a$ at $v=0$ by the background normalization. By uniqueness for \eqref{metric} on $\cN$, we recover the prescribed conformal metric at each order of the expansion. In particular, \Cref{sec:characteristic perturbation} gives $H_{L,0}=J^{-1/2}f'(s)E_{\rm par}$.

We describe the order in which we determine the coefficients of degree $j$. Using $t^2V=tH+\tfrac12t^2\Omega^2P I$, we see that only coefficients of strictly lower degree enter the right hand sides of \eqref{metric}, \eqref{tors} and \eqref{lapse}. We first integrate the mixed equation in $x$ from $\cN$ with the prescribed initial value of $D_s Z$. Integration in $s$ from $s=0$ then determines the coefficients of the metric, torsion and lapse. Next we integrate \eqref{shift} from $\cN$ to determine $b_j$. At this point \eqref{shear} is a linear transport equation in $x$ for $H_j$, whose initial value on $\cN$ was determined independently of the area factor $a$. Finally, integration of \eqref{foc} in $s$ gives the coefficient of $P$. Since $\pp_x+U$ is compatible with the section metric, $H$ remains self-adjoint and trace-free. The same procedure with zero perturbation gives the expansion of the background solution. In particular, the coefficients of the differences vanish on a neighborhood of $s=0$ and outside the angular support of the perturbation.

We now estimate these coefficients. Recall the definitions $G=\gamma/D^2$, $L_c=\Omega^2/(D^2Q)$ and set $P_c=D^2 QP$, so that $\Omega^2P=L_cP_c$. Let $e$ be the matrix whose columns are the components in the angular coordinates of a parallel orthonormal frame on $\{v=0\}$. We set $M_0=D e$ and use the same matrix for all values of $v$. Thus
\[
 \bar G=M_0^\top G M_0,\qquad
 \bar H=M_0^{-1}H M_0,\qquad \bar U=M_0^{-1}U M_0,\qquad.
\]
For every fixed multi-index $\alpha$, we have
\[
 |\partial^\alpha M_0|\leq e^{o(T)} B_0,\qquad |\partial^\alpha(M_0^{-1})|\leq e^{o(T)}, 
\]
where the last two estimates follow from \eqref{inv} and the isometric identification of the quotient spaces in \Cref{sec:characteristic perturbation}. Moreover $|\partial^\alpha\bar U_0|\leq e^{o(T)}$. Indeed, the matrix of angular Jacobi fields in an orthonormal frame is given by the product of the physical scale, a regular matrix and $Y$. Its logarithmic derivative involves $Y'Y^{-1}$, estimated in \Cref{sec:cones}, and the first derivatives of the metric, followed by the change to the affine parameter. A change of section along the generators contributes only multiples of the generator. Since the frame is parallel, we have
\[
              M_0^{-1}\partial_x M_0=(D_x/D)I-\bar U_0.
\]
By construction the coefficient of degree zero of $\bar G$ is the identity. In view of \eqref{atlas}, the higher coefficients of the background $\bar G$ and their derivatives of any fixed order are bounded by $e^{o(T)}QB_0^4$. The analogous bound for $\bar H,P_c$ is $e^{o(T)}QB_0^6$, and the coefficient of degree zero of the background $\bar H$ vanishes.

\begin{lemma}\label{coeff}
Denote by $\Delta$ the difference between a coefficient in the above expansion and the corresponding coefficient of the background solution evaluated at $v=t^2s$. Then, for every fixed degree of the expansion and every fixed multi-index $\alpha$, we have
\begin{align}
 |\partial^\alpha\Delta\bar G|+|\partial^\alpha\Delta\log L_c|+|\partial^\alpha\Delta\bar U|+|\partial^\alpha\Delta\bar H|
    &\leq e^{o(T)} W_0,\notag\\
 |\partial^\alpha\Delta\eta| &\leq e^{o(T)} W_0 B_0^{20},\notag\\
 |\partial^\alpha\Delta b| &\leq e^{o(T)} W_0 Q B_0^{30},\notag\\
 |\partial^\alpha\Delta P_c| &\leq e^{o(T)} W_0 Q B_0^{10}.
 \label{recursive}
\end{align}
Here $\eta$ and $b$ are expressed in the angular coordinates. The $o(T)$ errors may depend on the degree and on $\alpha$.
\end{lemma}

\begin{proof}
We argue by induction on the degree. It is important that the exponents in \eqref{recursive} be independent of the degree, since a fixed exponential loss at each step would be incompatible with \eqref{choice}. We carry out the estimates with any fixed number of derivatives of the indicated components, using the estimates at higher orders of differentiation for the preceding degrees whenever necessary. Integration in $s$ preserves each of the bounds in \eqref{recursive}. Since $W_0 Q^i B_0^l$ is increasing in $x$ for $i\geq0$ and $0\leq l\leq100$, the same holds for integration from $x_L$ to $x$. We will repeatedly use the inequalities
\[
    W_0\lesssim Q,\qquad QB_0^{100}\lesssim1.
\]

We first record some consequences of the estimate for $\bar G$ at the preceding degrees. Expanding the inverse around the identity gives $|\partial^\alpha(\bar G^{-1})|\leq e^{o(T)}$ and $|\partial^\alpha\Delta(\bar G^{-1})|\leq e^{o(T)}W_0$. Returning to the angular coordinates gives
\begin{align*}
|\partial^\alpha G| &\leq e^{o(T)},& |\partial^\alpha(G^{-1})|&\leq e^{o(T)}B_0^2,\\
|\partial^\alpha\Delta G|&\leq e^{o(T)}W_0,&|\partial^\alpha\Delta(G^{-1})|&\leq e^{o(T)} W_0 B_0^2.
\end{align*}
The Christoffel symbols of $G$ are therefore bounded by $e^{o(T)}B_0^2$ and the Gauss curvature by $e^{o(T)}B_0^6$, with an additional factor $W_0$ for their differences. Here and below the same estimates apply after any fixed number of derivatives, by the product rule. Indeed, the curvature is a sum of contractions of the form $G^{-1}(\partial\Gamma+\Gamma\Gamma)$, where the differentiated inverse has already been estimated. Changing the frame of an endomorphism in either direction introduces at most a factor $B_0$, independently of $|\alpha|$. Finally, differentiating $\gamma=D^2 M_0^{-\top}\bar G M_0^{-1}$ and using the identity for $M_0^{-1}\partial_x M_0$, we obtain the estimate for $\Delta\bar U$ from that for $\Delta\bar G$ at the same degree.

We now follow the order of integration described above. In \eqref{metric} the differences of both $\bar G\bar H$ and $L_cP_c\bar G$ are bounded by $e^{o(T)}W_0$. For the Lie derivative we first work in the angular coordinates. By \eqref{atlas} the background shift is bounded by $e^{o(T)}QB_0^2$ and by induction its difference is bounded by $e^{o(T)}W_0QB_0^{30}$. Expressing the resulting two-tensor in the parallel frame, we obtain a bound of $e^{o(T)}W_0QB_0^{32}$ for the difference. Integration from $s=0$ proves the estimate for $\Delta\bar G$.

In \eqref{tors} we substitute $\delta V=tH+\frac12t^2L_cP_c I$. The difference of the terms containing a derivative of the shear is bounded by $e^{o(T)}W_0B_0^6$. Indeed, after cancellation of the factor $D^2$, the divergence involves one inverse metric, at most one Christoffel symbol and the shear in angular coordinates. The terms involving $\Delta \eta$ or $\Delta\bhe$ multiplied by the background shear or trace are bounded by $e^{o(T)}W_0 B_0^{20} QB_0^7$.

For the remaining products we use $|\eta|+|\bhe|\lesssim e^{o(T)}B_0^2$ and $\Delta H\lesssim e^{o(T)}W_0 B_0$ in angular coordinates, since $W_0 B_0^{20}\lesssim1$. The gradient of the trace term involves only $P_c,L_c$ and their angular derivatives. Finally, the difference of the Lie derivatives of $\eta$ along the shift is bounded by $e^{o(T)}W_0 QB_0^{32}$. Integrating in $s$ gives the estimate for $\Delta \eta$.

In \eqref{lapse} we compute the contraction of $H$ and $U$ in the parallel frame. All the other contractions of angular indices contain either $\Omega^2\gamma^{-1}=QL_cG^{-1}$ or $\Omega^2K_\gamma=QL_cK_G$, so their differences are bounded by $e^{o(T)}W_0QB_0^{26}$. The differences of the trace product and of the shift applied to $Z$ are bounded by $e^{o(T)}W_0$. Integrating first in $x$ with the prescribed lapse and shift on $\cN$ and then in $s$ with the prescribed initial value on $\{v=0\}$, we obtain $\Delta\log L_c\lesssim e^{o(T)}W_0$. The difference of the right hand sides of \eqref{shift} is now bounded by $e^{o(T)}W_0QB_0^{22}$ by the estimates for the inverse metric and the torsion. Integration in $x$ gives the desired bound for $\Delta b$.

We next consider \eqref{shear}. In the parallel frame the transport operator at degree zero is $\partial_x+\frac12\tr U_0$. We denote by $F$ the difference of the source terms after moving this operator to the left hand side. All terms involving changes of $U$ multiplied by a shear are bounded by $e^{o(T)}W_0$, including the products of positive degree background coefficients of $\bar U$ with $\Delta\bar H$. The same estimate holds for the difference of $L_cP_c\widehat{\bar U}$. The angular terms contain the factor $Q L_c$, one inverse metric, at most one connection coefficient or a second torsion factor, and the change of frame. Their difference is bounded by $e^{o(T)}W_0 Q B_0^{30}$. Thus $F\lesssim e^{o(T)}W_0$. On $\cN$ we have $\Delta\bar H(x_L)\lesssim e^{o(T)}W_0(x_L)$ by the formula for $H_L$ and \Cref{sec:characteristic perturbation}. The division by $t$ in that formula only shifts the degree by one since the perturbation of the free metric contains a factor $t$.

Since $\partial_x\log J=\tr U_0$, we can integrate the equation for the difference of the shear coefficients explicitly,
\[
  \sqrt{J(x)}\,\Delta\bar H(x)
   =\sqrt{J(x_L)}\,\Delta\bar H(x_L)
      +\int_{x_L}^x\sqrt{J(y)}\,F(y)\,dy .
\]
By \eqref{area}, both the boundary term at $x_L$ and the integrand are bounded by $e^{o(T)}$. As the length of the interval of integration is $O(T)$, this gives $\Delta\bar H\lesssim e^{o(T)}W_0$. This is where we use the precise dependence of the shear on the area element.

Finally, we rewrite \eqref{foc} as
\[
 D_sP_c=-L_c^{-1}\tr(\bar H^2)-\tfrac12t^2L_cP_c^2.
\]
The difference of the quadratic shear terms is bounded by $e^{o(T)}W_0(QB_0^6+W_0)$. The same bound holds for the difference of the quadratic trace terms since $P_c\lesssim e^{o(T)}QB_0^6$. The two contributions to the difference of $b\cdot d P_c$ are bounded by $e^{o(T)}W_0 Q^2B_0^{36}$ and $e^{o(T)}W_0 Q^2B_0^{12}$, respectively. Both are bounded by $e^{o(T)}W_0 Q B_0^{10}$. Integration in $s$ gives the estimate for $\Delta P_c$. This completes the induction, starting from the prescribed data on $\{v=0\}$ and the first coefficient of the shear on $\cN$. Differentiating the integral formulas in the angular coordinates gives the stated derivative estimates by the same product bounds. For derivatives in the variables of integration we use the equations themselves.
\end{proof}

\paragraph{Transport of the shear and the change in the outgoing expansion.}
At degree zero the right hand side of \eqref{shear} vanishes. In the parallel frame the commutator is absorbed by the differentiation of the frame, and $\pp_x\log J=\tr U_0$. We therefore have
\begin{equation}\label{leading transport}
 \pp_x\big(J^{1/2}\bar H_0\big)=0,\qquad
 H_0(x,s,\theta)=J(x,\theta)^{-1/2}\,f'(s) E_{\rm par}(x,\theta).
\end{equation}
For the second identity we used the initial value at $x=x_L$ computed at the beginning of this section. In particular, the factor $J_{\rm in}^{-1/2}$ in \eqref{data} is exactly cancelled by transport. The coefficient $H_0$ vanishes both before and after the pulse. The change in the outgoing expansion persists after the pulse.

We use the coordinate $u=-r$ near the vertex, so that $\Omega_0=1$. Denoting $M(\theta)=|E(\theta)|^2$ and integrating the equation of degree zero in \eqref{foc} up to $s=3/2$ we obtain
\begin{equation}
 P_0(r,3/2,\theta)=\tr\chi_{\rm bg}(r,0,\theta)-
               M(\theta)/J(r,\theta).
 \label{drop}
\end{equation}
Indeed, $\tr(H_0^2)=|f'(s)|^2 M/J$, where $J$ is evaluated on $\{v=0\}$. The term involving the shift in \eqref{foc} has strictly positive degree, so \eqref{drop} follows from $\int|f'|^2\,ds=1$. In particular, changing $E$ to $-E$ reverses the sign of the leading shear and gives exactly the same decrease in the expansion. This decrease is bounded away from zero on any fixed annulus near the vertex in the directions where $M$ has a positive lower bound.

\begin{remark}
We verify that the prescribed lapse on $\cN$ agrees with the original choice of characteristic data. Let $u_0$ be the original outgoing optical function and write $dx=\lambda_0\,du_0$ on this null hypersurface. Since both optical gradients are affinely parametrized geodesic vector fields, $\lambda_0$ is constant along each generator. Its value is determined at the initial cut, where the data agree with the background. Apart from the constant rescaling of the metric, the squared lapse on $\cN$ changes by the factor $\lambda_0^{-1}dw/dv$ along a generator. This factor is the same for the perturbed and background data. Thus keeping the original lapse fixed gives precisely the prescribed lapse in the new coordinates. The shift on $\cN$ is determined by the prescribed angular coordinates along the generators.
\end{remark}

\subsubsection{The remaining components of the Einstein vacuum equations}\label{sec:remaining equations}
We show that the equations in \Cref{sec:null equations} suffice to make every coefficient of the Ricci tensor vanish. In this subsection we write $N=\partial_u$, $L=\partial_v+b$, $h=\Omega^2$, so that $g(N,L)=-2h$. We denote by $\mathcal D$ the spacetime connection and use $A$ for a coordinate angular vector. By the Koszul formula,
\begin{align*}
 \mathcal D_NL&=2h\eta^\sharp,&\mathcal D_LN&=2h \bhe^\sharp,\\
 \mathcal D_AN&=U(A)+\eta_A N,&\mathcal D_AL&=V(A)+\bhe_A L,\\
 \mathcal D_NN&=2(NZ)N,&\mathcal D_LL&=2(LZ)L,\\
 \mathcal D_A\partial_D&=\nabla_A\partial_D+
     \frac{(\gamma V)_{AD}N+(\gamma U)_{AD}L}{2h}.
\end{align*}
We also have $\mathcal D_L\partial_A=\mathcal D_A L-[\partial_A,b]$. In the first identity we used \eqref{shift} to identify the torsion of the metric. Computing the curvature and contracting, we obtain
\[
 \Ric(L,L)=-L\tr V+2(LZ)\tr V-\tr(V^2),\qquad
 \Ric(L,\cdot)|_S=\diver(\gamma V)-d\tr V+(\tr V) \bhe-D_v \eta .
\]
The first expression vanishes by \eqref{foc} and the second by \eqref{tors} and $\bhe+\eta=2dZ$. For the trace-free part of the angular components, raising one index and using the induced connection along $N$, we have
\[
 (\Ric|_S)^{\tf,\sharp}=
 h^{-1}\left(\partial_u\widehat V+[U,\widehat V]
 +\tfrac12\tr U\,\widehat V+\tfrac12\tr V\,\widehat U\right)
    -(\nabla\widehat\otimes \eta+\eta\widehat\otimes \eta)^\sharp ,
\]
which vanishes by \eqref{shear}. With the convention $R_{abcd}=g(R(e_a,e_b)e_d,e_c)$, in a frame consisting of $e_3=N/\Omega$, $e_4=L/\Omega$ and an orthonormal frame on the sections, we obtain
\[
 R_{3434}=-4h^{-1}\partial_u(L Z)+4(2\eta\cdot \bhe-|\bhe|^2),
 \qquad R_{1212}=K_\gamma+\frac{\tr U\tr V-\tr(UV)}{2h}.
\]
In particular, \eqref{lapse} implies that $\Ric_{34}+\tr_S\Ric=R_{3434}/2+2R_{1212}$ vanishes. These computations are local, so they also apply to Taylor polynomials up to the errors in the corresponding equations.

We denote by $\mathcal E$ the Einstein tensor and set
\[
 C=\mathcal E(N,L),\qquad T_A=\mathcal E(N,\partial_A),\qquad
 W=\mathcal E(N,N).
\]
By the identities just established, $\mathcal E(L,L)=\mathcal E(L,\partial_A)=0$ and $\mathcal E|_S=-C\gamma/(2h)$. We use the contracted Bianchi identities to obtain successively
\begin{align}
 L(C/h)&=0,\notag\\
 D_v T+(\tr V)T&=0&&\text{once } C=0,\label{bianchi}\\
 L W+(\tr V)W&=0&&\text{once } C=T=0.\notag
\end{align}
Indeed, contracting the divergence against $L$, we obtain the derivative of $C/h$ from the two null contractions. In the angular contraction the normal part of $\mathcal D_A\partial_D$ and the term $\mathcal D_A L$ contribute $-(\tr V)C/(2h)$ and $+(\tr V)C/(2h)$, respectively. After proving $C=0$, the terms $V_A{}^D T_D$ cancel between the null and angular contractions. Finally, when $T=0$, the normal part of $\mathcal D_A\partial_D$ contributes $-(\tr V)W/(2h)$.

Since the data agree with the background before the pulse, all three quantities vanish in a neighborhood of $s=0$. Multiplying \eqref{bianchi} by $t^2$, we obtain transport equations in $s$ in which $t^2V$ has strictly positive degree. Starting with the lowest power of $t$ in the Laurent expansion, which may be negative, we conclude successively that all the coefficients vanish.

\begin{remark}
For any fixed degree this argument uses only finitely many derivatives of the initial data. Indeed, one spatial differentiation of a coefficient equation requires one additional derivative of the data, and each step of the recursion uses at most two angular derivatives and one $x$ derivative of previously determined terms at a time. The order in which the equations are solved at each degree is fixed. Thus the number of derivatives required depends only on the degree of the last coefficient and the number of subsequent differentiations. We can carry out the recursion four degrees further to allow for the two $v$ derivatives, with a further finite number of degrees for the identities above, before truncating the expansion. In particular, we never use convergence of an infinite series.
\end{remark}

\subsection{The approximate solution in rescaled coordinates}\label{sec:rescaled approximation}
In this section we use the construction of \Cref{sec:approximate solution} to obtain an approximate solution of the Einstein vacuum equations. More precisely, we evaluate the background solution at $v=t^2s$ and add to $G,\log L_c,b$ the Taylor polynomials of degree $N$ of the corresponding differences. We denote by $\ga$ the metric obtained by substituting these quantities in the expression for the metric in double null coordinates. Throughout the proof we fix $p=8$. We will choose $N$ sufficiently large in \Cref{sec:exact spacetime}. By \Cref{sec:background}, we can estimate any fixed number of derivatives of the smooth background solution. In particular, we can first choose $N$ and then determine the number of derivatives we need.

In order to estimate the Ricci curvature of $\ga$, we introduce the following change of coordinates and rescaling of the metric. Given a point $(x_*,0,\theta_*)$ on $v=0$, we work in a local angular coordinate system and set
\begin{equation}
 s'=\lambda s,\quad z=x+s',\quad
 \theta=\theta_*+\sqrt{\delta/\lambda}\,\Omega_*\gamma_*^{-1/2}Y,
 \qquad \widetilde g=\frac{\lambda}{\delta\Omega_*^2}\,g .
 \label{boost}
\end{equation}
Here the subscript $*$ denotes evaluation at $(x_*,0,\theta_*)$. We will choose $\lambda\in(0,1)$ sufficiently small depending on the background. We consider bounded intervals in $x$ and balls of bounded radius in the $Y$ coordinates, which we allow ourselves to enlarge by a fixed amount. We note that the norm of the linear part of the angular change of coordinates in \eqref{boost} is bounded by $t e^{o(T)}$ uniformly in the region under consideration. The leading order term of the rescaled metric is given by
\begin{equation}
 g_R=-4a(x)dx\,ds'+\mathsf G(x)_{AB}\,dY^A dY^B,\quad
 a=\Omega^2(x,0,\theta_*)/\Omega_*^2,\quad
 \mathsf G=\gamma_*^{-1/2}\gamma(x,0,\theta_*)\gamma_*^{-1/2}.
 \label{rosen}
\end{equation}

We first show that the approximation by \eqref{rosen} is uniform in the choice of $(x_*,\theta_*)$. We recall that on any bounded interval in $x$, each of $D,Q,B_0$ is comparable to its value at $x_*$. By \eqref{atlas}, the norm of the angular change of coordinates is bounded by $e^{o(T)} tQ^{1/2}B_0$. Thus, on each of the above balls, the variation of the angular part of the metric on $v=0$ at fixed $x$, upon multiplication on both sides by the normalizing matrices in \eqref{rosen}, is bounded by $e^{o(T)} tQ^{1/2}B_0^3$. The same bound holds after differentiation. Indeed, for the terms where all the derivatives fall on $x$ we use the fundamental theorem of calculus in the angular directions once more. Similarly, using the estimates for the derivatives of the logarithm of the lapse we get that the ratio of the lapses on $v=0$ has derivatives of size $e^{o(T)}$ and varies by at most $tQ^{1/2}B_0 e^{o(T)}$ on each ball. The shift in the rescaled coframe is bounded by $e^{o(T)} tQ^{1/2}B_0^2$.

For the terms in the expansion of the background containing a positive power of $v$, we gain a factor of $t^2$ in addition to the bound $QB_0^2$ for $\partial_vG$. On the other hand, the difference between the approximate solution and the background in the expression for $G$ is bounded by $e^{o(T)} tW_0$ and consequently by $e^{o(T)} tW_0B_0^2$ upon rescaling. The remaining terms satisfy the same or better estimates by \Cref{coeff}. We emphasize that these estimates hold for each of the differentiated factors, with the powers of $B_0$ independent of the number of derivatives. In particular, all the positive powers of $B_0$ appearing above are absorbed by either $Q^{1/2}$ or $W_0$.

It follows that for any fixed $\lambda$ the difference between the rescaled metric and \eqref{rosen} converges to zero in $C^{420}$ as $T\to\infty$. We will prove uniform bounds for \eqref{rosen} and its inverse in \Cref{sec:background estimates}. We explain here how these bounds imply estimates for the $x$ derivatives up to the order needed in the energy estimates, with constants depending on the background. Indeed, by the equation for the frequency, $d\tau/dx$ and its low order derivatives are bounded. Thus in a parallel frame on the screen the matrix $\mathcal K$ of the curvature in the Jacobi equation in an affine parameter multiplied by $r^2$, together with its low order derivatives in $-\log r$, is bounded by the estimates on the cylinder. In this frame the Jacobi equation takes the form
\[
    J_{xx}+J_x+\mathcal K J=0.
\]
By the estimate for lengths in \Cref{sec:background estimates}, the normalized matrix $J$ is bounded on each enlarged unit interval. By variation of constants on a sufficiently short interval of fixed length, we get a bound for $J_x$. We then differentiate the equation to estimate the higher derivatives. At any fixed higher order the same argument gives a bound of the form $e^{o(T)}$, which suffices for our purposes. Near the initial hypersurface we use the reparametrization of \Cref{sec:double null coordinates}. Here we work on a fixed regular portion of the cylinder where all the required time derivatives are uniformly bounded, and the change in $x$ along each generator is bounded.

We will omit the tilde when taking norms in the coordinates \eqref{boost}. We claim that
\begin{equation}
 \sn{\Ric(\ga)}_{C^{416}}\leq C_* t^{N-8}.
 \label{residual}
\end{equation}
In order to prove \eqref{residual}, we replace $t$ by $t'$ in the formal expression for the metric, in the relation $v=(t')^2s$ and in the change of frame in \eqref{boost}. We keep both the center of the chart and the angular point at which we evaluate the derivatives fixed. Thus each $Y$ derivative is a linear combination of angular derivatives with a factor $t'$ and we do not have to Taylor expand the angular argument. The mixed component is $-2\Omega^2/\Omega_*^2$, the angular components are obtained by multiplication by the two inverse square roots in \eqref{rosen}, and the shift in this coframe is $t'\gamma_*^{1/2} b/(\sqrt{\lambda}\Omega_*)$. By the estimates above, all the derivatives of fixed order of these expressions are bounded by $e^{o(T)}$ for $0\leq t'\leq t$. The same holds for the inverse metric by the uniform invertibility of \eqref{rosen}.

By \Cref{sec:remaining equations}, the coefficients of the Ricci tensor up to degree $N-4$ vanish, where we have allowed for two derivatives in $v$ before rescaling. Taylor's formula with integral remainder gives a bound of $t^{N-3}e^{o(T)}$, also after commuting up to $416$ derivatives in the rescaled coordinates. This proves \eqref{residual}. We note that the Ricci tensor vanishes identically before the pulse and outside its angular support.

\section{Estimates for the perturbed spacetime and trapped surface formation}\label{estimates section}

In this section, we prove that the solution of \eqref{vacuum equations} arising from the characteristic initial data of \Cref{sec:characteristic perturbation} is well approximated by the solution constructed in \Cref{approximation section}. The main difficulty is to obtain an energy estimate in which the constant in the exponent is independent of the order $N$ of the approximation. Finally, in \Cref{sec:trapping} we use the $C^1$ estimate for the difference of the two metrics on a fixed annulus, after undoing the changes of coordinates of \Cref{sec:rescaled approximation}, to prove the formation of a trapped surface.

\subsection{Estimates for the background and the characteristic initial data}\label{sec:background estimates}
The purpose of the following lemma is to bound the change in length of a Jacobi field tangent to the sections of the cone on intervals of unit length in $-\log r$. It is important for the argument of \Cref{sec:exact spacetime} that the constant in this estimate be independent of the choice of the background.
\begin{lemma}\label{affine optical bound}
Let $r$ be an affine parameter on a generator of the smooth portion of the cone, increasing towards the past and vanishing at the vertex. Assume that there are no focal points up to $r=r_{\max}$, and denote by $B$ the second fundamental form on the screen corresponding to $\partial_r$. Then, for any $a>0$ such that $2ea<r_{\max}$, we have
\[
 \int_a^{ea}|rB|^2\,\frac{dr}{r}\leq 8 .
\]
\end{lemma}
\begin{proof}
Denoting $\theta=\tr B$, we have by the Raychaudhuri equation
\[
    \theta'=-|B|^2\leq-\tfrac12\theta^2,\qquad -\frac{2}{r_{\max}-r}\leq\theta\leq\frac{2}{r}.
\]
Indeed, the upper bound follows from the asymptotics at the vertex, while a violation of the lower bound would imply blow-up of the expansion before $r_{\max}$. In particular $|r\theta|\leq2$ on $[a,ea]$. Integrating by parts, we get
\[
\int_a^{ea}|rB|^2\frac{dr}{r}=-[r\theta]_{a}^{ea}+\int_a^{ea}\theta\,dr\leq 4+2\log e=6,
\]
which proves the desired estimate.
\end{proof}

We recall that $\mathsf G(x_*)=I$. For a fixed angular vector we integrate the logarithmic derivative of its squared length. Applying Cauchy-Schwarz and \Cref{affine optical bound} on finitely many unit intervals gives universal upper bounds for $\mathsf G$ and its inverse on every interval $I$ of length at most four containing $x_*$ and away from the initial collar. By the same argument and the definition of $x$ we get
\[
 \int_I |\mathsf G'(x)|\,dx\leq C,\qquad a(x)=e^{x_*-x}.
\]
In particular, $z$ is a time function with uniform bounds for the principal part of the energy and for the speeds of propagation. We allow the constants to depend on the background on the initial and final collars, which have total length bounded independently of $T$. By \Cref{sec:rescaled approximation}, the derivatives of $\mathsf G$ up to order $p+3$ are bounded by constants depending on the background. We will also use the higher order estimates there near the initial hypersurface to correct the approximate solution.

In applying the energy estimates we work on one angular ball at a time. Indeed, on each hypersurface of constant $z$ the region $0\leq s'\leq 4\lambda$ is contained in $|x-z|\leq4\lambda$. Thus on each such ball we have
\[
 \sup_{s',Y}|\partial\ga|(z)
 \leq |g_R'(z)|+4\lambda C_*+o_{T\to\infty}(1),
\]
where we have slightly enlarged the interval on $v=0$. Here $C_*$ bounds the second derivatives of the leading order metric independently of $\lambda$, and the error tends to zero uniformly in the centers for fixed $\lambda$. We choose $\lambda$ sufficiently small so that $4\lambda C_*\leq1$. Denoting the left hand side by $K_1(z)$, we obtain a universal bound for its integral in $z$ on each unit interval away from the two collars. It is essential here that we take the supremum over the centers of the balls \emph{after} integrating in $z$, since the preceding argument only bounds an integral along a fixed generator. For the higher derivatives the bounds are uniform in the choice of the interval but may depend on the background.

We next compare the coordinates on two consecutive intervals. Since $x,s'$ are the same in all the charts, the change of coordinates is affine in $Y$. The length estimate above and the $o(1)$ variation on the enlarged angular balls give universal bounds for its linear part and its inverse, as well as for the ratio of the two constant metric rescalings and its reciprocal. Consequently a derivative of a given order transforms into a linear combination of derivatives of the same order. A ball enlarged by the speed of propagation over one unit interval can be covered by a universally bounded number of balls for the preceding interval. We can allow the centers to vary continuously and take a finite subcover for this estimate. We first fix the enlargement of the balls and then take $T$ sufficiently large for the estimates on the coefficients to hold. Only a bounded number of these changes of coordinates involve the initial or final collars.

To summarize, on every unit interval disjoint from the two collars, the rescaled metric and its inverse are bounded by a universal constant $C_0$, and $dz$ is uniformly timelike, by the preceding argument and the convergence to \eqref{rosen}. We do not require smallness of any derivative of the metric on the cylinder. The center of each angular coordinate system is fixed throughout the energy estimate on that interval.

We will now modify the approximate solution near the initial hypersurface to ensure compatibility with the characteristic data. This will allow us to avoid estimating derivatives transversal to a null hypersurface from the flux through that hypersurface.

\subsubsection{The transversal derivatives on the initial hypersurface}\label{sec:transversal derivatives}
In this subsection we denote by $a_0$ the metric constructed in \Cref{sec:rescaled approximation}. We set $\epsilon_T=t^{N-8}$ and $m_0=58$. While $p=8$ suffices for the energy estimates, to identify the spacetime we construct with a region of the maximal development in \Cref{sec:maximal development}, we will apply \cite[Theorem~8.3]{II}, which requires a $C^{40}$ metric in a $C^{41}$ atlas. We point out that we only need this higher regularity for each fixed $T$, without any uniform bounds as $T\to\infty$. We work in the coordinates \eqref{boost} centered at $x_L$, with $q=s'$ the outgoing parameter. We enlarge each angular ball by a fixed amount so that the characteristics on $x=x_L$ remain in the coordinate neighborhood. The constants below may depend on the background and $\lambda$, and are independent of $T$.

\begin{lemma}\label{launchjets}
There exists a metric $a$ in double null coordinates, coinciding with $a_0$ outside a fixed neighborhood of $x=x_L$, which induces the prescribed characteristic data on $x=x_L$ and agrees with the background in the same neighborhoods before the pulse and outside its angular support. In the coordinates \eqref{boost} we have
\begin{equation}
 \|a-a_0\|_{C^{55}}\leq C_*\epsilon_T,\qquad
 \|\Ric(a)\|_{C^{53}}\leq C_*\epsilon_T,\qquad
 \partial^\nu\Ric(a)|_{x=x_L}=0\quad (|\nu|\leq 53).
 \label{flat}
\end{equation}
Here metric norms include the constant rescaling of \eqref{boost}.
\end{lemma}
\begin{proof}
We work throughout with the rescaled metric. We use the equations of \Cref{sec:null equations} with $u=x$, $v=q$, $t=\delta=1$, so that $H=\widehat V$ and $P=h^{-1}\tr V$, where $h=\Omega^2$. Indeed, the vacuum equations are invariant under constant rescaling. The shift on $x=x_L$ is prescribed. For any quantity $F$ we denote by $F_j$ the value of $\partial_x^jF$ which we wish to prescribe on $x=x_L$. In particular, $j$ counts transversal derivatives and is independent of the order in the expansion of \Cref{sec:approximate solution}.

We first determine the restrictions of the quantities to $x=x_L$. The data determine $Z_0,b_0$ and $\gamma_0$ up to its area factor. We note that $H_0$ is also determined, since the trace-free part of $\frac12\gamma_0^{-1}(\partial_q+\mathcal L_{b_0})\gamma_0$ is independent of this factor. Integrating \eqref{foc} and the trace of \eqref{metric} along the prescribed generator, starting before the pulse, we obtain $P_0$ and the area factor. We then integrate \eqref{tors} to determine $\eta_0$. By the Taylor expansion of \Cref{sec:rescaled approximation}, the free conformal metric differs from that of $a_0$ by $O(\epsilon_T)$, together with all the tangential derivatives needed in the argument below. The lapse and shift coincide exactly since we prescribed zero differences for these quantities.

In order to compare with $a_0$, we use $\eta=dZ+(4h)^{-1}\gamma\,\partial_x b$ and the definitions of $U,V,P,H$ for this metric. Then \eqref{metric} and \eqref{shift} hold identically. The errors in the remaining equations are bounded by $C_*\epsilon_T$ with the required derivatives, since by \Cref{sec:approximate solution} they are contractions of the Ricci tensor with regular coefficients. We subtract the equations along the common generator and make the bootstrap assumption that the restrictions stay in a small fixed neighborhood of the corresponding regular matrices for $a_0$. The coefficients of the difference equations are then bounded and Gronwall's inequality on $0\leq q\leq4\lambda$ gives a bound of $C_*\epsilon_T$ for the differences, improving the bootstrap assumption. We get the estimates for tangential derivatives in the same way since the commutator with the prescribed shift only involves derivatives of at most the order under consideration.

We proceed by induction on the number $1\leq j\leq m_0$ of transversal derivatives. Differentiating \eqref{shift} $j-1$ times in $x$, we determine $b_j$ in terms of quantities already estimated. Moreover, we have
\[
 U_{j-1}=\tfrac12\gamma_0^{-1}\gamma_j+\text{known terms}.
\]
Thus, differentiating \eqref{shear} $j-1$ times in $x$, we obtain an affine linear expression for $H_j$ in terms of $\gamma_j$. No angular derivatives of $\gamma_j$ appear, and we only need angular derivatives of $\eta$ up to transversal order $j-1$. Similarly, we get from \eqref{lapse}
\[
 (\partial_q+b_0)Z_j=\text{a linear function of }\gamma_j+
                     \text{known terms}.
\]
Indeed, the commutator involves $b_j$ acting on $Z_0$, while the curvature term involves angular derivatives of $\gamma_i$ for $i\leq j-1$. Substituting the above expression for $H_j$ in the equations obtained by differentiating \eqref{metric} and \eqref{foc} $j$ times, we get a closed linear system of transport equations for $\gamma_j,Z_j,P_j$ along the prescribed generator. Here the terms involving $\mathcal L_{b_j}\gamma_0$ are already known. Finally, differentiating \eqref{tors} $j$ times gives a linear transport equation for $\eta_j$ involving the previously determined angular derivatives of $H_j,\gamma_j,P_j,Z_j$. All initial values are those of the background before the pulse.

We solve the above system in the space of symmetric matrices $\gamma_j$. In fact, since $\partial_x+U$ is compatible with the metric, its induced covariant derivative on endomorphisms commutes with taking the trace-free part and with taking the adjoint. Applying this observation to \eqref{shear} at order $j-1$ gives, inductively, the differentiated trace and symmetry conditions for $H_j$ for any symmetric $\gamma_j$. Consequently the right hand side of the metric equation is symmetric, and the quantities $P,H$ constructed in this way agree with the expressions in terms of the metric to all the required orders.

We explain the number of tangential derivatives needed to carry out the induction. We retain $6m_0$ tangential derivatives after determining the restrictions at order zero. At each subsequent step we allow for a loss of four derivatives. Indeed, one derivative suffices for $b_j$, two in total suffice for $\nabla b_j$, the curvature term and the right hand side of the shear equation, and one additional derivative suffices for $\eta_j$. We also allow for a derivative along the generator, which we recover from the transport equation. Thus we retain at least $2m_0$ derivatives at the last step. For $p=8$ we have $6m_0=348$, so that even accounting for the fixed loss at order zero we use fewer than the $416$ derivatives in \eqref{residual}. At each step the equations for the differences are linear transport equations with bounded coefficients and source terms estimated by the differences at earlier steps and the differentiated Ricci errors. Gronwall's inequality gives the bound $C_*\epsilon_T$ by induction.

For $F=\gamma,Z,b$ we denote by $F^{\rm a}$ the corresponding quantity for $a_0$ and define its replacement by
\[
 F^{\rm a}+\chi(x-x_L)\sum_{j=0}^{m_0}
 \frac{(x-x_L)^j}{j!}\left(F_j-\partial_x^j F^{\rm a}|_{x=x_L}\right)
\]
where $\chi$ is equal to one near zero and supported in a sufficiently small fixed neighborhood of zero. We define $a$ in terms of these three quantities. This definition is independent of the choice of coordinates in \eqref{boost}, since changes of angular coordinates and constant rescalings act by constant linear maps on the metric and shift, and add to $Z$ a constant which cancels in the difference. The first two estimates of \eqref{flat} follow from the preceding bounds since the neighborhood and number of derivatives are fixed. The corrections vanish before the pulse and outside a slightly enlarged angular support. Indeed, the only propagation in the angular directions in the above system occurs along the prescribed shift on $x=x_L$, which changes the angles by at most $t^2e^{o(T)}$.

It remains to prove the last statement in \eqref{flat}. The equations used above, including the identity for $\eta$ obtained from \eqref{shift}, hold through at least $m_0-2$ transversal derivatives. In the Bianchi equations of \Cref{sec:approximate solution} the additional terms are linear in the errors in the selected components of the Einstein tensor and their first derivatives. We may therefore lose one transversal derivative at each of the three successive transport equations. Commuting in increasing order and using uniqueness for the homogeneous equations with zero initial data before the pulse, we obtain vanishing through orders $m_0-3,m_0-4,m_0-5$, respectively. Thus all components of the Ricci tensor vanish through $m_0-5=53$ derivatives. Since $2m_0>55$, we have in particular estimated the tangential derivatives up to order $55$ of every coefficient in the correction polynomial. The cut-off function has fixed support. Hence the correction is $O(\epsilon_T)$ in $C^{55}$, and the Ricci error is $O(\epsilon_T)$ in $C^{53}$ by \eqref{residual}. The vanishing of the transversal derivatives of the Ricci tensor on the whole initial hypersurface gives the corresponding vanishing for the mixed derivatives of total order at most $53$.
\end{proof}

\subsection{Existence of a solution to the Einstein vacuum equations}\label{sec:exact spacetime}
In this section we prove that the solution to the Einstein vacuum equations arising from our initial data exists in the region under consideration and is well approximated by the metric constructed above. We denote the corrected metric $a$ of \Cref{launchjets} again by $\ga$. More precisely, we will prove that the difference $w=g-\ga$ satisfies a bound of $o(t^{14})$ in $C^1$ in the coordinates \eqref{boost}. The main difficulty is that the length of the time interval on which we need to prove the estimates goes to infinity with $T$. Thus we have to keep track of the constant in the exponent in Gronwall's inequality. In particular, once the background is fixed, this constant has to be independent of $N$ and $T$. The losses arising from differentiating $\ga$ have already been accounted for in \eqref{residual} and \eqref{flat}.

\subsubsection{The reduced Einstein equations}
We use the wave map reduction of the Einstein equations with target metric $\ga$, see \cite{CB}.

For $g=\ga+w$ we define
\[
 W^c=g^{ab}(\Gamma(g)-\Gamma(\ga))^c_{ab},\qquad
 \mathcal R(g)=\Ric(g)-\nabla^g_{(a} W_{b)} ,
\]
where we lower the index of $W$ using $g$ and parentheses denote symmetrization with a factor of $1/2$. We first extend $\ga$ as a regular metric in double null coordinates slightly to the past of $x=x_L$. To this end, we extend the differences of its coefficients from the background by a Taylor polynomial in $x-x_L$ of degree $55$ multiplied by a fixed cut-off function equal to one near zero, since these differences are small in the rescaled coordinates. We leave the background unchanged for $q=s'\leq0$. We consider the equation
\begin{equation}
 \mathcal L(w):=2\Ric(\ga)-2\mathcal R(\ga+w)
       ={\bf1}_{x\geq x_L}{\bf1}_{q\geq0}\,2\Ric(\ga)=:\mathcal F .
 \label{forced}
\end{equation}
In view of \eqref{flat}, the right hand side of \eqref{forced} is $C^{53}$ across $x=x_L$ with norm bounded by $C_*\epsilon_T$, and vanishes in a neighborhood of $q=0$. We note that $\mathcal L(0)=0$, whereas in the region $\{x>x_L,\ q>0\}$ equation \eqref{forced} reduces to $\mathcal R(g)=0$.

Denoting $\overline\nabla=\nabla^{\ga}$, we have for the difference of the two connections
\[
 C^a_{ij}=\tfrac12 g^{ak}
   (\overline\nabla_i w_{jk}+\overline\nabla_j w_{ik}
                     -\overline\nabla_k w_{ij}).
\]
Using the identity $\Ric(g)-\Ric(\ga)=\overline\nabla_a C^a_{ij}-
\overline\nabla_j C^a_{ia}+ C^a_{ab} C^b_{ij}- C^a_{jb} C^b_{ia}$, we see that the symmetrized derivative of $W$ cancels the two mixed second derivatives and the Hessian of the trace.
Commuting the covariant derivatives of the background gives terms of the form of a contraction of its curvature with $w$. Thus we can write \eqref{forced} in local coordinates in the form
\begin{align}
 g^{ab}\partial_a\partial_b w={}&\mathcal A(g,\ga)\,\partial\ga\,\partial w
   +\mathcal B(g,\ga)(\partial w)^2 \notag\\
 &+\mathcal C(g,\ga)\big(\partial^2\ga,(\partial\ga)^2\big) w
       +\mathcal F . \label{wave}
\end{align}
Here the coefficients are smooth algebraic expressions in the indicated matrices and their inverses. In particular, the only term on the right hand side independent of $w,\partial w$ is $\mathcal F$.

\subsubsection{The characteristic initial data and the gauge condition}
We prescribe zero Cauchy data for $w$ on $z=x+q=x_L-\lambda$, which lies to the past of the support of $\mathcal F$. If necessary, we decrease $\lambda$ so that the initial slice lies in the region of extension. We consider the part of the solution with $q<\lambda S_{\rm roof}(x)$, where $S_{\rm roof}$ will be specified in \Cref{sec:past of the trapped surface}. We will show below that $w$ vanishes for $q<0$.

In applying the local well-posedness theorem, we first extend the coefficients and the initial data across the lower and lateral boundaries of the coordinate neighborhood. For instance, we can extend the metric in double null coordinates to all $q<0$ by smoothly truncating its arguments, keeping $q$ constant at a negative value in the initial neighborhood and $x=z-q$ constant before reaching the end of the final coordinate neighborhood. We preserve the double null form of the metric in $(x,q)$ and choose the extensions to agree with the given coefficients everywhere in the region of interest during the time interval under consideration. Thus $z$ remains a time function and $q=0$ remains null. The second characteristic function in \eqref{forced} ensures that the source vanishes for $q<0$ even if the extended metric fails to satisfy the vacuum equations. We only need boundedness of the extensions for each fixed $T$.

The local well-posedness theorem of Hughes, Kato and Marsden \cite[Theorem~III]{HKM} for quasilinear wave equations applies to \eqref{wave} with Cauchy data in $H^{p+1}\times H^p$. To prove the asserted vanishing, on any interval of regular existence we move the term
\[
 ((\ga)^{ab}-g^{ab})\partial_a\partial_b w
\]
to the right hand side, where $(\ga)^{ab}$ denotes the inverse metric. Since we are given a regular solution, we can regard the second derivatives of $w$ in this expression as bounded coefficients multiplying $w$. In each of the regions $q\leq0$ and $x\leq x_L$ we obtain a homogeneous linear equation for $w$ with principal metric $\ga$. For this metric $q=0$ and $x=x_L$ are null future boundaries of the respective regions, and the upper boundary $q=\lambda S_{\rm roof}(x)$ also has nonnegative outgoing flux. Applying the wave energy estimate with the square of the field added to the energy, we deduce from the vanishing of the initial data that $w=0$ in both regions. This argument can also be carried out on shrinking angular balls. By regularity, $w$ and its first derivatives vanish on both initial null hypersurfaces.

In the region $x>x_L$, $q>0$, taking the divergence of the trace reversal of the reduced Einstein equations gives
\[
 \square_g W_b+\Ric(g)_b{}^a W_a=0
\]
with zero data on the two characteristic hypersurfaces. In particular, the fluxes of $W$ through these hypersurfaces vanish since all tangential derivatives vanish there. The energy estimate thus gives $W=0$ and consequently $\Ric(g)=0$. To justify the integration near the corner we can start a distance $\varepsilon$ above it and let $\varepsilon\to0$, using the fact that the width of the initial slice is $O(\varepsilon)$. This argument applies on any interval of regular existence on which the boundary signs established below hold. In particular, the restrictions of the metric and its first derivatives to $x=x_L$ agree with those of the prescribed metric in double null coordinates. This gives the required induced metric, parametrization of the generators and normal connection at the corner.

We also verify directly the normalization of the optical functions on the initial hypersurfaces, since the coordinates of the solution of \eqref{wave} need not be double null coordinates away from these hypersurfaces. We extend $x$ from the hypersurface $q=0$ to an optical function $\widetilde x$ locally defining the same outgoing hypersurface. The null generators are the same in the two constructions. Writing $\sigma=\partial_x\widetilde x$ on $x=x_L$ and differentiating the eikonal equation in $x$ gives
\[
 2 g^{xq}(\partial_q+b)\sigma+(\partial_x g^{xx})\sigma=0.
\]
Since the metric and its first derivatives agree there with those of a metric in double null coordinates, $\partial_xg^{xx}=0$. It follows that $\sigma$ is identically one by its initial value. Similarly the optical function extending $q$ from $x=x_L$ has vanishing $x$ derivative there. This calculation only uses optical functions locally at the initial hypersurfaces.

\subsubsection{The energy estimates}
We now prove the estimates for the difference $w$. On each unit interval in $z$ we work on balls in the $Y$ coordinates with radii depending only on $z$ and decreasing at a speed strictly larger than the uniform speed of propagation. In the region where the perturbation is supported, we restrict to $s<S_{\rm roof}(x)$, where $5/2<S_{\rm roof}<4$ and $-S_{\rm roof}'$ is comparable to $T^{-2}$, as in \Cref{sec:past of the trapped surface}. We make the bootstrap assumption that the difference of the inverse metrics is sufficiently small compared with $\lambda T^{-2}$ so that the outgoing flux at this upper boundary is nonnegative. We only allow the boundary to become null in a region where the metric agrees with the background.

On each hypersurface of constant $z$, the interval in $s'$ is independent of $Y$ in the region under consideration. In fact, $q-\lambda S_{\rm roof}(z-q)$ is strictly increasing in $q$, and its zero lies in $[5\lambda/2,4\lambda]$. Thus the lengths of the intervals are bounded above and away from zero for fixed $\lambda$. We extend $w$ by zero for $s'\leq0$ and use the usual one-sided extension at the upper endpoint. The coefficients are regular in a fixed angular neighborhood of the region. We justify the angular localization by finite speed of propagation in \Cref{sec:past of the trapped surface}.

For each $0\leq j\leq p$ we denote by $E_j$ the sum of the square roots of the wave energies of $\partial^\alpha w$, $|\alpha|=j$, on one of these balls. Here we include derivatives in time, so that $E_j$ is equivalent, with universal constants, to the sum of the $L^2$ norms on the slice of all spacetime derivatives of order $j+1$. We apply the energy identity to each component, using the future directed unit normal to the $z$ slices as a multiplier. The divergence of the resulting current consists of the commuted source multiplied by a first derivative and terms bounded by $C|\partial g|$ times the energy density. We drop the nonnegative fluxes on the lateral and upper boundaries. To estimate the zeroth order term for $j=0$ we use the bound
\[
 \sn{w}_{L^2(z)}\leq C\lambda E_0(z)
\]
which follows by integrating in $s'$ from $s'=0$ at fixed $z,Y$, since the derivative along this interval is a difference of coordinate derivatives. The coefficient of $w$ is bounded in terms of the first two derivatives of the leading order metric up to an $o(1)$ error for fixed $\lambda$. Thus we can first choose $\lambda$ sufficiently small and then $T$ sufficiently large so that the contribution of this term is bounded by a universal constant times $E_0$.

We next commute $j\geq1$ derivatives with \eqref{wave}. When one derivative falls on the principal coefficient, it multiplies a derivative of order $j+1$ of $w$. Its contribution from the background is bounded by $C_p K_1(z)$ times this derivative. The same bound holds for the first order term with no derivative on its coefficient. All terms with at least two derivatives on the principal background coefficient or at least one on the first order coefficients involve only derivatives of $w$ of order at most $j$.

For terms containing at least two factors of $w$ or its derivatives, the total number of derivatives is at most $p+2$, with at most $p+1$ derivatives on each factor. Since $p=8$, all factors except one of highest order contain at most five derivatives. We estimate these factors in $L^\infty$ using Sobolev embedding on the $z$ slices and the bootstrap assumption of smallness of the local energies. The smallness constant $\varepsilon$ will depend on the background and on the weights chosen below. At orders $j\geq1$, we estimate the zeroth order terms with coefficients bounded by $C_*$ using the lower order energies and the preceding estimate for $w$. Summing these bounds on each unit interval away from the two collars, we get
\begin{equation}
 E_j'\leq C_p(1+K_1)E_j+C_*\sum_{i<j} E_i
       +C_*\varepsilon\sum_{i\leq p} E_i+C_*t^{N-8},
 \label{cascade}
\end{equation}
where $\varepsilon$ bounds the unweighted energies. We understand \eqref{cascade} in integrated form for the energies defined by the above multiplier. In particular, we do not differentiate the constants in the equivalence of energies. At a zero of the energy we use the usual regularization of the square root.

In order to absorb the lower order terms we first increase $C_*$ so that it works for all the coordinate systems under consideration. We set $d_j=\rho^j$ for $0<\rho<1/2$ sufficiently small so that $C_*\rho/(1-\rho)\leq1$. Thus $C_*\sum_{j>i}d_j\leq d_i$. We then choose $\varepsilon$ sufficiently small so that $C_*\varepsilon\sum d_j\leq d_p$. Multiplying \eqref{cascade} by $d_j$ and summing in $j$, we obtain for $E=\sum d_jE_j$
\[
 E'\leq (C_p(1+K_1)+2)E+C_*\epsilon_T.
\]
We have included in $C_*$ all constants in the Sobolev estimates depending on the length $4\lambda$ before fixing the weights. On the other hand, by the estimate at order zero and \Cref{sec:background estimates}, the coefficient of $E$ is controlled independently of $\lambda$ away from the two collars. Integrating on a single shrinking ball from $z_i$ to $z_i+\ell$ with $0\leq\ell\leq1$, we get
\[
 E(z_i+\ell)\leq C_1 E(z_i)+C_*\epsilon_T,
 \qquad C_1=\exp\!\left(C_p(1+\sup_I\int_I K_1)+2\right).
\]
We recall that we take the supremum over the centers of the balls after integrating in $z$. Thus by \Cref{sec:background estimates} we can choose $C_1$ universal on these intervals.

We denote by $B_i$ the supremum of the weighted energies on the unit balls at time $z_i$, in the charts normalized at that time. Given a unit ball at $z_{i+1}$, we enlarge it by the speed of propagation in its own coordinates. By \Cref{sec:background estimates} we can cover this enlargement by at most $C_2$ of the preceding unit balls. The changes of components, Jacobians and constants in the equivalence of the two energies are universally bounded away from the two collars. Since the changes of coordinates are affine and the metric rescalings are constant, the terms of order $j+1$ involve only derivatives of the same order. Thus the same weight $d_j$ occurs on both sides of the estimate and we do not lose a factor of $d_p^{-1}$ at each step. By \Cref{sec:past of the trapped surface} we can extend $w$ by zero on balls intersecting the auxiliary angular boundary, since it vanishes in a neighborhood of this boundary.

Increasing $C_2$ by a universal factor, we deduce that $B_{i+1}\leq C_1C_2B_i+C_*\epsilon_T$. The same bound holds for intermediate times with the same initial enlargement. The bounded number of intervals meeting the two collars contribute a fixed multiplicative constant depending on the background. Since $x_L=-(2-\kappa)T+o(T)$ and the final affine radius is fixed, there are at most $3T+1$ remaining intervals for $T$ sufficiently large. Iterating from the zero initial data and setting $C=\log(2+C_1C_2)$, we obtain
\begin{equation}
 \sup E\leq C_*(1+T)e^{C(3T+1)}t^{N-8}.
 \label{endenergy}
\end{equation}
The same finite covering argument gives the estimate for the energies on the enlarged balls in the bootstrap assumption.

\subsubsection{Improvement of the bootstrap assumptions}
We recall from \Cref{sec:idea of proof} that $\sigma=1/(10S^2)$. We choose an integer $N>22+10(3C+12)S^2$. It follows that $\sigma(N-22)>3C+12$ and consequently
\[
 \frac{C_*(1+T)e^{C(3T+1)}t^{N-8}}{t^{14}}
 = C_* e^C (1+T)\exp\big[(3C-\sigma(N-22))T\big]\longrightarrow0 .
\]
In fact, the right hand side of \eqref{endenergy} is $o(t^{14}e^{-10T})$. We emphasize that we first fixed the background and then chose $N$. This is possible since the metric \eqref{rosen} is independent of $N$ and the corrections tend to zero at every fixed order needed for the estimate. We next choose $\lambda$, the weights and the bootstrap constant, in this order. For fixed $T$ we consider the local solution of \eqref{forced} on the interval where the unweighted local energies are at most $\varepsilon$ and the pointwise error in all the rescaled coordinates, including those near the two ends, is less than $t^8$. These bounds hold initially. Since $t^8=o(\lambda T^{-2})$, all the boundary signs used above hold on the bootstrap interval. In particular, the angular estimate of \Cref{sec:past of the trapped surface} gives a neighborhood on which the solution agrees with the background. By \eqref{endenergy} the weighted energies are $o(t^{14})$. Passing to the unweighted energies and using Sobolev embedding only introduces a factor of $d_p^{-1}$ and fixed Sobolev constants. We thus improve both bootstrap assumptions and obtain the same pointwise bound for the first derivatives.

We conclude the argument by justifying continuation of the solution. At a finite endpoint of the interval of existence, with $T$ fixed, the spatial $H^{p+1}\times H^p$ norms are bounded on a finite collection of charts by the energy estimates, the bound for $w$ from $s'=0$ and the regularity of the reference metric. The coordinate and hyperbolicity bounds remain nondegenerate. The upper endpoint in $q$ is smooth in $z$ and the interval has length bounded below by a fixed multiple of $\lambda$. Using a bounded spatial extension at the upper endpoint, the zero extension at the lower endpoint and the equality in the angular collar, the local well-posedness theorem gives a uniform time of existence for this fixed $T$. The solution is independent of the extension across the spacelike future boundary by uniqueness in the domain of dependence. The same uniqueness shows that the local solutions agree on the overlaps. Starting sufficiently close to the endpoint, we can therefore continue the solution beyond it. This proves the asserted existence and estimates.

We record the additional regularity for each fixed $T$. By \eqref{flat} the right hand side of \eqref{forced}, extended by zero across the two initial hypersurfaces, is $C^{53}$. The coefficients of $\ga$ are $C^{55}$. Commuting the wave equation with derivatives of orders up to $52$, the Sobolev product estimates give an inequality linear in the highest order energy. Indeed, the terms with one derivative on the principal coefficients are bounded by the lower order $C^1$ bounds times the highest energy. In the other terms we put the lower order factors in $L^\infty$ using the estimates at the preceding steps. Only the fixed higher norms of $\ga$, the source and the solution at lower orders enter the constants. For fixed $T$ the initial values are zero, the interval of integration is finite and we can cover the region under consideration by finitely many of the above coordinate neighborhoods. It follows by induction that the solution has slice regularity $H^{53}\times H^{52}$. More precisely, on smaller coordinate neighborhoods, for $0\leq i\leq 51$ we have
\begin{equation}\label{fixed T regularity}
     \partial_z^i w\in C^0_zH^{53-i},\qquad g\in C^{51}.
\end{equation}
Here we used the equation for the higher time derivatives and the Sobolev embedding $H^2\hookrightarrow C^0$ in three spatial dimensions. We emphasize that the estimates in \eqref{fixed T regularity} may depend on $T$. The comparison estimate \eqref{endenergy} only uses the fixed order $p=8$.

\subsection{Formation of a trapped surface}\label{sec:trapping}
We now show that the solution obtained in \Cref{sec:exact spacetime} contains a closed strictly trapped surface. We first carry out the construction for the approximate solution and then use \eqref{endenergy} to conclude. In a normal neighborhood of $q_T$ we return to the parameter $u=-r$ on $v=0$, using the change of optical function $u=-e^{-x}$. With this normalization $\Omega_0=1$, and $\Omega\widehat\chi$ with one index raised is invariant under the change of coordinates. In the rescaled units of \Cref{sec:cones}, we have for the background
\[
 \gamma_0=r^2(\angm+O_{C^1}(r^2)),\qquad
 J=r^2(1+O(r^2)),\qquad
 \tr\chi_{\rm bg}=2/r+O(r),\quad \tr\bchi_{\rm bg}=-2/r+O(r).
\]
Moreover, $|\widehat{\bchi}|,|\eta|=O(r)$ in an orthonormal frame and $\underline\omega=0$ on $v=0$ by the affine normalization. These estimates follow from the Jacobi equation at a regular vertex. Indeed, in normal coordinates the angular Jacobi fields are given by $r$ times the initial angular basis up to an error of $O(r^3)$, and the second null normal differs from its Minkowski value by $O(r^2)$ together with its angular derivatives of any of the fixed orders under consideration.

We consider the approximate solution on $s=3/2$. On each fixed compact interval of positive radii, the weighted estimates of \Cref{coeff} give convergence of the section metrics and lapse, together with their angular and $u$ derivatives, and of the shift and its $u$ derivative, to their background values on $v=0$. Moreover, the outgoing expansion is given to leading order by \eqref{drop}. Here we use the expansion of $P$ obtained from the equations, since the derivative $t^{-2}\partial_s$ in computing the expansion from the truncated metric loses two powers of $t$. The formal identities account for this loss, whereas a $C^0$ bound for the difference of the metrics alone would not suffice.

\paragraph{Deforming the section of the ingoing cone.}
The decrease in the outgoing expansion in \eqref{drop} is independent of the sign of $E$, but it is localized in angle. Indeed, on a section of small constant radius $r$ the two leading terms in the outgoing expansion are
\[
                         \frac{2}{r}-\frac{M(\theta)}{r^2},
                \qquad M(\theta)=|E(\theta)|^2.
\]
Thus on a smaller disk on which $M$ is bounded away from zero we obtain a negative outgoing expansion for $r$ sufficiently small. In the directions outside the support of $E$, the outgoing expansion is still positive, independently of how large we take $M$ on the disk.

On the ingoing cone $s=3/2$ of the approximate solution we take a graph $u=-R(\theta)$, $R>0$. Its tangent vectors and future directed null normals are given by
\[
 X_A=\partial_A-\Omega(\partial_A R)e_3,\qquad
 e_3,\qquad e'_4=e_4-2\Omega\nabla R+\Omega^2|\nabla R|^2e_3 .
\]
Indeed $g(e'_4,X_A)=g(e'_4,e'_4)=0$ and $g(e_3,e'_4)=-2$. The incoming expansion is unchanged at the point under consideration. By the deformation formula of Klainerman, Luk and Rodnianski \cite[Proposition~2]{KLR}, the outgoing expansion of the graph is
\begin{align}
 \Theta_T(R)={}&\tr\chi-2\Omega\Delta_\gamma R
 -4\Omega\eta\cdot\nabla R-4\Omega^2\widehat{\bchi}(\nabla R,\nabla R)\notag\\
 &-\Omega^2(\tr\bchi+8\underline\omega)|\nabla R|^2 .\label{graph identity}
\end{align}
Here the angular derivatives are taken with the metric of the constant $u$ sections \emph{before} evaluating at $u=-R(\theta)$. We use the identity \eqref{graph identity} directly, with the estimates for our metric obtained above.

We write $\nabla_0,\Delta_0$ for the gradient and Laplacian of $\angm$, with $\Delta_0=\diver_0\nabla_0$. Multiplying \eqref{graph identity} by $R^2$ and keeping the leading terms at the vertex, we obtain
\begin{equation}\label{graph leading}
 2R-2\Delta_0 R+\frac{2}{R}|\nabla_0R|^2-M
             =2R(1-\Delta_0\log R)-M.
\end{equation}
Notice the contribution of $\tr\bchi$ to the gradient term. If $M$ vanished identically, negativity of \eqref{graph leading} would require $\Delta_0\log R>1$ everywhere on $\mathbb S^2$, which is impossible by integration. It suffices, however, to arrange for this inequality to hold outside a disk where $M$ has a positive lower bound.

We fix a smooth $\psi\geq0$ compactly supported in $\{M>0\}$ with $\int_{\mathbb S^2}\psi\,dA_{\angm}=8\pi$. We solve for $h$ and define $R$ by
\[
        \Delta_0 h=2-\psi,\qquad \int_{\mathbb S^2}h\,dA_{\angm}=0,
        \qquad R=c_0e^h .
\]
The choice of the integral of $\psi$ is precisely the compatibility condition for the equation for $h$. We emphasize that the disk is fixed on the sphere of directions at $q_T$. Only its image on $\cN$ shrinks as $T\to\infty$. Thus the estimates for $h$ cost no power of $e^T$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
\begin{scope}[shift={(0,0)}]
\fill[black!3] (0,0) circle(1.38);
\begin{scope}
\clip (0,0) circle(1.38);
\fill[blue!17] (.84,-1.5) rectangle (1.5,1.5);
\fill[blue!44] (1.12,-1.5) rectangle (1.5,1.5);
\draw[blue!60!black] (.84,-1.6)--(.84,1.6);
\draw[blue!60!black] (1.12,-1.6)--(1.12,1.6);
\end{scope}
\draw (0,0) circle(1.38);
\draw[densely dashed] (0,0) ellipse(1.38 and .385);
\node at (-.24,.72) {$\mathbb S^2$};
\draw[<-] (.98,.46)--(1.62,.99)node[right] {$M>0$};
\draw[<-] (1.23,-.12)--(1.75,-.67)node[right] {$\supp\psi$};
\end{scope}
\begin{scope}[shift={(7.4,1.23)}]
\fill[blue!12] (-.93,0) rectangle (.93,-2.66);
\fill[blue!22] (-.5,0) rectangle (.5,-2.66);
\foreach \x in {-2.7,-2.25,...,2.71} {\draw[black!26] (\x,0)--(\x,-2.66);}
\draw[->] (-2.87,-2.66)--(-2.87,.15) node[left] {$u$};
\draw[->] (-2.87,-2.66)--(3.02,-2.66) node[right] {$\theta$};
\draw[densely dashed] (-2.8,-1.15)--(2.8,-1.15);
\draw[blue!65!black,thick,domain=-2.8:2.8,samples=100,smooth,variable=\x] plot ({\x},{-.31-1.98/(1+2.15*\x*\x)^2});
\node[anchor=west,fill=white,inner sep=1pt] at (.99,-1.53) {$u=-R(\theta)$};
\draw[->] (1.1,-1.66)--(.44,-1.32);
\node[anchor=east,fill=white,inner sep=1pt] at (-.98,-.87) {$u=\mathrm{const.}$};
\end{scope}
\end{tikzpicture}
\caption{The disk of directions at the vertex and a schematic section of the ingoing cone through a meridian. Moving the cut along the generators changes the outgoing null normal even in directions where the pulse vanishes.}
\label{fig:deformation}
\end{figure}

\paragraph{The error terms.}
We have $R\simeq_h c_0$ and $|\nabla_0 R|+|\nabla_0^2 R|\lesssim_h c_0$. The relative $C^1$ error in $r^{-2}\gamma_0$ and the relative error in $J/r^2$ are $O(r^2)$. In \eqref{graph identity}, after multiplication by $R^2$, the error in the Laplacian term is therefore $O_h(c_0^3)$. Also $|\nabla R|_\gamma=O_h(1)$, so the bounds for the torsion, the incoming shear and the errors in the background expansions give the same estimate. Since $\Omega_0=1$ and $\underline\omega=0$ on $v=0$, we conclude, for fixed $h,c_0$, that
\begin{equation}
 R^2\Theta_T(R)
    =2R(\psi-1)-M(1+O_h(c_0^2))+O_h(c_0^3)+o_{T\to\infty}(1).
 \label{sign}
\end{equation}
Outside $\supp\psi$ the term $-2R$ dominates the cubic error. On $\supp\psi$ the strictly positive minimum of $M$ dominates the terms of order $c_0$. We first take $c_0$ sufficiently small and then $T$ sufficiently large. The outgoing expansion is strictly negative everywhere and the incoming expansion is $-2/R+O(R)+o_{T\to\infty}(1)<0$.

\paragraph{The same graph in the exact solution.}

We can now fix an annulus containing the graph in its interior, extending by a fixed factor beyond the minimum and maximum of $R$. The choices of annulus, profile and angular disk only affect constants allowed to depend on the background, so that we can still take $T$ arbitrarily large. In returning to the coordinates near the vertex, we lose at most a factor of $t^{-6}$ in estimating the components of a covariant two-tensor and their first derivatives, since a $v$ derivative costs $O(t^{-2})$ and an angular derivative costs $O(t^{-1})$ by \eqref{boost}. Thus \eqref{endenergy} gives a bound of $o(t^8)$ in $C^1$ for the difference of the metrics on this annulus. The first derivatives of the approximate metric in these coordinates are $O(t^{-3})$ by the bounds for its normalized coefficients and the subexponential estimates for their derivatives.

The induced metric on the graph is uniformly positive definite and the first and second angular derivatives of the graph are fixed. We normalize the null normals using a regular timelike frame. Under these conditions the expansions depend smoothly on the metric and affinely on its first derivatives. Consequently the errors in the two expansions are bounded by
\[
        o(t^8)\big(1+O(t^{-3})\big)=o(1).
\]
This proves that the same graph is a strictly trapped sphere for the exact solution. In particular we have only used the null character of $\{s=3/2\}$ for the approximate metric.

\begin{remark}
We can also see directly that the background solution admits no closed trapped surface in a fixed neighborhood $U$ of the vertex in the above units. Indeed, we choose a point at a small fixed distance $d$ along a past null ray from the vertex and a timelike curve through this point. By regularity and transversality the future null cones emanating from the points of the curve foliate a neighborhood of the vertex. We denote by $a$ the corresponding optical function, increasing with proper time along the curve, so that $L=-\nabla a$ is future directed. For $d$ sufficiently small the expansion $\theta_L$ is strictly positive in a neighborhood $U$ disjoint from the curve, since in affine normalization the expansion is $2/r+O(r)$ and the two normals differ by a positive factor.

Given a closed spacelike two-surface $S$ in $U$, consider a point where $a|_S$ attains its minimum. At this point $TS$ is a screen in the tangent null hyperplane and $L$ is a future directed null normal to $S$. Denoting by $\mathbf H$ the trace of the vector valued second fundamental form, we get
\[
 0\leq\Delta_S a=\tr_{TS}\nabla^2a+da(\mathbf H)
    =-\theta_L+\theta_{S,L}.
\]
Here we used the fact that $\nabla^2a$ annihilates $L$ by the eikonal equation, so that its trace on any screen is $-\theta_L$. Thus $\theta_{S,L}>0$ at this point. Choosing $c_0$ sufficiently small, we can ensure that the graph lies strictly inside $U$, also on the shifted cones by convergence in the coordinates near the vertex. Thus, this argument is independent of the global result on the absence of closed weakly future trapped surfaces in the background spacetime.
\end{remark}

\section{The domain of dependence and the proof of \texorpdfstring{\Cref{main}}{the characteristic instability result}}\label{characteristic section}

\subsection{The domain of dependence of the characteristic initial data}\label{sec:characteristic domain}
In this section, we complete the choice of the characteristic initial hypersurfaces and show that the trapped sphere constructed in \Cref{sec:trapping} belongs to their domain of dependence. Indeed, \Cref{local} only gives a solution in a small double null rectangle, while we need to determine the solution in the entire past of the trapped sphere up to the initial hypersurfaces. We emphasize that the initial hypersurfaces are independent of $T$ and that we only perturb the data on $\cN$.

We denote by $\cN$ the outgoing null hypersurface emanating from a spacelike sphere through the distinguished point at $\tau=0$, restricted to $-\tau_0\leq\tau\leq\tau_0$ for some fixed $\tau_0>0$ sufficiently small. Its sections bound balls in the corresponding time slices. We will show in \Cref{sec:past of vertex} that we can arrange for a neighborhood of the section at $\tau=\tau_0$ to be disjoint from the closed causal past of $q_{T,3\delta}$. By transversality, $\Gamma(\tau_0)$ lies strictly inside this section. Moreover $\Gamma(\tau_0)\in I^-(q_{T,3\delta})$, since $\Gamma$ reaches $q_T$ and the displacement of the vertex is timelike.

We claim that $I^-(q_{T,3\delta})\cap\{\tau=\tau_0\}$ in the cylinder is connected. To see this, we fix a smooth future directed timelike vector field with unit $\tau$ component. Its past flow exists down to the given slice by compactness of the intervening time intervals and the outflow condition at the outer boundary. Given a point in the intersection, we consider a timelike curve joining it to the vertex and project the curve onto the slice by the past flow. The projected curve lies in the intersection and joins the given point to the projection of the vertex. This proves the claim and consequently the whole intersection is inside the section of $\cN$ at $\tau=\tau_0$. We emphasize that this argument concerns the chronological past in the background solution, which we use to define the domain before introducing the perturbation.

We restrict this past set to $\tau\geq-\tau_0$ and, for $\tau\leq\tau_0$, to the interior of $\cN$. By the above argument no additional data are needed at the outer boundary. We note that on every generator of $\cN$ meeting the perturbation the cone $v=3\delta$ intersects the generator in a unique point beyond the pulse. Indeed, the choice of angular coordinates in \Cref{sec:double null coordinates} keeps the generator fixed, and the derivative of the height on each generator is positive throughout this interval by transversality and the Taylor estimate for $\xi$. The intersection point belongs to the boundary of the past by \Cref{sec:past of vertex}. No later point on the generator can belong to $I^-(q_{T,3\delta})$, since otherwise the intersection point would also belong to this set by the push-up lemma. Thus the change in the area factor which persists beyond the pulse never intersects an unchanged portion of the retained initial hypersurface. The past boundary where we need to prescribe data consists of a portion of $\cN$ and part of the inner ball $B_-$ at $\tau=-\tau_0$.

We also restrict the region to $\tau<T-\epsilon$, where $\epsilon>0$ is fixed sufficiently small compared with $\min R$. By regularity of the cone and uniform convergence of the shifted cones as $v\to0$, the graph of \Cref{sec:trapping} lies strictly to the past of this slice. On the part of this slice in the angular sector the affine radii are comparable to $\epsilon$, since $v=O(\delta)$. We use the optical estimates down to a smaller fixed positive radius and then restrict to the indicated region, thus avoiding the vertices. We will identify the solution in the optical coordinates with the background strictly inside the angular region of agreement.

\subsubsection{The characteristic initial data in the interior}\label{sec:interior characteristic data}
We now explain how to recover the solution up to $B_-$ by prescribing only characteristic data. We use a Gaussian time coordinate $\sigma$ near this fixed ball, with $B_-\subset\{\sigma=0\}$. We choose an interior point of the ball and a vertex on the timelike normal slightly to the past of this point. For sufficiently small time separation, the future null cone of the vertex is regular up to its intersection with the ball, which is an embedded sphere. This gives the characteristic hypersurface corresponding to the central disk. We foliate the remaining compact annulus by two-spheres with a smooth parameter $\rho$ satisfying uniform upper and strictly positive lower bounds for $|d\rho|$. For instance, we can take the inner sphere in a small normal ball and interpolate smoothly near that sphere to the foliation given by the spatial ball coordinates.

We partition the range of $\rho$ into finitely many sufficiently short intervals. For each pair of consecutive spheres we consider the past directed null normals, pointing radially outwards on the smaller and radially inwards on the larger sphere. We claim that the two corresponding null hypersurfaces intersect in a smooth sphere to the past of $B_-$. Indeed, for short time they are graphs $\rho=\rho_\pm(\sigma,y)$ with initial speeds of opposite signs and magnitudes $|d\rho|$ in Gaussian coordinates. By compactness we have a common time of regularity and a uniform positive lower bound for these speeds. Thus if the initial separation in $\rho$ is $d$, the signed difference of the graphs decreases to zero in time at most $Cd$ towards the past, with derivative bounded away from zero. The claim follows by the implicit function theorem. We restrict both null hypersurfaces to their intersection. By monotonicity in $\rho$ they stay in the corresponding annulus, and their union is a past boundary for the region ending on that part of $B_-$. At the outermost sphere the past directed inward null hypersurface is precisely the past extension of $\cN$.

On each of these null hypersurfaces we prescribe the characteristic data of the background solution, including the compatible data on the spheres of intersection. This gives a solution in the region between each pair of null hypersurfaces and the corresponding annulus, since the entire region is disjoint from the perturbation. For uniqueness we can also prescribe the restrictions of the background metric in the wave map gauge on these unchanged hypersurfaces. As in \Cref{sec:exact spacetime}, the difference of two regular reduced solutions with these restrictions satisfies a linear wave system with the background principal part and bounded lower order coefficients. All tangential derivatives of the difference vanish on each initial null hypersurface, so the incoming energy flux vanishes. Uniqueness now follows by the divergence theorem on the piecewise smooth region and Gronwall's inequality. Near the vertex we first restrict to times at least $\varepsilon$ above the vertex and then let $\varepsilon\to0$. Indeed, boundedness of the first derivatives in regular coordinates gives an initial energy of $O(\varepsilon^3)$. We also refer the reader to \cite{CB} for uniqueness on regular cones.

We have thus recovered the background solution up to $B_-$, including its normal derivatives by regularity in the interiors of the annuli and continuity at their common boundaries. The two solutions agree in a future neighborhood of these boundaries before the pulse. The past corner of the varying outgoing hypersurface is the intersection of the last pair of past null hypersurfaces, with the incoming data there fixed. In particular, all the characteristic hypersurfaces are fixed and we need no supplementary data at a time depending on the pulse.

\subsubsection{The past of the trapped surface}\label{sec:past of the trapped surface}
We first show that there is a fixed angular region in which the solution agrees with the background. In the optical coordinates with $u=x$ we denote $A=\gamma/(\delta\Omega^2)$. Before adding the error of \Cref{sec:exact spacetime}, the metric divided by $\delta\Omega^2$ is given by
\[
 -4\,dx\,ds+A_{AB}(d\theta^A-\delta b^A ds)(d\theta^B-\delta b^B ds).
\]
The inverse angular matrix and the shift $\delta b$ are both bounded by $t^2e^{o(T)}$. Including the small error in the rescaled coordinates, we obtain from the causal inequality
\[
 |d\theta|\leq C_*t^{1/2}d(x+s')
\]
along future directed causal curves, by \eqref{atlas}, \eqref{recursive} and \eqref{boost}. Since the length of the interval in $x+s'$ is $O(1+T)$, the total angular displacement is $o(1)$.

We therefore solve the equations on an auxiliary angular disk with radius decreasing at speed $2C_*t^{1/2}$, starting in the outer part of the cap. The lateral boundary is strictly outgoing and the region still contains the inner disk and a fixed annulus around it. To justify the equality with the background before applying the covering argument of \Cref{sec:exact spacetime}, we start with a closed annulus in the region where the initial perturbation vanishes. We increase its inner radius and decrease its outer radius at speed $2C_*t^{1/2}$. Both boundaries are outgoing and a fixed subannulus remains since $(1+T)t^{1/2}\to0$. On the evolving annulus the initial perturbation, correction of the approximate solution and source in \eqref{forced} vanish. The homogeneous energy estimate with zero initial data gives $w=0$ there. We use the speed bound and the sign of the upper boundary only on the interval where the bootstrap assumptions hold. They hold initially and \eqref{endenergy} improves the assumptions. Similarly the solution agrees with the background before the pulse by characteristic uniqueness, or by the argument using the zero extension and the energy estimate at any fixed null level strictly before the pulse.

We next choose the future boundary of the region. Where the perturbation is supported we work below $s=S_{\rm roof}(x)=3-\phi(x)$, with $1/4<\phi<1/2$ and $\phi'=T^{-2}$. This choice is possible since the interval in $x$ has length $O(T)$. In the angular region of agreement we extend the solution by the background up to
\[
 s=3-\zeta(\theta)^2\phi(x),
\]
where $\zeta=1$ in a neighborhood of the region affected by the pulse and $\zeta=0$ near the outer angular boundary. For the metric displayed above the squared norm of the conormal $ds+\zeta^2\phi' dx+2\zeta\phi\,d\zeta$ is
\[
 -\zeta^2\phi'\big(1+2\delta\zeta\phi\, b\cdot d\zeta\big)
   +4\zeta^2\phi^2|d\zeta|_{A^{-1}}^2.
\]
This expression is strictly negative wherever $\zeta>0$, since $t^2e^{o(T)}=o(T^{-2})$. Where $\zeta=1$ the error in passing to the solution of the vacuum equations is $o(T^{-2})$ in the normalized frames, and on the support of $d\zeta$ the solution agrees exactly with the background. Thus the upper boundary is spacelike and outgoing for $\zeta>0$. At $\zeta=0$ it meets the actual boundary of the past $v=3\delta$ by \Cref{sec:past of vertex}. The sphere at $s=3/2$ is strictly below this boundary. For the directions outside the cap we use the unchanged part of the regular background cone near the vertex.

Finally, we verify that the original time coordinate on the cylinder is still a time function. In a regular frame on the cylinder the contact identity gives a bound of $Q^{-1}e^{o(T)}$ for $dv$. Projecting onto the spatial screen and using the bound $e^{o(T)}QB_0^2$ for the $v$ derivative of the position together with \eqref{inv} gives a bound of $B_0^3 e^{o(T)}$ for the angular differentials. By \eqref{eik} the same estimate holds for $dx$. Upon dividing the metric by $D^2$, the differences in the angular part, mixed coefficient and shift are bounded respectively by $tW_0$, $tQW_0$ and $tW_0 QB_0^{30}$ up to subexponential factors. Each angular one-form $d\theta-b\,dv$ is bounded by $B_0^3 e^{o(T)}$. Since $W_0B_0^{40}$ is bounded and $D/(L(\tau)/L(T))=e^{o(T)}$, the difference of the metrics on the cylinder goes to zero.

For the correction in \Cref{launchjets} and the error in passing to the exact solution we use the stronger bound following \eqref{endenergy}. Indeed, inverting \eqref{boost} gives a factor $\delta\Omega_*^2/(\lambda D^2)\lesssim e^{o(T)}t^2Q$, and each of $dx,dq,dY$ is bounded by $t^{-2}Q^{-1}B_0^4 e^{o(T)}$. The resulting loss is smaller than $t^{-2}e^{2T}$ and is absorbed by the error estimate. Near $\tau=T-\epsilon$ we argue in the same way in regular coordinates on the fixed annulus about the vertex.

Thus for each finite $T$ the region under consideration has a time function with bounded spatial speeds on its compact closure. No past directed causal curve can exit through the upper boundary. Indeed, outside the perturbed region this follows from the past set property for the background, even where its boundary is nonsmooth, and inside it follows from the calculation of the sign of the conormal. The outer boundary of the cylinder is outgoing, and on the overlaps the solutions agree in open neighborhoods, so no further lateral data are required. A past directed causal curve from the sphere with bounded time has a limit in the closure and extends further unless it reaches the initial hypersurface. When it reaches $B_-$ we continue in the fixed developments of \Cref{sec:interior characteristic data}, reaching the null initial hypersurfaces after a further bounded time.

\subsubsection{The common region of existence near the initial hypersurfaces}\label{sec:common rectangle}
The region constructed above only contains part of the prescribed outgoing hypersurface. We now show how to include a fixed neighborhood of the entire hypersurface. In doing so we have to prove agreement of the two solutions on the full intersection of their domains, since agreement in a small neighborhood of each generator alone would not justify this identification.

We first apply \Cref{local} at the corner of the last pair of initial hypersurfaces in \Cref{sec:interior characteristic data}. We extend the free metric beyond the final section by the background values and solve \eqref{ray} on the slightly longer interval. By compactness and continuous dependence the area factor remains positive. The incoming data and the data at the corner are fixed, as are the affine coordinates with the angle dependent normalization of \Cref{sec:characteristic problem}. By \eqref{initial} we have convergence in $C^{100}$ on the enlarged pair and thus a common rectangle in double null coordinates with convergence to the background in $C^{30}$. We work on a slightly smaller rectangle still containing the entire prescribed outgoing hypersurface.

For the background solution the required coordinate neighborhood follows from regularity and compactness of $\cN$. Indeed, we follow the other family of null normals from the sections of $\cN$ and from the sections of the short transversal hypersurface. On $\cN$ one of the flows is transversal and the other is the regular generator flow. By the inverse function theorem, compactness and embeddedness we obtain an injective coordinate system on a neighborhood of fixed positive width. We will apply this construction to an auxiliary extension of the solution obtained in \Cref{sec:exact spacetime}.

We denote by $\mathcal D_T$ the domain of \Cref{sec:past of the trapped surface}, including the unchanged regions of \Cref{sec:interior characteristic data}. We carry out the argument of \Cref{sec:exact spacetime} on a slightly larger domain, replacing the vertex by $q_{T,(3+1/4)\delta}$ and increasing the upper bound for $s$ by $1/4$. Indeed, the estimates of \Crefrange{sec:approximate solution}{sec:exact spacetime} hold up to $s=4$, the sign of the conormal at the new boundary is unchanged and the background past sets are nested by the timelike displacement of the vertex. We will restrict the solution to $\mathcal D_T$ after using the additional region to introduce a cutoff.

By transversality and the estimates relating $x$ and $\tau$, on a fixed small neighborhood of the compact outgoing hypersurface on the cylinder we have $x-x_L=O(1)$ in the region of the perturbation. In particular, $\ell=T+O(1)$ and $d=T+o(T)$. We will only compare the solutions in fixed coordinates in this neighborhood, using the varying coordinates of \Cref{sec:background estimates} elsewhere.

We recall from \eqref{amplitude and width} that $d_T^{-1}=e^{(\kappa+2\sigma)T}$. By \Crefrange{sec:cones}{sec:double null coordinates} and the relation $v=t^2s$, the map from $(x,s,\theta)$ to the cylinder coordinates has derivatives bounded by $e^{o(T)}$ at every fixed positive order. Its inverse $G$ has first derivatives bounded by $e^{o(T)}d_T^{-1}$. Indeed, by \Cref{sec:past of the trapped surface} we have bounds of $t^{-2}Q^{-1}$ for $ds=t^{-2}dv$ and $B_0^3$ for $dx,d\theta$, up to subexponential factors. By induction we obtain
\[
                       |\partial^i G|\lesssim e^{o(T)}d_T^{1-2i}\qquad(i\geq1).
\]
To see this we differentiate the identity for the inverse. The product of $l\geq2$ lower order derivatives of total order $i$ is bounded by $d_T^{l-2i}$ up to subexponential factors, and inverting the differential introduces one further factor of $d_T^{-1}$. It follows that in transforming a covariant two-tensor and its derivatives up to order six we lose at most $d_T^{-14}e^{o(T)}$, since we start with two first derivatives of the inverse and each additional derivative costs a factor of $d_T^{-2}$ up to subexponential factors.

In the original physical units we have $L(T)^2D^2\lesssim e^{o(T)}$ in this region. By \eqref{recursive} the difference between the formal metric and the background in $(x,s,\theta)$ is bounded by $e^{o(T)} tW_0B_0^{30}$ through six derivatives. Indeed, the differences of the angular part and the lapse start at positive degree, the difference of the shifts has the additional factor $Q$ in \eqref{recursive}, and the background quantities after rescaling by $D$ are bounded by $e^{o(T)}$. Here we have fixed the order of truncation.

By the choice of $N$ in \Cref{sec:exact spacetime}, both the correction in \eqref{flat} and the error estimated in \eqref{endenergy} are bounded by $e^{-10T+o(T)}$ through six derivatives in the rescaled coordinates. For the latter we use $H^2$ Sobolev embedding on the rescaled slices for each derivative through order six, recalling that $p=8$ and using the fixed enlargement in \Cref{sec:exact spacetime}. By \eqref{boost} we have $|\partial_\theta Y|\lesssim e^{o(T)}t^{-1}Q^{-1/2}$ and $L(T)^2t^2\Omega_*^2/\lambda\lesssim e^{o(T)}$. Thus we lose at most $d_T^{-8}e^{o(T)}$ for the two covariant indices and six derivatives. Combining these estimates, we obtain in the fixed cylinder coordinates
\begin{equation}
 \|g_T-g_*\|_{C^6}
 \lesssim e^{o(T)}d_T^{-14}\big(tW_0 B_0^{30}+d_T^{-8}e^{-10T}\big)=o(1),
 \label{fixedcollar}
\end{equation}
where $g_T$ denotes the solution of \Cref{sec:exact spacetime} in the original physical units. Indeed, $14(\kappa+2\sigma)+30\mu<1-m$ and $22(\kappa+2\sigma)<10$. This estimate also holds if we first multiply the difference by a cutoff with bounded derivatives up to order six in $(x,s,\theta)$.

We now construct an auxiliary metric in order to define the optical functions. In the perturbed region we multiply $g_T-g_*$ by a smooth function of $s-(3-\phi(x))$ equal to one up to $1/16$ and zero from $3/16$ onwards. We end this construction in the angular region where the difference already vanishes. Before the pulse and elsewhere on this side of the initial hypersurface we keep the background metric. If necessary, we also introduce a cutoff in cylinder time outside the smaller fixed neighborhood needed for the optical functions. By the preceding observation \eqref{fixedcollar} still holds and the metric on $\mathcal D_T$ in this neighborhood is unchanged.

We extend the resulting tensor difference across the outgoing hypersurface in fixed smooth tubular coordinates. For instance, if the tensor is given for $r\geq0$, we define the extension for $r<0$ as a linear combination of the values at $-ir$, $1\leq i\leq b+1$, with coefficients satisfying
\[
                  \sum_{i=1}^{b+1} c_i(-i)^l=1\qquad(0\leq l\leq b).
\]
The corresponding Vandermonde matrix is invertible. We take $b=46$ in view of \eqref{fixed T regularity}. Using smaller fixed tubular neighborhoods, cutoffs and a partition of unity, we obtain an extension matching all derivatives up to order $b$ and bounded in $C^6$ independently of $T$. Adding back the background metric gives a Lorentzian metric by \eqref{fixedcollar}. We only use this extension to define coordinates and do not require the vacuum equations to hold in the extended region.

We verify that the outgoing hypersurface remains null with the prescribed parametrization even in the region where the cutoff varies. In the coordinates of \Cref{sec:exact spacetime} we have $q=s'$ and the hypersurface is given by $x=x_L$. Since the shift vanishes there and $w$ vanishes to first order, the double null form of the approximate metric gives
\[
      g_{qq}=g_{qA}=\partial_xg_{qq}=0,\qquad g_{xq}=(g_*)_{xq}
                \quad\text{on the face}.
\]
These identities hold for both metrics and are therefore preserved under the interpolation. This includes the identity for the transversal derivative, since the difference of the $g_{qq}$ components vanishes on the hypersurface. Consequently
\[
 \nabla_{\partial_q}\partial_q
          =(\partial_q\log|g_{xq}|)\,\partial_q .
\]
Thus the change from $q$ to the affine parameter is the same for the two metrics. Outside this coordinate neighborhood the statement follows from agreement with the background. The transversal hypersurface and the data at the corner are unchanged.

Using the two null geodesic flows for the auxiliary metric, we keep the initial labels and transport the angular coordinates along $E_3$. We denote the resulting map to the cylinder by $F_T$. We now use the notation $(u,v,y)$ of \Cref{sec:characteristic problem}, so $u=0$ is the outgoing hypersurface with $v=w$ and $b=0$ there, and $v=0$ is the transversal hypersurface. By \eqref{fixedcollar}, continuous dependence for the geodesic equations and transversality, we obtain a fixed rectangle $\mathcal R$ contained in a slightly larger regular coordinate neighborhood for all $T$ sufficiently large. We choose its transversal width within the last annulus and the unchanged neighborhood of the corner, and its final $v$ value slightly beyond the prescribed final section.

We compare the pullback of the solution on $\mathcal D_T$ with the local solution on $\mathcal R$ by means of \eqref{framepair}. On the intersection $\mathcal R\cap F_T^{-1}(\mathcal D_T)$ the two solutions have the same restrictions of $\varphi$ to $u=0$ and of $\psi$ to $v=0$, by the constraints in \Cref{local proof} and the common choice of initial frame. By \Cref{sec:past of the trapped surface} each generator in this intersection is included all the way back to the corner. We split the energy integral along the portion of $B_-$ which meets this rectangle. By the choice of the transversal width the part below $B_-$ is contained in the last annular region of \Cref{sec:interior characteristic data}. Both solutions agree there with the background by uniqueness before the perturbation. Thus the difference has zero flux through the portion of $B_-$ entering the estimate above $B_-$. The other past boundaries in this rectangle are the two initial null hypersurfaces.

We use the principal matrices of the solution on $\mathcal D_T$, divided by the corresponding $h$. For an outward causal conormal $n$ nonnegative on future directed causal vectors, we write $n_i=n(E_i)$ and $n_S=(n_1,n_2)$. Then
\[
                 n_3,n_4\geq0,\qquad n_3n_4\geq|n_S|^2 .
\]
By \cite{CCTW} the diagonal blocks in the Bianchi flux are $n_3I,n_4I$ and the off-diagonal block has norm $|n_S|$. The pure transport equations have no mixed terms. Thus the flux through the upper boundary, the future sides of the rectangle and the unchanged boundary of the past set is nonnegative. For the latter boundary we use its description by achronal Lipschitz graphs. Even at points of tangency we can apply the Gauss--Green formula to the intersection of sets of locally finite perimeter, since almost every normal to the reduced boundary comes from one of these sets.

Denoting the difference of the two solutions of the frame system by $Z$, the symmetric principal matrices by $A^\nu$ and the intersection by $\mathcal O$, we estimate the terms with derivatives of the local solution multiplied by coefficient differences by $C_T|Z|$. The symbol at $d(u+v)$ is positive definite with lower bound $c_T>0$. Summing over the angular charts and integrating with weight $a=e^{-A(u+v)}$, we obtain
\[
 (Ac_T-C_T)\int_{\mathcal O}a|Z|^2
       +\int_{\partial^*\mathcal O} a\, Z^\top A^\nu n_\nu Z\leq0 .
\]
Here $\partial^*$ denotes the reduced boundary, with outward unit conormal in an auxiliary smooth metric, and $C_T$ includes derivatives of the density and the partition of unity. The incoming flux vanishes by equality of the prescribed traces. Taking $Ac_T>C_T$ proves equality of the two solutions on the whole intersection.

We can therefore take $\mathcal D_T\cup F_T(\mathcal R)$ in the original cylinder, with interiors taken relative to the initial hypersurfaces, and use the pushforward of the local vacuum solution on the added portion. Indeed, the frame determines the metric, so the two metrics agree on the entire intersection. This union is Hausdorff as a subspace of the cylinder. The auxiliary extension used to define the optical functions plays no further role in the solution.

We note that the transition map on the intersection is an isometry between regular metrics. In particular, in local coordinates we have
\[
 \pp_i\pp_j F_T^\alpha
   =\Gamma^k_{ij}(\text{short})\,\pp_k F_T^\alpha
    -\Gamma^\alpha_{\beta\gamma}(\text{long})\circ F_T\,
       \pp_i F_T^\beta\,\pp_j F_T^\gamma .
\]
For each fixed $T$, the solution of the local characteristic problem is smooth, since the initial data are smooth. The auxiliary metric is $C^{46}$ and hence its geodesic flow is $C^{45}$. In particular, the construction of the two optical functions by the null geodesic flows, the change of angular coordinates and inversion of the resulting local diffeomorphism give at least a $C^2$ map on the intersection. By \eqref{fixed T regularity}, the Christoffel symbols of the metric in the second coordinate system are $C^{50}$. If the isometry $F_T$ is $C^l$, $2\leq l\leq40$, the right hand side of the preceding identity is $C^{l-1}$. Thus $F_T$ is $C^{l+1}$, which by induction gives a $C^{41}$ transition map. On the common rectangle we recover exactly the local solution with the $C^{30}$ convergence established above.

Finally, a past directed causal curve from the trapped sphere cannot leave $\mathcal D_T$ through its upper boundary. On the added rectangle both optical functions are nonincreasing towards the past, $u+v$ is a time function and the spatial speeds are bounded on the smaller compact rectangle. Thus a past directed causal curve there either reaches an initial hypersurface or enters $\mathcal D_T$, in which case the previous argument applies. At the ends we restrict the enlarged construction to the prescribed length of the outgoing hypersurface. The added portion therefore includes the remaining data without supplying any additional information to the sphere. It remains to verify the geometric properties of the background used in this construction, which we do in \Cref{sec:past of vertex}.
\hfill$\square$

\subsection{The boundary of the past of the vertex in the background solution}\label{sec:past of vertex}
It remains to justify that the generators of the ingoing null cones in the angular region under consideration stay on the boundary of the causal past of the vertex all the way up to $\cN$. We used this property in \Cref{geometry section,sec:characteristic domain}. We work in the contracting disk and use the full radial graph coordinate of \cite{I}, since we only need low order estimates here. The horizon and the coefficients in the matrix integral below are those of the limiting periodic solution. By convergence on fixed time intervals in \Cref{sec:background}, the velocity ellipsoids of the background are close to those of the limiting periodic solution in $C^2$ throughout a fixed coordinate neighborhood.

We fix a generator in the cap ending at the given vertex and denote it by $(z_*,y_*,p_*)$. Given any other causal curve, we set
\[
 \xi=y-y_*,\qquad L=z-z_*+p_*\cdot\xi,\qquad
 \phi=L-\xi^\top Q_0(\tau)\xi .
\]
Here $L$ denotes a scalar displacement. Denoting by $U_A$ the angular evolution of the limiting periodic solution, we define
\[
 Q_0(\tau)=\lambda_0\int_\tau^\infty
 U_A(l,\tau)^\top U_A(l,\tau)
     \exp\left(-\int_\tau^l\beta\right)\,dl .
\]
By the separation of the rates in \Cref{sec:cones} the integral converges. The matrix $Q_0$ is periodic, uniformly comparable to $\lambda_0 I$, and satisfies
\[
    \beta Q_0-Q_0'-A^\top Q_0-Q_0A=\lambda_0 I.
\]
We first choose $\lambda_0>0$ sufficiently small, then take the fixed neighborhood sufficiently small and the initial time sufficiently late. Finally we decrease the size of the angular cap and the interval of vertices.

By definition of $F$ every causal curve satisfies
\[
 \dot z+p\cdot\dot y\ \geq\ F(z,y,p)
\]
for every $p$. Taking $p=p_*-2Q_0\xi$ and differentiating $\phi$ along the curve, we get a lower bound for $\phi'$ given by
\[
 F(z,y,p)-F_*+\dot p_*\cdot\xi+
  2\xi^\top Q_0\dot y_*-\xi^\top Q_0'\xi .
\]
We Taylor expand $F$ about the chosen generator of the actual background. By the equations for the generator the linear terms reduce to $\beta_*L$, where $\beta_*=F_z$ on the generator. The mixed $p,y$ and $p,z$ terms in the angular quadratic part give $-2\xi^\top Q_0 A_*\xi$, and the term involving two derivatives in $p$ is bounded by $O(\lambda_0^2)|\xi|^2$. The remaining Hessian restricted to the screen is small, since $F_{\rm st}(0,y,0)=0$, the generator remains close to the pole and the two functions $F$ are close in $C^2$. Moreover, replacing $A_*,\beta_*$ by $A,\beta$ in the matrix identity introduces errors bounded by a small constant times $|\xi|^2$. We thus obtain in a sufficiently small fixed coordinate neighborhood
\begin{equation}
 \phi'\geq\beta_*\phi+c_2|\xi|^2
             -C(|\phi|^2+|\phi||\xi|) .
 \label{barrier}
\end{equation}
Indeed, we can absorb the negative quadratic contribution from the velocity Hessian by choosing $\lambda_0$ sufficiently small before shrinking the neighborhood. The same estimate holds for every generator in the smaller cap.

Consider now a future directed causal curve starting on the generator. Initially $\phi=0$ and by \eqref{barrier} we have $\phi'\geq-C|\phi|$ in the coordinate neighborhood. Thus $\phi\geq0$ as long as the curve remains there. Applying \eqref{barrier} once more, we get that $e^{C\tau}\phi$ is nondecreasing with derivative bounded below by a positive constant times $e^{C\tau}|\xi|^2$. We only use the sign of this derivative, so no exponential estimate uniform in $T$ is needed.

We next show that a curve leaving the neighborhood cannot reach the vertex. We take the angular boundary at $|\xi|=h$ and the radial boundaries at $|z-z_*|=h$ with $h$ fixed sufficiently small. If the curve reaches the angular boundary, we have
\[
 z\geq z_*-|p_*|h+c\lambda_0 h^2\geq c'\lambda_0 h^2 .
\]
Here we have taken the displacement and direction of the generator relative to the distinguished generator of the limiting periodic solution sufficiently small compared with the above fixed constants. By the same argument the curve cannot reach the inner radial boundary, and at the outer radial boundary we have at least the same positive separation. By the property of the radial function recalled in \Cref{sec:background}, the derivative of the radial function of the limiting periodic solution along causal curves is bounded below by a strictly positive constant in a closed band at half this separation from the horizon. We use the radial function itself to define the band, passing from $z$ to this function by its positive radial derivative. By convergence on fixed time intervals, the velocity ellipsoids on the band are uniformly close for all sufficiently late times and the sign of the derivative is preserved. Since the outer boundary of the disk is strictly outgoing, the curve cannot return to the vertex.

It follows that a causal curve from a point on the generator to its vertex stays in the coordinate neighborhood. Since $\phi=0$ at the vertex, the preceding monotonicity gives $\xi=0$ and $\phi=0$ along the entire curve. Thus the only such curve is the generator itself. In particular, there are no timelike curves joining these points and no two distinct generators in the sector intersect. Together with \eqref{gram} and transversality, this gives a smooth embedded portion of the boundary of the past. By the local description of an achronal boundary as a graph, each interior point of this portion has a neighborhood in the boundary contained in the portion.

We also note that the boundaries of the pasts of two timelike separated vertices are disjoint by the push-up lemma. If two generators of a single cone intersected the same generator of $\cN$ at distinct points, the two null segments meeting transversally at the later point would give a timelike curve from the earlier point to the vertex. This proves injectivity of the projection of the section onto the generator labels of $\cN$.
Near the vertex we can also work outside the angular cap. Indeed, we take a normal neighborhood on the cylinder with a uniform bound for the spatial speeds of causal curves parametrized by cylinder time. Taking the time separation sufficiently small ensures that any causal curve starting on the short past cone stays in this neighborhood up to the time of the vertex. The usual description in a normal neighborhood then identifies the entire short cone with a portion of the boundary of the past. This gives the unchanged part of the sphere in \Cref{sec:trapping}.

\subsubsection{The choice of the outgoing null hypersurface}\label{sec:initial outgoing hypersurface}
We finally construct the spacelike sphere in \Cref{sec:characteristic domain} so that we need no additional spacelike data at the future end of $\cN$. We keep the orientation of $z$ used above and at time zero set $\xi=y-y_\Gamma(0)$. Near the distinguished generator we prescribe the section by
\begin{equation}
 z=z_\Gamma(0)-p_\Gamma(0)\cdot \xi+D_0|\xi|^2,
 \qquad D_0>\sup_\tau\|Q_0(\tau)\|+1 .
 \label{launchcut}
\end{equation}
Here $\Gamma$ refers to the actual distinguished generator. At $\xi=0$ the section is orthogonal to $\Gamma$. We use the other future directed null normal to generate $\cN$. We note that the derivative of $\phi$ relative to $\Gamma$ in this direction at $\xi=0$ is strictly positive. Indeed, it is the difference of the maximum and minimum of $\dot z+p_\Gamma\cdot\dot y$ on a nondegenerate velocity ellipsoid. The sign persists on a smaller fixed disk for a short time.

We choose $h_1<h/4$ sufficiently small so that the annulus $h_1\leq|\xi|\leq2h_1$ is contained in the coordinate neighborhood. On this annulus the radial separation of \eqref{launchcut} from the limiting horizon is bounded below by a fixed multiple of $h_1^2$ provided the displacement and direction of $\Gamma$ relative to the limiting generator are sufficiently small. We extend the section by interpolating smoothly in the increasing radial variable on the annulus to a small positive level of the radial function of the same order or slightly larger, and taking this level on the rest of the sphere. The interpolation preserves a uniform positive separation. We choose the band in the preceding argument below both this separation and the separation at the boundary of the coordinate neighborhood. The resulting sphere is contained in the interior cylinder, where the reference horizon is an embedded radial graph separated from the overlap. In particular, the sphere stays a fixed distance from the outer collar of the disk.

We have only used low derivatives in the coordinates of the limiting periodic solution. If necessary, we smooth the section in the regular coordinates of the cylinder and use an affine correction with a cutoff to preserve its value and tangent plane at the distinguished point. A sufficiently small $C^2$ error preserving these data changes $\phi$ near that point by at most a small multiple of $|\xi|^2$ and preserves the strict inequality elsewhere. We use the regular coordinates on the cylinder for higher derivatives of the maps given by the null geodesics.

We follow the null geodesics in both directions from the section for a sufficiently short fixed time $\tau_0$. By compactness and local regularity we get an embedded null hypersurface whose sections bound balls on the time slices. Its outer portion stays outside the separating band. On the central disk we have $\phi\geq|\xi|^2$ at time zero relative to $\Gamma$. By strict positivity of its initial derivative near $\xi=0$ and compactness away from zero, $\phi$ is uniformly positive on the central portion of the section at $\tau=\tau_0$ for $\tau_0$ sufficiently small. By the positive relative speed, $\Gamma(\tau_0)$ lies strictly inside this section.

For a shifted vertex we take the generator corresponding to the central direction at the vertex. By contraction of the inverse maps, the position and projective direction of this generator at $\tau_0$ converge to those of $\Gamma$ as $T\to\infty$, uniformly in the smaller interval of vertex parameters. Thus the strict positivity of $\phi$ on the future section persists for the shifted generator. No causal curve starting on this section can reach the shifted vertex, since $\phi$ stays positive as long as the curve remains in the coordinate neighborhood, and a curve leaving it cannot return. The strict initial separation gives the same conclusion in an open neighborhood of the section. This proves the property used in \Cref{sec:characteristic domain}. The phase at the distinguished intersection point, the section and $\cN$ are all independent of $T$.

In particular, it suffices to prescribe the background data on the finitely many unchanged null hypersurfaces of \Cref{sec:interior characteristic data} and the data of \Cref{sec:characteristic perturbation} on $\cN$. By first fixing $\cN$, then the angular cap and finally taking $T$ sufficiently large, all the inverse images of the cap lie in the interior of the initial disk. Only the generators in this disk have a change in the free data or in the area factor. The data on the complement agree with the background.

\subsection{Proof of the characteristic instability result}\label{char proof}

\begin{proof}[Proof of \Cref{main}]
    We fix the hypersurface $C_{\mathrm{in}}^+$ of \Cref{sec:initial outgoing hypersurface} and complete it by the null hypersurfaces in \Cref{sec:interior characteristic data}. We then fix the angular region in the construction of \Cref{sec:cones} sufficiently small. For each $T=nP$ sufficiently large we prescribe the characteristic data \eqref{data} on $C_{\mathrm{in}}^+$, leaving the data on all the other hypersurfaces unchanged. By \eqref{initial} with $k=S-1$ and \eqref{margin} we have convergence of the conformal metrics in $C^{S-1}$. The corresponding statement for the induced metrics follows from \Cref{constrained metric convergence}. In particular we can apply \Cref{local} to conclude that the characteristic developments exist in a common rectangle and converge there in $C^{30}$.

    By \Cref{sec:exact spacetime} we obtain a solution of \eqref{vacuum equations} in the region used in \Cref{sec:trapping} to construct the closed trapped surface $\mathcal S_T$. It follows from \Cref{sec:past of the trapped surface,sec:common rectangle} that this solution belongs to a development of the above characteristic data and agrees with the solution in the common rectangle on their overlap. The area of $\mathcal S_T$ is bounded above and away from zero in the rescaled metric. Returning to the original normalization \eqref{definition of scale}, we obtain the last statement of \Cref{main}.
\end{proof}

\subsection{On the regularity of the characteristic perturbation}\label{sec:sharpness}

For the pulse \eqref{data} the largest integer order at which one can obtain convergence by choosing $\sigma>0$ is $S-1$. One could try to improve the regularity by changing the profile or letting the width tend to zero more slowly. We give an obstruction to doing so which uses only a support condition and a lower bound for the energy of the shear transported by \eqref{leading transport}.

\begin{proposition}\label{localized obstruction}
In the fixed background orthonormal frame of \Cref{sec:characteristic perturbation} let $A=A(w)$ be a smooth trace-free logarithmic change of the free data along a generator of $\cN$. Assume that $A$ is supported in an interval of length at most $C D_T$ in the interior of the generator and that the corresponding energy for the linear transport of the shear satisfies
\begin{equation}\label{localized energy}
    \mathcal E_T=J(x_L,\theta)D_T\int|\partial_w A|^2\,dw\geq c>0
\end{equation}
along a sequence of generators. Here $C,c$ are independent of $T$. Then for every fixed integer $k\geq1$,
\[
                 \|A\|_{C^k}\geq \exp\big((-1+m+k\kappa)T+o(T)\big).
\]
In particular there is no convergence to zero in $C^S$.
\end{proposition}
\begin{proof}
The support condition and smoothness give vanishing of the derivatives at the left endpoint of the supporting interval. Integrating $k-1$ times from this endpoint and using \eqref{localized energy}, we get
\[
    |\partial_w A|\leq C_kD_T^{k-1}\|A\|_{C^k},\qquad
    c\leq C_kJ(x_L,\theta)D_T^{2k}\|A\|_{C^k}^2 .
\]
The result follows by taking square roots and using \eqref{area}, \eqref{width} and \eqref{rounding}.
\end{proof}

For the data in \eqref{data} the left hand side of \eqref{localized energy} is $4|E|^2$ at a fixed direction where $E\neq0$, since the components of $E_{\rm par}$ are constant along each initial generator and $\int |f'|^2=1$. By smoothness of the logarithm near the identity and of the determinant normalization on positive definite matrices, the obstruction applies to the free and induced metrics. See also \cite{CRS} for the analogous restriction on the pulses in \eqref{euler inequalities}.

\begin{remark}
    For each fixed choice of the parameters in the construction of the background solution, the same integer $S-1$ works for every smooth solution in the corresponding open set. Thus for a nonempty collection of such choices the largest common order for the above class of perturbations is $(\min S)-1$, where the minimum is taken over the collection. For any given finite $k$ one can take $S$ sufficiently large to obtain convergence in $C^k$. This last statement allows the unperturbed solution to depend on $k$.
\end{remark}

\begin{remark}
    We have not shown that an arbitrary perturbation leading to trapped surface formation has to satisfy the above support condition and \eqref{localized energy} along a sequence of generators. We leave open the optimal order of convergence for arbitrary perturbations.
\end{remark}

\subsubsection{Sobolev norms of the characteristic initial data}\label{sec:characteristic Sobolev norms}

The pointwise estimates contain the mean angular rate $m$. We now show how it disappears from the exponential rate for the Sobolev norms of the free data in \eqref{data} on the same hypersurface $C_{\mathrm{in}}^+$. We use a fixed smooth positive density and a fixed auxiliary Riemannian metric on $C_{\mathrm{in}}^+$, so that the Sobolev norms involve derivatives in all three variables $(w,y)$.

\begin{proposition}\label{null estimates}
    For any fixed integer $n\geq0$ we have
\begin{equation}
 \frac1T\log\|\widehat\gamma_T-\widehat\gamma_*\|_{H^n(\cN)}
 =-1+(n-\tfrac12)\kappa+(2n-2)\sigma+o(1).
 \label{nullsob}
\end{equation}
\end{proposition}
\begin{proof}
    We use the notation $A_T,d_T$ of \eqref{amplitude and width}. In the coordinates of \Cref{sec:characteristic perturbation} we consider the change of variables
\[
 (\theta,\xi)\longmapsto
 \big(f_T(Y_0(\theta))+t^2D_T(Y_0(\theta))\xi,\ Y_0(\theta)\big).
\]
    The absolute value of the Jacobian is $t^2D_T|\det dY_0|$. By \eqref{det}, \eqref{width} and the transversality of the intersection with $C_{\mathrm{in}}^+$, this is equal to $d_Te^{-2mT+o(T)}$ uniformly on the support of the perturbation. In particular, no derivative of $f_T$ enters the volume element. By the proof of \Cref{launch} we obtain
    \[
        \|\widehat\gamma_T-\widehat\gamma_*\|_{H^n(C_{\mathrm{in}}^+)}
        \leq A_Td_T^{-n}\big(d_Te^{-2mT}\big)^{1/2}e^{o(T)}.
    \]
    For $n=0$ we use \eqref{data} directly.

    For the lower bound we take a closed disk on which $|E|$ is bounded away from zero and an interval of positive length on which $|f^{(n)}|$ is bounded away from zero. Such an interval exists since $f$ is nonzero and compactly supported. On the product of these two sets the leading term in the derivative $\partial_w^n$ is obtained by differentiating only the profile. Each derivative falling on the frame gives an additional factor of the width, and the nonlinear terms in the exponential have an additional factor of the amplitude. Thus the size of the derivative is $A_Td_T^{-n}e^{o(T)}$ uniformly on this product. For $n=0$ we obtain the corresponding lower bound by expanding the exponential. Integrating with respect to the above volume element and taking logarithms gives \eqref{nullsob}. We note that the contribution of $m$ in the amplitude cancels with the one in the square root of the angular volume.
\end{proof}

For fixed $\sigma>0$ the zero of the affine function of $n$ on the right hand side of \eqref{nullsob}, after letting $T\to\infty$, is
\[
     n_\sigma=\frac{1+\kappa/2+2\sigma}{\kappa+2\sigma},\qquad
     \lim_{\sigma\downarrow0}n_\sigma=\tfrac12+\frac1\kappa=s_{\rm red}.
\]
Here we are comparing the exponents obtained at integer orders. We make no assertion at a fractional endpoint. For our choice $\sigma=1/(10S^2)$ the limiting exponent in \eqref{nullsob} at $n=S$ is
\[
    (S-s_{\mathrm{red}})\kappa+\frac{S-1}{5S^2}>0
\]
by \eqref{parameters}. Since the exponent is strictly increasing in $n$, the free perturbation diverges both in $H^S(C_{\mathrm{in}}^+)$ and in $H^{j_0}(C_{\mathrm{in}}^+)$. We emphasize that this computation only concerns the free data on the outgoing null hypersurface. We will compare the Sobolev norms of the spacelike initial data on $\Sigma$ in \Cref{sec:comparison of topologies}.

\section{The spacelike initial value problem}\label{Cauchy section}

\subsection{The construction of spacelike initial data}\label{sec:construction of spacelike data}

In the proof of \Cref{main}, we prescribed the incoming radiation on $\cN$. We now construct perturbations of the spacelike initial data on $\Sig$ giving rise to the same trapped sphere. The difficulty is that we only constructed the characteristic solution in a region containing the past of the trapped sphere up to the initial null hypersurfaces. Moreover, the $C^{30}$ convergence in the common rectangle of \Cref{main} is far from sufficient to obtain \eqref{mainnorm}.

Our strategy is to first construct a spacelike ball $B_a$ in the regular part of the characteristic development such that the trapped sphere belongs to the future domain of dependence of $B_a$. We then extend the induced data on $B_a$ by solving the constraint equations in an annulus and solve the Cauchy problem backwards to $\Sig$. We point out that the length of the time interval on which we solve the backwards problem is bounded independently of $T$. For this construction the low order convergence of \Cref{main} suffices. We return to the higher order estimates on $B_a$ in \Cref{sec:higher order estimates}.

We recall that we have translated $\tau$ so that $\tau=0$ corresponds to a fixed sufficiently late cycle boundary. In particular, the disk in the original initial hypersurface corresponds to $\tau=-A$, where $A$ is independent of $T$. We denote by $B_\tau$ the closed ball on the $\tau$ slice bounded by the intersection of this slice with the outgoing null hypersurface $\cN$ generated by the sphere through the distinguished point. Here and below we take the component containing the center.

We first recall the following facts concerning the construction of the characteristic solution.
\begin{enumerate}
\item The generators of the past cones corresponding to the support of the perturbation intersect $\cN$ at $\tau=o(1)$, uniformly in the angular variable. Indeed, by the contraction established in \Cref{sec:cones,sec:double null coordinates,sec:past of vertex}, the points of intersection converge to the point where the distinguished ray intersects $\cN$ transversally at $\tau=0$. Moreover, the width of the support on each generator is bounded by $t^2D_T=e^{-(2\sigma+\kappa)T+o(T)}$, and the free data are unchanged away from these generators.
\item The domain $\cD_T$ on which we carried out the comparison contains a neighborhood of $\pT$, and every past inextendible causal curve from this neighborhood reaches the initial hypersurfaces. For any sufficiently small $a>0$ fixed independently of $T$, the intersection of $\cN$ with $\{\tau=a/2\}$ has a neighborhood disjoint from the region of the background used to define $\cD_T$. This follows from \Cref{sec:past of vertex}, taking $\tau=a/2$ as the future cut. By transitivity of the causal relation the same holds for all later cuts of $\cN$. The subsequent restriction at the upper boundary of $\cD_T$ preserves this property.
\item By \Cref{sec:common rectangle}, in a fixed neighborhood of the initial hypersurface we have $F_T\to F_*$ in $C^1$, where $F_*$ denotes the coordinate map of the background. The vacuum solution $g_T^{\,s}$ of the characteristic initial value problem in these coordinates agrees with the pullback of the solution constructed by comparison wherever both are defined. Moreover, by smooth local existence and \Cref{local}, $g_T^{\,s}$ is smooth for each $T$ and converges in $C^{30}$ on a fixed rectangle. We only used the auxiliary metric of \Cref{sec:common rectangle} in the construction of $F_T$.
\end{enumerate}

We work in double null coordinates $(u,v,y)$, where $\cN=\{u=0\}$, $v$ is affine along its generators, and $\pp_u y=0$. We take $v=0$ at the initial corner. By rescaling the affine parameter on each generator we can assume that $\tau=0$ on $\cN$ corresponds to $v=v_0$, for some constant $v_0>0$. We rescale the ingoing parameter by the reciprocal factor. Since this change of coordinates is smooth and independent of $T$, all the exponents in \Cref{sec:characteristic perturbation} remain unchanged. We first work on a slightly longer regular portion of $\cN$ ending at $v=V>v_0$. We will take the final cut of the prescribed data to be $\tau=a$, which need not be a constant $v$ section. This is possible since the only requirement at the future end in \Cref{sec:past of vertex} is the strict separation recalled above. We can fix the earlier cuts and the data at the corners before choosing $a$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm,>=stealth]
\fill[black!3] (0,0) rectangle (10,4.3);
\fill[black!10] (0,0) rectangle (10,1.8);
\draw[black,->] (0,0)--(10.45,0) node[right]{$u$};
\draw[black,->] (0,0)--(0,4.65) node[above]{$v$};
\draw[black,dashed] (0,1.8)--(10,1.8);
\draw[black,dotted] (3.34,0)--(3.34,4.3);
\node[below] at (3.34,0){$U/3$};
\node[below] at (10,0){$U$};
\draw[black,line width=3pt] (0,2.58)--(0,2.9);
\node[left,black] at (0,2.74){perturbation};
\node[left] at (0,1.8){$v_0-d_0$};
\draw[black,very thick] (0,3.72) .. controls (1.8,2.35) and (2.25,1.6) .. (3.34,1.36) .. controls (5,1) and (8,.75) ..(10,.45);
\fill[black] (0,3.72) circle (.058);
\node[right,black] at (.3,3.83){$\partial B_a$};
\node[black] at (5,2.95){$\tau_*=a$};
\draw[black,->] (4.85,2.66)--(3.12,1.5);
\node[black] at (7.3,1.34){unperturbed region};
\node[black] at (7.55,3.66){region of local existence};
\end{tikzpicture}
\caption{The hypersurface $\tau_*=a$ intersects $C_{\mathrm{in}}^+$ to the future of the support of the perturbation and agrees with the unperturbed hypersurface in the interior.}\label{fig:cut}
\end{figure}

\subsubsection{The induced data on the ball $B_a$}\label{sec:data on the ball}
We set $\tau_*=\tau\circ F_*$. We have that $\pp_u\tau_*$ and $\pp_v\tau_*$ are strictly positive on $\cN$, since the two null normals are future directed and the shift vanishes there. In particular, both derivatives are bounded from below by a positive constant in a fixed neighborhood of $\{u=0,v=v_0\}$. Taking $U>0$ sufficiently small, and then $a>0$ sufficiently small depending on $U$, we can write the level set $\tau_*=a$ as a smooth graph
\[
              v=V_a(u,y),\qquad 0\leq u\leq U .
\]
Moreover, for some $d_0>0$ independent of $T$, we have
\begin{equation}
   \tau_*\leq 2a,\quad U/3\leq u\leq U
                 \quad\Longrightarrow\quad v\leq v_0-2d_0 .
 \label{inner}
\end{equation}
Indeed, $\tau_*(u,v_0,y)\geq cu$, so this follows from the upper bound for $\pp_v\tau_*$ by taking $2a<cU/3$ and then $d_0$ sufficiently small.

We claim that in a neighborhood of the inner boundary of this graph both the metric and the identification of the two coordinate systems agree with those of the background. By uniqueness for the characteristic initial value problem we have agreement of the metrics for $v\leq v_0-d_0$, since the data coincide in this region. To see that the coordinate maps also agree, we consider the optical function $v_*=v\circ F_*^{-1}$ of the background. In the interior of $\cN$, every point where the auxiliary metric may differ from the background lies on a null generator of the background issuing from $v_*=v_0+o(1)$ on $\cN$. These are precisely the curves along which $x$ varies and $(s,\theta)$ are fixed in \Cref{sec:double null coordinates}. Since $v_*$ is nondecreasing along these curves, the region $v_*\leq v_0-d_0$ is unchanged, including after the restriction at the upper boundary. Thus the optical functions and the transport of the angular coordinates of the background solve the same equations in this region as those defining $F_T$. The claim follows by uniqueness and \eqref{inner}.

We also have to check that the perturbation cannot reach the complement of the coordinate neighborhood on the side of the center before $\tau=2a$. Indeed, the above generators start at $\tau=o(1)$ and have bounded coordinate speeds on the fixed compact region in question. In particular, writing $u_*=u\circ F_*^{-1}$, we have $|du_*/d\tau|\leq C$ up to the first exit from the coordinate neighborhood. Taking $2Ca<U/4$ and using agreement before the perturbation, we obtain an open region of agreement in \eqref{inner}.

We can therefore take the data induced by $g_T^{\,s}$ on the graph $v=V_a(u,y)$ and the original data on the remaining part of $B_a$. The resulting data are smooth up to $\partial B_a$, satisfy the vacuum constraint equations, and converge to the original data in $C^{30}\times C^{29}$. We emphasize that we use the fixed map $F_*$ to identify the graph with a subset of $B_a$. In particular this last estimate does not involve higher derivatives of $F_T$.

\subsection{The domain of dependence of the spacelike hypersurface}\label{sec:spacelike domain}

\subsubsection{The future domain of dependence}
We first show that $\pT$ and a neighborhood thereof are contained in the future domain of dependence of the interior of $B_a$. In the part of $\cD_T$ corresponding to the annulus of \Cref{sec:construction of spacelike data}, we define
\[
  \widetilde\tau=\tau_* \circ F_T^{-1}.
\]
We extend $\widetilde\tau$ by $\tau$ on the side of the center, which is well defined by the agreement proved in \Cref{sec:data on the ball}. Since $F_T\to F_*$ in $C^1$ and the coordinate neighborhood extends beyond the annulus by a fixed amount, $\widetilde\tau$ is defined throughout the required portion of $a/2\leq\tau\leq2a$. Moreover, it is $C^1$ close to $\tau$ and hence temporal there. Its level set $\widetilde\tau=a$ in this region coincides with the portion of the graph of \Cref{sec:data on the ball} in $\cD_T$, with the same induced data.

Consider now a past inextendible causal curve from $\pT$, or from a sufficiently small relatively compact neighborhood thereof. We claim that this curve reaches $\tau=2a$ and then $\tau=a/2$ unless it has already intersected the graph. Indeed, by \Cref{sec:characteristic domain} the only possible past boundaries are the inner initial hypersurfaces and $\cN$. The former are strictly to the past of the time interval under consideration, while the portion of $\cN$ with $\tau\geq a/2$ is excluded by \Cref{sec:construction of spacelike data}. A past directed causal curve cannot exit through the upper, final or lateral boundaries by the signs established in \Cref{sec:characteristic domain}. Since $\widetilde\tau-a$ has opposite signs at $\tau=2a$ and $\tau=a/2$, respectively, the curve intersects the interior of $B_a$.

For each fixed $T$ the intersections are in fact contained in a compact subset of $B_a^\circ$. To see this we take a compact neighborhood of $\pT$ contained in the interior of the domain. The coordinate speeds of causal curves parametrized by $\tau$ are bounded on the finite closed region under consideration, with constants allowed to depend on $T$. If the curves approached an excluded boundary, passing to a subsequence we would obtain a limiting causal curve from this compact neighborhood to the boundary. In the region of agreement this is excluded by the fact that the chronological past used in the construction is a past set, also along its null boundary by the push-up property. On the spacelike portion of the upper boundary the sign is strict, and $\cN$ is separated from the region under consideration on this time interval. Here we use the extension of the coordinate neighborhoods up to the cuts in \Cref{sec:common rectangle}.

Consequently, above the graph we may restrict the solution to the chronological past of a sufficiently small open neighborhood of $\pT$. Its intersection with the graph is relatively open with closure contained in $B_a^\circ$. In particular, we will only have to identify the two solutions across this open subset of the graph.

\subsubsection{The past domain of dependence}
We next show that solving the Cauchy problem backwards from the data on $B_a$ recovers the prescribed characteristic data, including the values along $\cN$. Consider the portion of the local characteristic solution below $\tau_*=a$ on the inner side of $\cN$, together with the unchanged region near the center. For some fixed sufficiently small $\epsilon>0$ we have agreement with the background at $\tau_*=-\epsilon$. Indeed, since $\pp_u\tau_*,\pp_v\tau_*>0$, the maximum of $v$ on this level set in the coordinate neighborhood is strictly less than $v_0$, whereas the support of the perturbation lies at $v=v_0+o(1)$. Thus we can extend this solution backwards by the background up to the initial cut of $\cN$.

A future directed causal curve starting strictly on the inner side of $\cN$ cannot cross $\cN$ since $du$ is nonnegative on future causal vectors in a neighborhood of $\{u=0\}$. Prior to the region of the local solution we use the corresponding optical function of the background. By compactness and the fact that the time function is temporal, every such future inextendible curve reaches $B_a^\circ$. Geometric uniqueness for the Cauchy problem thus gives the desired identification in the interior, by first working on compact subsets and then taking their union.

To justify the identification up to $\cN$, we use the wave coordinates of \Cref{sec:backwards Cauchy problem}. On the local solution we solve the wave map equation with target the background, taking the identity map on $B_a$ and prescribing its normal derivative to be the unit normal of the background. For this coordinate construction we extend the metric beyond the lateral boundary. Since the difference from the background is small in $C^{30}$ in fixed coordinates, we can use a bounded smooth extension followed by a cutoff. On the inner side the metric coincides with the background below the early time interval considered above. By Cauchy stability on a fixed compact time interval the wave map is $C^1$ close to the identity and admits an inverse on a slightly smaller neighborhood.

The image of the wave map stays within the region on which the backwards solution of \Cref{sec:backwards Cauchy problem} is defined. Indeed we have a fixed margin in the radial direction and at the lower end of the time interval, while the map is the identity on $B_a$, its pullback of the time function is temporal, and every point has a future directed curve to $B_a$. The metric expressed in these coordinates and the metric of \Cref{sec:backwards Cauchy problem} have the same reduced Cauchy data on $B_a$. The lapse and shift agree by the choice of the normal derivative, and the gauge equations determine the remaining normal derivatives. In the wave equation for the difference we take the principal part corresponding to the metric of the local solution in the new coordinates. The lateral boundary has the favorable sign for backwards evolution by the preceding causal argument. The energy estimate with zero Cauchy data gives equality in the interior, hence equality of all derivatives at the boundary by continuity. In particular, the auxiliary extension used to construct the wave map does not enter this uniqueness argument.

This proves the desired agreement on all of $\cN$ up to its prescribed final cut, including the portion outside the past of $\pT$. We can continue the same argument through the unchanged annular regions of \Cref{sec:interior characteristic data}. Future directed causal curves in each of the unchanged annular regions reach the corresponding annulus of $B_-$, where we have already recovered the background data. Thus smooth Cauchy uniqueness gives the original traces on the two initial null hypersurfaces of each such region. We have thus recovered the characteristic data with the prescribed values at the corners.
\subsection{Solving the constraint equations and the backwards Cauchy problem}\label{sec:backwards Cauchy problem}

In this section we extend the spacelike data of \Cref{sec:construction of spacelike data} to a larger disk in such a way that they satisfy the vacuum constraint equations and agree with the background in a neighborhood of the boundary of the disk. We then solve the Cauchy problem backwards to obtain initial data on the original hypersurface $\Sig$.

\subsubsection{The constraint equations}
Following \cite{I}, we let $\varrho=\tau+t_{\rm ext}$ in the region of overlap, where we translate the exterior time coordinate by the opposite constant to the one used for $\tau$. We recall that $[-10,10]$ is contained in the range of $\varrho$ in the overlap and that $d\varrho$ is timelike and positive on future directed causal vectors. We denote by $D_c$ the disk on the inner side of $\varrho=c$ on each time slice. By the construction of the background solution, the original initial hypersurface contains $D_4$ and the regular development contains a neighborhood of the disks $D_{-0.2}$ for $-A\leq\tau\leq a$. The horizon of the limiting periodic solution lies strictly on the inner side of the overlap. In view of the choice of $\cN$ in \Cref{sec:initial outgoing hypersurface}, we have $\overline{B_a}\subset D_{-0.6}^\circ$.

The method of localized deformation of the constraints goes back to Corvino \cite{Cor} in the time symmetric case and to Corvino and Schoen \cite{CS} and Chru\'sciel and Delay \cite{CD} for general data.

In order to apply the localized deformation result below, we need an open subset of the slice $\tau=a$ on which there are no nontrivial Killing initial data. We emphasize that it would not suffice to know that there is no global Killing field. For the limiting periodic solution, this condition is imposed in \cite{I} on each $\tau$ slice in the region
\[
                         -0.6<\varrho<-0.4 .
\]
We briefly recall why this property persists for the background solution. On any fixed translated time interval containing $\tau=0$, the normalized metric is close to the limiting metric in the required low order norms, see \Cref{sec:background}. If the property failed for a sequence of such metrics converging to the limiting metric, we could normalize the value of the corresponding Killing fields and their skew-symmetric derivative at a fixed interior point to have combined norm one. Using the transport equations for these quantities and a diagonal argument on a compact exhaustion of the open set, we would obtain a nontrivial solution on the entire open set for the limiting metric, a contradiction. Since the property is invariant under constant rescalings of the metric, it suffices to choose the cycle boundary sufficiently late and then $a$ sufficiently small.

We consider the connected open set with smooth boundary
\[
                 \Omega=D_{-0.3}^{\circ}\setminus B_a ,
\]
which contains the open set constructed above. We retain the data of \Cref{sec:construction of spacelike data} on the closed ball $B_a$. We extend their difference from the background smoothly across $\partial B_a$ and multiply by a cutoff vanishing in a neighborhood of the outer boundary of $\Omega$. In finitely many charts straightening $\partial B_a$, we use Seeley's extension operator for the half-space \cite{Seeley}. Boundedness at each nonnegative integer Sobolev order follows by differentiating the extension formula and changing variables in each term. We denote the resulting data by $z_T$ and the vacuum constraint map by $\Phi$. Thus $\supp\Phi(z_T)\subset\overline\Omega$.

Suppose that the differences of the data on $B_a$ converge to zero in $H^m\times H^{m-1}$, for some $m\geq6$. By construction the same holds for the extension, so $\Phi(z_T)\to0$ in $H^{m-2}$. We now apply \mbox{\cite[Lemma~11.5]{I}} with right hand side $-\Phi(z_T)$ and reference data the vacuum data of the background on $\tau=a$. We have verified the required local condition on Killing initial data. The smallness assumption of the lemma is at order $3.4$, and the lemma preserves the higher regularity of the data. Thus there exists a smooth correction $e_T$ satisfying
\begin{equation}
  \supp e_T\subset\overline\Omega,\qquad
  \Phi(z_T+e_T)=0,\qquad
  \|e_T\|_{H^m\times H^{m-1}}\longrightarrow0 .
  \label{repair}
\end{equation}
In particular, $e_T$ vanishes to all orders on $B_a$ by smoothness. Moreover, the corrected data agree with the background in a neighborhood of $\varrho=-0.2$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
\fill[black!3] (2.9,0) circle (2.46);
\fill[black!15] (2.9,0) circle (2.05);
\fill[black!75] (2.9,0) circle (1.12);
\draw[black] (2.9,0) circle (2.46);
\draw[black] (2.9,0) circle (2.05);
\fill[black] (4.52,.5) circle (.14);
\node[white] at (2.9,0) {$B_a$};
\draw[black] (4.74,1.6)--(6,1.6) node[right]{outer disk $D_{-0.2}$};
\draw[black] (4.62,.54)--(6,.77) node[right]{open set with no nontrivial Killing initial data};
\draw[black] (4.33,-.31)--(6,-.31) node[right]{constraint equations in $\Omega$};
\draw[black] (4.73,-1.3)--(6,-1.3) node[right]{unperturbed data};
\end{tikzpicture}
\caption{The disk on the hypersurface $\tau=a$. We solve the constraint equations in $\Omega$, leaving the data on $B_a$ and in a neighborhood of the outer boundary unchanged.}\label{fig:constraints}
\end{figure}

\subsubsection{The backwards Cauchy problem}
The time interval $[-A,a]$ may be large, but it is fixed independently of $T$. To avoid prescribing boundary data on the lateral boundary, we extend the background spacetime in a neighborhood of the disks $D_{-0.2}$ to the product of $[-A,a]$ with a closed manifold. We extend the lapse, shift and positive definite spatial metric separately so that $\tau$ remains a time function with timelike gradient. We denote the extended metric by $\bar g$. It agrees with the original solution on a slightly larger disk. On the final hypersurface we use the data of $\bar g$ outside the region where we have modified the original data.

We solve backwards in wave map gauge relative to $\bar g$ the system
\[
  \Ric(g)_{ij}-\nabla^g_{(i}W_{j)}=\Ric(\bar g)_{ij},
  \qquad W^k=g^{ij}(\Gamma(g)^k_{ij}-\Gamma(\bar g)^k_{ij}),
\]
where the right hand side is fixed. On $\tau=a$ we prescribe the lapse and shift of $\bar g$ and use the corrected second fundamental form to prescribe the normal derivative of the spatial metric. We determine the remaining first derivatives by imposing $W=0$. Since $\bar g$ itself solves the above system, Cauchy stability for quasilinear wave equations on a fixed time interval \cite{HKM} and \eqref{repair} give a smooth solution converging to $\bar g$ in $C_\tau H^m\cap C^1_\tau H^{m-1}$. The constants here are allowed to depend on the background and the initial choice of cycle boundary.

We claim that $g=\bar g$ in the exterior of $D_{-0.3}$. Indeed, since $d\varrho$ is strictly positive on future causal vectors at the separating hypersurface, the exterior is a future set for $\bar g$, and hence also for $g$ by $C^1$ closeness. The data coincide there at $\tau=a$, so the claim follows by finite speed of propagation applied backwards to the equation for the difference.

We next verify that $g$ solves the vacuum Einstein equations on the disks $D_{-0.2}$. In this region $\Ric(\bar g)=0$, so by the contracted Bianchi identity $W$ satisfies a homogeneous wave equation. At $\tau=a$ we have $W=0$ by construction, and the vanishing of its normal derivative follows from the four constraint equations and the vanishing of its tangential derivatives. Moreover, $W$ vanishes in a neighborhood of the lateral boundary by the previous claim. Consequently, $W$ vanishes throughout the region by uniqueness, proving the desired assertion.

Restricting to $\tau=-A$ and using the original data on the remaining part of $\Sig$, we obtain smooth complete asymptotically flat vacuum initial data satisfying
\begin{equation}
 \supp(h_T-h_*,K_T-K_*)\subset D_{-0.3}(-A),\qquad
 \|(h_T-h_*,K_T-K_*)\|_{H^m(\Sig)\times H^{m-1}(\Sig)}\to0 .
 \label{propagate}
\end{equation}
Indeed the two data sets coincide in an open neighborhood of the boundary where we identify them. We keep the original identification of the initial hypersurface throughout. The change to the original coordinates is smooth and fixed on the compact support of the differences, so we obtain the same convergence in these coordinates, also in the weighted norms of \Cref{sec:regularity of perturbations}. In particular, the ADM four-momentum and all other well-defined asymptotic charges remain unchanged.

\begin{remark}
By \Cref{sec:data on the ball} we can already take $m=30$ in \eqref{propagate}, which by Sobolev embedding in three dimensions gives convergence in $C^{28}\times C^{27}$. In \Cref{sec:higher order estimates} we improve the value of $m$. The above regularity suffices for the geometric arguments concerning the maximal development and the black hole region.
\end{remark}
\begin{remark}
It is important here that both $a$ and the annulus $\Omega$ were chosen independently of $T$. Had we solved the backwards Cauchy problem from a hypersurface close to $\pT$, we would have had to control the dependence of the estimates on the length of the time interval and on the geometry of the final hypersurface. In the present argument only the forward comparison of \Cref{sec:exact spacetime} takes place on such an interval.
\end{remark}

\subsection{The maximal globally hyperbolic development}\label{sec:maximal development}

We now show that $\pT$ belongs to the maximal globally hyperbolic development of the initial data of \Cref{sec:backwards Cauchy problem}. For this purpose, we first construct a Cauchy development containing $\pT$ for the data on an open subset of $\Sig$. We then use geometric uniqueness to conclude.

Fix $T$ sufficiently large. The solution of \Cref{sec:backwards Cauchy problem} is defined from the original hypersurface up to the whole disk at $\tau=a$. In the solution above $\widetilde\tau=a$ we take the chronological past of a small open neighborhood of $\pT$ as in \Cref{sec:spacelike domain}. Denote by $P$ the relatively open subset of $B_a^\circ$ where this past intersects the graph. The induced metric and second fundamental form of the two solutions on $P$ agree by construction. We take the union of the open region below the cut, $P$, and the open region above it, discarding the remaining boundary points on the cut. Local Cauchy uniqueness identifies the solutions in normal coordinates at each point of $P$. The resulting spacetime is Hausdorff. In fact, we have identified opposite sides of a single hypersurface, and any two distinct points on that hypersurface can be separated in the coordinate neighborhoods of the hypersurface itself.

By \Cref{sec:spacelike domain} every past inextendible causal curve in the upper region reaches $P$. In the lower region a past directed curve cannot cross the outer boundary, by the sign of $d\varrho$, and the spatial speeds are bounded on the fixed compact time interval. Thus every such curve reaches the original disk. We have obtained a future Cauchy development of the data on $D_{-0.2}^\circ(-A)$. 

We verify the regularity assumptions of the geometric uniqueness theorem of \cite{II}. In the upper region we have \eqref{fixed T regularity} and the $C^{41}$ change of coordinates of \Cref{sec:common rectangle}. Near $P$ the local characteristic solution is smooth for fixed $T$, as is the solution of the backwards Cauchy problem. The identification in normal coordinates there is smooth. The remaining identifications away from the perturbation agree with those of the smooth background. Thus we have a $C^{40}$ metric in a $C^{41}$ atlas and a smooth marking of the initial hypersurface, which is the entire past boundary of the one-sided development. Consequently, we can identify this development with a region of the maximal development of the restricted smooth data. The same theorem gives smoothness in local wave coordinates.

We record the following consequence of the geometric uniqueness theorem of Choquet-Bruhat and Geroch \cite{CBG} which we will also use in \Cref{sec:infinity}.
\begin{lemma}\label{local Cauchy embedding}
Let $U$ be an open subset of a smooth vacuum initial data hypersurface $\Sig$. A future development of the data on $U$ in the comparison class of \cite[Section 8.3]{II}, with Cauchy hypersurface $U$, embeds isometrically into the maximal globally hyperbolic development of the data on $\Sig$, preserving the given identification on $U$. Every past inextendible causal curve from a point of the image to the future of $U$ stays in the image up to its intersection with $U$.
\end{lemma}
\begin{proof}
    We first take $U$ connected. By \cite[Theorem~8.3]{II}, the one-sided development embeds into the maximal development of the restricted data. By the same theorem the latter is identified, preserving the marking on $U$, with the open subset
    \[
        \big\{p\in\mathcal M_T\mid (J^-(p)\cup J^+(p))\cap\Sig\subset U\big\}
    \]
    of the maximal development $\mathcal M_T$ of the full data. If $U$ is disconnected we apply this argument on each component. The images corresponding to distinct components are disjoint, since every inextendible timelike curve through $p$ intersects $\Sig$.

    For the second statement, we follow a past directed causal curve from a point in the image as long as it stays in the image and has not reached $U$. Its pullback is a causal curve in the one-sided development. If the pullback were past inextendible without reaching $U$, this would contradict the Cauchy property. If it had an endpoint in the interior, the image of a neighborhood of this endpoint would be open in $\mathcal M_T$, so that we could continue to lift the curve. Thus the curve must reach $U$ before it can leave the image.
\end{proof}

Applying \Cref{local Cauchy embedding} to the development constructed above, we conclude that $\pT$ belongs to the maximal globally hyperbolic development of \eqref{propagate}. Its area and future null expansions are preserved by the isometry.

In constructing the development we only used the open subset $P$ of the upper boundary of the lower region. To include the boundary of $B_a$ as well, we continue the reduced solution of \Cref{sec:backwards Cauchy problem} a little beyond $\tau=a$ in the auxiliary product spacetime. The sign at the boundary of the disk is favorable for forward evolution, so the homogeneous gauge equation implies that the extended solution is vacuum in the disk. We apply \Cref{local Cauchy embedding} separately to this slightly larger lower region. The two embeddings agree on their common lower region by the given identification on the initial hypersurface. We can now apply the backwards uniqueness argument of \Cref{sec:spacelike domain} to recover the prescribed free data on all of $\cN$ and the data on the remaining characteristic hypersurfaces. In particular, both constructions describe the same spacetime in the region under consideration. The characteristic data by themselves do not determine the asymptotically flat end uniquely. The construction above gives an end agreeing initially with the asymptotically flat end of the background spacetime.
\subsection{Higher order estimates for the spacelike initial data}\label{sec:higher order estimates}

In order to prove \eqref{mainnorm}, it remains to establish \eqref{propagate} for $m=S-3$. We point out that a direct application of the argument in \Cref{local proof} would require two angular derivatives of the initial data for each transversal derivative of the solution. Thus, we would lose approximately half the number of derivatives. In order to avoid this loss, we use the particular form of the data \eqref{data} to first integrate the transport equations on $\cN$ across the support of the perturbation. In this way we gain a factor of $d_T$, up to subexponential factors, which compensates for one derivative of the profile. To the future of the pulse the free data coincide with the background data, while the quantities obtained by integration need no longer agree. The main difficulty is to propagate the above gain for these quantities all the way up to the intersection with the spacelike hypersurface.

\begin{proposition}\label{high}
Let $n=S-3$. The initial data constructed in \Cref{sec:construction of spacelike data} on the closed ball $B_a$ converge to the corresponding initial data of the background in $H^n\times H^{n-1}$ as $T\to\infty$.
\end{proposition}
\begin{proof}
We use the system \eqref{framepair} on the fixed rectangle of \Cref{sec:characteristic problem}. We write $F=(\varphi,\psi)$ and $\Delta F=F-F_*$, where $F$ corresponds to the smooth local characteristic solution and $F_*$ to the fixed background. In order to apply the energy estimate to the differentiated equations we first need bounds on the two initial hypersurfaces for the incoming components of all derivatives of $F$, including the transversal derivatives.

\medskip
\noindent\textit{Estimates for transport equations on $\cN$.}
On $u=0$ we write $w=v$ and use the notation $f_T,D_T$ of \Cref{sec:characteristic perturbation}, including the fixed change of affine parameter of \Cref{sec:construction of spacelike data}. We set
\[
 A_T=t e^{-(1-m)T},\qquad d_T=t^2e^{-\kappa T},\qquad
 H=e^{2\mu T},\qquad L_j=A_T d_T^{-2-j}.
\]
In the proof of the proposition we write $A,d$ for $A_T,d_T$, respectively. We recall that the width of the pulse depends on the angular variable and is given by $\omega(y)=t^2D_T(y)=d e^{o(T)}$. By \eqref{choice}, \eqref{rounding} and $1000\mu<\kappa$ we have
\begin{equation}
 H^2d\to0,\qquad H^3L_0\to0,\qquad
                  L_n=A d^{-(S-1)}\longrightarrow0
 \label{budget}
\end{equation}
where all three quantities tend to zero exponentially in $T$.

On each generator meeting the support we distinguish the region of the pulse $0\leq\xi=(w-f_T(y))/\omega(y)\leq1$ and the region $w\geq f_T(y)+\omega(y)$ to its future. For $w\leq f_T(y)$ the solution agrees with the background on the generator. We work on a slightly larger angular neighborhood of the support so that the perturbation and the differences obtained by transport vanish near its boundary.

We estimate the source $F$ of a transport equation separately in these two regions. Suppose that in a fixed smooth atlas, for all the finitely many derivatives under consideration,
\[
 \begin{array}{ll}
 |\partial_\xi^l\partial_y^\beta F|_{\xi\ {\rm fixed}}
       \leq e^{o(T)} B H^{|\beta|} &\text{for }0\leq\xi\leq1,\\
 |\partial_w^l\partial_y^\beta F|_{w\ {\rm fixed}}
       \leq e^{o(T)} C H^{|\beta|} &\text{for }w\geq f_T(y)+\omega(y).
 \end{array}
\]
The subscripts specify the variable kept fixed when taking angular derivatives. In the estimates below, a bound on a quantity also holds for its derivatives in the indicated coordinates, with an additional factor $H$ for each angular derivative and up to a factor $e^{o(T)}$ at any fixed order. By \Cref{sec:characteristic perturbation} we have $|\partial_y^i f_T|\leq e^{o(T)}H^{i-1}$ and $|\partial_y^i\log\omega|\leq e^{o(T)}H^i$ for $i\geq1$. Thus, by the identity
\[
 \partial_y|_w=\partial_y|_\xi-
   \big(\omega^{-1}\partial_y f_T+\xi\partial_y\log\omega\big)\partial_\xi ,
\]
an angular derivative at fixed $w$ costs $d^{-1}$ in the pulse and $H$ to its future. A derivative in $w$ costs $d^{-1}$ in the pulse and costs no additional factor to its future. In the second region we may replace $w$ by $w-f_T-\omega$ without changing the bounds, by the same chain rule.

Consider a transport equation for a difference which vanishes before the pulse, with source $F$ as above. Integration along the generator bounds the absolute value of this difference by
\begin{equation}
        e^{o(T)}\begin{cases} dB &\text{in the pulse},\\ dB+C &\text{to its future}.\end{cases}
 \label{gain}
\end{equation}
Indeed, allowing also a bounded zeroth order coefficient whose derivatives satisfy the above estimates with $B=C=1$, we use $dw=\omega\,d\xi$ in the first region and integrate from $w-f_T-\omega=0$ in the second region. The claim at order zero now follows from Gronwall's inequality on intervals of bounded length. Commuting with the angular derivatives in these variables, we obtain the same coefficient for the highest order derivative of the unknown, and each angular derivative of a coefficient contributes at most one factor of $H$. We estimate derivatives along the generator directly from the rescaled equation in the first region and the original equation in the second region. This proves \eqref{gain}. For a smooth nonlinear transport equation on a bounded range the same argument applies by induction to the lower order products, provided the rescaled source and the resulting bounds for the difference are small. We emphasize that in the second region the dependence on $y$ of the lower limit of integration does not lead to an additional factor of $d^{-1}$.

\medskip
\noindent\textit{Estimates for $\varphi$ on $\cN$.}
We first prove that
\begin{equation}
       |\Delta\varphi|\leq e^{o(T)}L_0\qquad\text{on }u=0.
 \label{tracephi}
\end{equation}
By \eqref{data} and the bounds for the inverse angular map of \Cref{sec:characteristic perturbation}, the difference of the conformal metrics is bounded by $A$ in the pulse and vanishes to its future. Indeed, in the first region the profile is a fixed function of $\xi$. On this hypersurface the lapse is unchanged and the shift vanishes.

Since $A/d=o(1)$ and the background is smooth, the difference of the coefficients in \eqref{ray} is bounded by $A/d$ in the pulse and vanishes to its future. Applying \eqref{gain} to the first order system for the area factor and its first derivative along the generator, we bound both differences by $A$ in both regions. Consequently $\Delta\gamma$ is bounded by $A$ throughout, whereas $\Delta V$ is bounded by $A/d$ in the pulse and by $A$ to its future. Here we use the unscaled null structure equations, i.e. we set the pulse parameter in these equations equal to one as in \Cref{local proof}.

The difference of the angular derivatives of $V$ in the transport equation for the torsion is bounded by $A/d^2$ in the pulse and by $AH$ to its future. The difference of the connections of the sections involves one angular derivative of the metric. All the remaining terms in the difference of \eqref{tors} satisfy the same bound as the source above or are linear in the unknown difference with bounded coefficients. Applying \eqref{gain}, we obtain in both regions
\[
        |\Delta\eta|+|\Delta\underline\eta|\lesssim e^{o(T)}(A/d+AH)\lesssim e^{o(T)}A/d.
\]
Next we estimate the transversal second fundamental form $U$ and the transversal derivative of the lapse. The terms involving derivatives in the transport equations are the Gauss curvature of the sections, the angular derivative of the torsion, and the angular derivative arising from the commutator with the shift. More precisely, on $\cN$ we have $\partial_v U=2[U,V]+\partial_u V-\tfrac12\gamma^{-1}\mathcal L_{\partial_u b}\gamma$. Writing $h=\Omega^2$ and using the connection computed in \Cref{sec:remaining equations}, we obtain by angular contraction
\[
 0=2R_{1212}+h^{-1}\big(\partial_u\tr V+\tr(UV)
                                  -2h(\diver \eta+|\eta|^2)\big).
\]
By the Gauss equation this gives $\partial_u\tr V+(\tr U)(\tr V)=2h(-K_\gamma+\diver \eta+|\eta|^2)$. For the traceless part we use \eqref{shear}. Moreover, since $b=0$ we have $\pp_v Z_u=\pp_u(D_vZ)-b_u\cdot d_y Z$, where we use \eqref{shift} and \eqref{lapse} for the terms on the right hand side. In the pulse, both the difference of the Gauss curvatures and the angular derivative of the difference of the torsions are bounded by $A/d^2$. To its future the respective bounds are $AH^2$ and $AH/d$. The undifferentiated coefficients are bounded. Thus, by \eqref{gain},
\[
       |\Delta U|+|\Delta Z_u|\lesssim e^{o(T)}\begin{cases}A/d &\text{in the pulse},\\ AH/d &\text{to its future}.\end{cases}
\]
The frame on $\cN$ is determined algebraically by the metric of the sections, and the connection coefficients are determined by the quantities estimated above and first tangential derivatives. To estimate the incoming components of the curvature we use the Riccati, Gauss, curl and two Codazzi equations of \Cref{local proof}. In the first region we obtain at most $A/d^2$. In the second region the largest term is the angular derivative of the difference of the transversal second fundamental forms, which is bounded by $AH^2/d\leq A/d^2$ by \eqref{budget}. The other extreme component of the curvature does not enter $\varphi$. This proves \eqref{tracephi}.

\medskip
\noindent\textit{Estimates for the transversal derivatives on $\cN$.}
We set $\varphi_j=\partial_u^j\varphi|_{u=0}$ and $\psi_j=\partial_u^j\psi|_{u=0}$. We claim that
\begin{equation}
   |\Delta\varphi_j|\leq e^{o(T)} L_j,\qquad |\Delta\psi_j|\leq e^{o(T)}\begin{cases}L_j&\text{in the pulse},\\ HL_j&\text{to its future}\end{cases}\qquad(0\leq j<n).
 \label{jets}
\end{equation}
For $j=n$ we only need the first estimate. For instance, on $0\leq\xi\leq1$ it reads $|\partial_\xi^l\partial_y^\beta\Delta\varphi_n|\leq e^{o(T)}H^{|\beta|}L_n$. We prove these bounds for every fixed finite number of derivatives in the variables introduced above. Thus at each step of the induction we may use the preceding step with one additional tangential derivative. All constants may depend on $S$.

We have already proved the first estimate for $j=0$. To prove the second one, we use that the second equation in \eqref{framepair} reduces to a transport equation along $v$ on $\cN$, since $b=0$. The angular term involves derivatives of $\varphi_0$, and its coefficients depend only on the frame. In particular we do not prescribe the other extreme curvature component as free data. By \eqref{tracephi}, up to terms linear in the unknown difference with bounded coefficients, the difference of the sources is bounded by $d^{-1}L_0$ in the pulse and $HL_0$ to its future. The initial values agree, so \eqref{gain} gives the desired bound for $\Delta\psi_0$. More precisely, for the undifferentiated equation we use the uniform bounds from the local solution. After commuting the equation with the derivatives in the above variables, the highest derivative of the unknown occurs linearly with bounded coefficient. In the first region the factor $\omega$ cancels the loss arising from a derivative in $w$. In the second region we use $HL_0=o(1)$ to estimate the lower order products. The bounds for the differentiated equations now follow by induction.

Suppose we have obtained \eqref{jets} up to order $j$. Solving the first equation in \eqref{framepair} for $\partial_u\varphi$ and commuting with $\partial_u^j$, we obtain an expression for $\varphi_{j+1}$. The angular derivative of $\Delta\psi_j$ satisfies
\[
 |\partial_y\Delta\psi_j|\lesssim e^{o(T)}\max\{d^{-1}L_j,H^2L_j\}=e^{o(T)}L_{j+1}
\]
by \eqref{budget}. To estimate the terms where a derivative falls on a coefficient, we note that a product of $q$ differences with total transversal order at most $j$ contributes at most $L_jL_0^{q-1}$ from the factors $L_i$. There is at most one ordinary angular derivative. In the second region, for $q\geq2$, we have $H^{q+1}L_0^{q-1}\leq1$ for $T$ sufficiently large by \eqref{budget}. The remaining factors are derivatives of the fixed background or smooth functions with bounded coefficients in the above variables. This proves the first estimate at order $j+1$.

For $i=j+1<n$ we commute the second equation with $\partial_u^i$. The coefficient of the angular derivative of $\psi_i$ is $b|_{u=0}=0$. Since $b$ and $M^A$ are algebraic functions of the frame in $\varphi$, the unknown $\Delta\psi_i$ occurs only linearly, without derivatives, in the difference of the terms $P_2$. The angular derivative of $\Delta\varphi_i$ in the source satisfies
\[
                              |\partial_y\Delta\varphi_i|\lesssim e^{o(T)}\begin{cases}d^{-1}L_i&\text{in the pulse},\\ HL_i&\text{to its future}.\end{cases}
\]
When a derivative falls on the shift, the remaining angular derivative acts on $\Delta\psi_l$ with $l<i$. In the second region its bound is $H^2L_l\leq L_i$. If the differentiated shift is itself a difference, we use the preceding product estimate. We estimate differences of coefficients multiplying derivatives of the background in the same way. Since the initial differences vanish at the earlier cut, \eqref{gain} gives the desired estimate for $\Delta\psi_i$ in both regions. This concludes the induction.

Each tangential derivative in the original coordinates introduces at most a factor $d^{-1}$ in both regions. Consequently,
\begin{equation}
  \max_{|\beta|\leq n}\|\partial^\beta\Delta\varphi\|_{L^\infty(u=0)}
           \lesssim e^{o(T)}L_n=o(1),\qquad
  \partial^\beta\Delta\psi|_{v=0}=0 .
 \label{fullinitial}
\end{equation}
Here $\beta$ includes derivatives in both null directions and both angular directions. Only the components appearing in \eqref{fullinitial} contribute to the initial fluxes. The two derivatives in the curvature account for the difference between $n$ and $S-1$. Indeed, by \eqref{margin},
\[
 L_n=A_Td_T^{-(n+2)}=A_Td_T^{-(S-1)}\leq e^{-0.29T/S}.
\]
Since $S$ is fixed, this decay absorbs all the constants and subexponential factors in \eqref{fullinitial}.

\medskip
\noindent\textit{The energy estimates.}
We write $Z=F-F_*$ in the remainder of the proof. We commute the symmetric system \eqref{framepair} with coordinate derivatives of order at most $q\leq n$ in fixed charts. Assuming that $\|F\|_{C^l}$ is uniformly bounded and $\lfloor(q+1)/2\rfloor\leq l$, we claim that the right hand sides of the commuted equations for the difference satisfy
\[
                 |\mathrm{source}|\ \leq C_q\sum_{|\beta|\leq q}
                                      |\partial^\beta Z|.
\]
Indeed, in the commutators with the principal part the total number of derivatives is at most $q+1$. Each factor has at most $q$ derivatives and at most one factor has more than $l$ derivatives. If this factor is a derivative of the difference, we use the $C^l$ bounds on the remaining factors. Otherwise we decompose it into the corresponding derivative of the background and the derivative of the difference. In the term containing the derivative of the background, at least one of the other factors is a difference, by the mean value theorem applied to the coefficients. We obtain the same bound for the differences of coefficients multiplying derivatives of the smooth background and for the algebraic source terms. In particular the source contains no derivative of order $q+1$.

We sum the energy identities for the commuted equations using the weight of \Cref{local proof}. The first derivatives of the principal matrices are bounded, derivatives of the fixed angular cutoffs give lower order terms, and the changes of the local frames are fixed rotations as in \Cref{local proof}. The initial fluxes tend to zero by \eqref{fullinitial}. Absorbing the spacetime error terms by the weight, we obtain uniformly on subrectangles
\begin{equation}
 \sum_{|\beta|\leq q}
 \left(
  \sup_u \|\partial^\beta Z_\varphi\|_{L^2_{v,y}}^2+
  \sup_v \|\partial^\beta Z_\psi\|_{L^2_{u,y}}^2
 \right)=o(1).
 \label{fullflux}
\end{equation}
Taking the full fixed interval in the integrated null variable, we apply Sobolev embedding in three dimensions on these null hypersurfaces, also to the transversal derivatives controlled by \eqref{fullflux}. We obtain $Z\to0$ in $C^{q-2}$ on the rectangle. In particular, all Sobolev constants are taken on domains of fixed size.

We can start with $l=8$ by the $C^{30}$ estimates for the local solution and the formulas for its frame, connection and curvature. Taking $q=\min(2l,n)$ and replacing $l$ by $q-2$ after each application of the estimate, we reach $q=n$ in finitely many steps. At each step the preceding estimates for the lower derivatives guarantee that the constants are independent of $T$. Smoothness for each $T$ justifies the commutations.

Finally, we integrate the same weighted identities in the region below the graph $\tau_*=a$, restricting to $0\leq u\leq U$ and taking the whole angular sphere. The other future boundary has nonnegative flux. By $C^0$ convergence, the conormal $d\tau_*$ is uniformly timelike for the local solution. Thus, on the graph we control the $L^2$ norms of \emph{both} components of all spacetime derivatives up to order $n$. More precisely, letting $\mathcal G_a=\{\tau_*=a,\ 0\leq u\leq U\}$ and denoting by $\mathbb A$ the symmetric principal symbol of \eqref{framepair}, we have
\[
   \mathbb A(d\tau_*)\geq c I,\qquad
   \sum_{|\beta|\leq n}
   \int_{\mathcal G_a}\!\!
       \langle\mathbb A(d\tau_*)\partial^\beta Z,\partial^\beta Z\rangle
                     \,dA_{\mathcal G_a}=o(1).
\]
Here the smooth positive density on the graph is uniformly equivalent to the flux density. The estimate follows with the same initial fluxes and the same weight as in \eqref{fullflux}. Restricting to the fixed graph preserves these bounds. The induced metric depends algebraically on the frame, and the second fundamental form involves at most one additional derivative. Using the product rule and the $C^{n-2}$ estimates for the lower derivatives, we conclude that the data converge in $H^n\times H^{n-1}$ on the graph. The data on the remaining part of $B_a$ are unchanged, which completes the proof.
\end{proof}

Applying \eqref{propagate} with $m=n=S-3$ we obtain \eqref{mainnorm}. In particular, by Sobolev embedding in three dimensions the differences of the data converge to zero in $C^{n-2}\times C^{n-3}$. We do not claim optimality of the orders obtained in passing to spacelike initial data.
\section{The black hole region and the proof of \texorpdfstring{\Cref{ext}}{the spacelike instability result}}\label{black hole section}

\subsection{Future null infinity of the perturbed spacetime}\label{sec:infinity}

Let $\mathcal M_T$ denote the maximal globally hyperbolic development of the initial data on $\Sig$ constructed in \Cref{sec:backwards Cauchy problem}. In order to complete the proof of \Cref{ext}, it remains to show that the trapped surface $\pT$ belongs to the interior of the black hole region of $\mathcal M_T$, and to establish past completeness.

Since $\Sig$ is noncompact, the existence of the trapped sphere $\pT$ already implies future null geodesic incompleteness by the singularity theorem of Penrose \cite{Pen65}. In order to prove \eqref{black hole statement}, we have to show that no point on $\pT$ can send a signal to future null infinity. We will not need to assume completeness of future null infinity for the perturbed spacetime.\footnote{For the unperturbed spacetimes, $\mathcal I^+$ is incomplete both in Bondi time and in the sense of Shlapentokh-Rothman \cite{SRsurvey}. Whether Christodoulou's completeness criterion holds remains open.}

We first explain which portion of future null infinity we consider. The fact that the initial data coincide in a neighborhood of spatial infinity allows us to identify an early portion of $\mathcal I^+$ in the two spacetimes. Clearly, even in Minkowski spacetime there are points which cannot send a signal to a given early portion of $\mathcal I^+$. For this reason we consider \emph{all} regular continuations of this portion of $\mathcal I^+$. As in \cite{I}, we only consider ordinary points of $\mathcal I^+$, excluding a possible last cut.

\subsubsection{Existence of an initial portion of future null infinity}
Let $K\subset\Sig$ be a compact set containing the support in \eqref{propagate} in its interior. The original and perturbed initial data coincide on $\Sig\setminus K$. We recall that for every compact $K'\supset K$ in $\Sig$, a sufficiently early portion of the asymptotic end of the background, together with a thin neighborhood on the physical side, lies in the future domain of dependence of $\Sig\setminus K'$. Indeed, the outgoing optical time is nondecreasing along future directed causal curves in this neighborhood and is bounded from below at the points where curves from $K'$ enter the neighborhood, see \cite[Section~3]{I}. On each earlier compact interval of optical time we can restrict to a sufficiently thin neighborhood lying to the future of $\Sig$. This argument concerns the physical points of the background. In the case of a static end the assertion follows directly from the outgoing Schwarzschild region.

By \Cref{local Cauchy embedding} these domains of dependence embed with their pasts down to $\Sig$ in $\mathcal M_T$. The embeddings agree on their common domains by the identification on $\Sig$. We thus obtain in $\mathcal M_T$ an early portion of the end with the same conformal estimates as for the background. In particular, for every compact set $Q\subset I^+(\Sig)$ in $\mathcal M_T$,
\begin{equation}
   J^+(Q)\ \text{misses a sufficiently early physical band of the end}.
   \label{avoid}
\end{equation}
Indeed, by global hyperbolicity $J^-(Q)\cap\Sig$ is compact, so we may take $K'$ to contain both $K$ and this set. A causal curve from $Q$ to the above portion of the end could be continued to the past through $Q$ to a point in $K'$, contradicting the domain of dependence property.

We also verify that points approaching the conformal boundary of this early portion leave every compact subset of $\mathcal M_T$. Consider a sequence of such points in a fixed compact interval of the outgoing optical time $u_o$. We can follow these points backwards, at fixed sufficiently small $y$, along the incoming null hypersurfaces to any prescribed earlier interval. Indeed, on the intervening compact interval we have $Ny=0$ and $Nu_o$ bounded from below by a positive constant for small $y$, where $N$ is the null vector field introduced in the description of the end in \cite{I}. If the sequence remained in a compact subset of $\mathcal M_T$, the intersections of the causal pasts of these points with $\Sig$ would lie in a fixed compact set $K'$, which we may enlarge to contain $K$. Taking the earlier interval corresponding to this $K'$ gives the same contradiction as above. This proves the required separation of the conformal boundary from the physical interior.

\subsubsection{The black hole region}
Following the conformal description of null infinity introduced by Penrose \cite{Pen63}, we consider conformal extensions $E$ of $\mathcal M_T$ along the end just constructed. We require that the identification of the physical spacetime agree with the preceding one in a neighborhood of a common sufficiently early portion of the end. Each point of future null infinity under consideration must lie on a generator which extends as an embedded segment back to any sufficiently early common interval and a little beyond the point to the future. It suffices to have a conformal extension in a neighborhood of this compact segment. More precisely, following the comparison class of \cite[Section~3.5]{I}, we impose the following conditions.
\begin{enumerate}
\item The extension is Hausdorff and the identification of the physical neighborhood is injective. The defining function $y$ is $C^2$, positive in the interior and vanishes to first order on the boundary. The conformal metric $\bar h=y^2g$ extends continuously and nondegenerately to the boundary, where $\grad_{\bar h}y$ is future directed, null and tangent to the generators.
\item The boundary traces are $C^1$. In regular coordinates near the boundary the Christoffel symbols of the conformal metric in the interior satisfy $\bar\Gamma=O(y^{-1/2})$ on compact intervals. The coordinates have two derivatives up to the boundary on the physical side. For the argument below the weaker estimate $\bar\Gamma=o(y^{-1})$ suffices.
\end{enumerate}
In particular these conditions hold for smooth asymptotic ends. We point out a consequence of the conformal normalization that we will use in \Cref{sec:invisibility}. Even if the conformal extension is given only on a neighborhood of the above segment, a sequence of interior points converging to a point of this segment leaves every compact subset of $\mathcal M_T$. Indeed, take coordinates including $y$ near the limit point and take a fixed interior point $q$ a short distance to its timelike past. By continuity of $\bar h$, we can choose $q$ so that the straight coordinate segments from $q$ to the points $q_i$ of the sequence are uniformly timelike for $\bar h$ when parametrized by $y$. Thus, denoting by $d_g$ the time separation function of the physical spacetime, we have
\[
   d_g(q,q_i)\ \geq\ c\int_{y(q_i)}^{y(q)}\frac{dy}{y}\ \longrightarrow\infty.
\]
This proves the assertion by finiteness and continuity of the time separation in a globally hyperbolic spacetime. By compactness the same conclusion holds when the limiting point varies in a compact portion of the boundary.

For the early portion of the end in the Wide case, we obtain the bound on the Christoffel symbols from the estimates of \cite{I} by evaluating $\bar\Gamma(V,V)$ on an open set of timelike directions in a fixed frame and using polarization. We will not use the Einstein equations on the boundary.

For the definition of the black hole region and event horizon relative to a fixed future null infinity, see Hawking and Ellis \cite{HE}. Here we allow all the continuations described above.

For each such $E$ we denote by $\Vis_E$ the set of points of $\mathcal M_T$ from which there exists a future directed timelike curve with endpoint at an ordinary point of future null infinity of $E$. We define the visible region $\Vis$, the black hole region $\Breg$ and the event horizon $\mathcal H^+$ by
\begin{equation}
       \Vis=\bigcup_E\Vis_E,\qquad
       \Breg=\mathcal M_T\setminus\Vis,\qquad
       \mathcal H^+=\partial_{\mathcal M_T}\Breg .
 \label{visibility}
\end{equation}
In particular we do not need to assume existence or uniqueness of a maximal conformal extension. If we fix one extension $E$, we may also make the above definitions using $\Vis_E$ in place of $\Vis$. The early portion constructed above is nonempty and can be reached along timelike curves from nearby interior points by transversality of the timelike cones. Moreover, $\Vis$ is an open past set. Indeed, it suffices to stop a timelike curve to infinity at an interior point and use openness of the chronological relation.

In the next section we exclude causal curves from $\pT$ to any of the above points of future null infinity, without any assumption on the extent of the continuation to the future. We only consider endpoints connected along their generators to the given asymptotically flat end with the regularity specified above.

\subsection{The trapped surface is contained in the black hole region}\label{sec:invisibility}

For results on the nonvisibility of weakly trapped surfaces under global assumptions at the conformal boundary, see the works of Chru\'sciel, Galloway and Solis \cite{CGS} and Chru\'sciel, Galloway and Ling \cite{CGL}. In our case, we consider the first point of contact on a compact two-dimensional section in the physical spacetime. In particular, we do not need to assume that the causal relation is closed at future null infinity.

\begin{lemma}\label{escape}
Let $Q\subset I^+(\Sig)$ be a compact spacelike two-surface without boundary in a globally hyperbolic spacetime satisfying the null convergence condition. Assume that \eqref{avoid} holds and that both future null expansions of $Q$ are nonpositive. Then there is no future directed causal curve from $Q$ to an ordinary point of future null infinity as in \Cref{sec:infinity}.
\end{lemma}
\begin{proof}
Suppose that such a curve exists and denote its endpoint by $p$. We work in a small neighborhood of the generator through $p$. We take coordinates $(z,\theta)$ on the boundary such that $\theta=0$ corresponds to this generator, $z$ increases along the generators, and $p=(z_p,0)$. We choose $z_0<z_p<z_1$ so that a physical neighborhood of the lower cut is disjoint from $J^+(Q)$ by \eqref{avoid}. We take $r>0$ sufficiently small so that the closed region $z_0\leq z\leq z_1$, $|\theta|\leq r$ lies in the coordinate neighborhood. Fixing $z_p<b<z_1$ and choosing $C>0$ sufficiently large so that $z_0+Cr^2>b+1$, we consider
\[
                      \rho=z+C|\theta|^2-Dy .
\]
On the boundary we have $N(z+C|\theta|^2)>0$, where $N=\grad_{\bar h}y$. Since $N$ is future directed and null, it follows that for $D$ sufficiently large $d\rho$ is timelike and positive on future directed causal vectors. If the coordinates obtained by following the generators are only $C^1$, we first approximate $z+C|\theta|^2$ in $C^1$ on the boundary by a $C^2$ function, with error sufficiently small to preserve all the strict inequalities. We extend this function to the interior before subtracting $Dy$. Thus, after restricting to a sufficiently small neighborhood, we have a $C^2$ temporal function with bounded first and second coordinate derivatives.

We restrict to the region given by
\[
 0<y\leq\epsilon,\qquad z_0\leq z\leq z_1,\qquad |\theta|\leq r,\qquad \rho\leq b.
\]
By the choice of $C$ and $b$, this region does not meet the sides $|\theta|=r$ or $z=z_1$ for $\epsilon$ sufficiently small. The side $z=z_0$ is disjoint from $J^+(Q)$. Taking $\epsilon$ smaller if necessary, the entire region is disjoint from $Q$ by compactness and the preceding observation in \Cref{sec:infinity}. The curve under consideration ends at $\rho<b$, so it must enter this region through $y=\epsilon$. Indeed $\rho$ is increasing on the final segment of the curve and a curve in the physical spacetime cannot enter through the conformal boundary. The same argument applies to any causal curve from $Q$ ending in this region at $\rho<b$.

The intersection of $J^+(Q)$ with the portion of $\{y=\epsilon\}$ under consideration is therefore nonempty. It is compact by compactness of the section in the physical spacetime, global hyperbolicity and compactness of $Q$. We let $q$ be a point where $\rho$ achieves its minimum on this intersection, and set $\rho_0=\rho(q)<b$. The point $q$ lies away from the lower and angular boundaries. We claim that no point sufficiently close to $q$ in
\[
                          \rho=\rho_0,\qquad 0<y\leq\epsilon .
\]
can be joined to $Q$ by a timelike curve. Indeed, by openness of the chronological relation we could then reach a point with $\rho<\rho_0$. By the preceding argument this would give an intersection with $y=\epsilon$ at a smaller value of $\rho$, a contradiction.

It follows by first variation that the causal curve joining $Q$ to $q$ is an achronal null geodesic segment normal to $Q$ and to the local section $F=\{\rho=\rho_0,\ y=\epsilon\}$. Moreover, the geodesic is outgoing at $q$. To see this, let $n$ be the future unit normal to the level set of $\rho$, and let $\nu$ be the unit normal to $F$ in this level set pointing towards decreasing $y$, both taken with respect to the physical metric. If the final tangent were proportional to $n-\nu$, we could move the endpoint in the direction $\nu$ within the level set to obtain a timelike curve, since $g(n-\nu,\nu)<0$. For this it suffices to vary the last short segment in a convex normal neighborhood. This contradicts the claim.

We next compute the sign of the outgoing expansion of $F$. We denote the corresponding unit normals for $\bar h$ by $\bar n,\bar\nu$, and let $k=\bar n+\bar\nu$. On the conformal boundary $N$ is a positive multiple of $\bar n-\bar\nu$ since its pairing with $\bar\nu$ is negative. Thus $-k(y)\geq c>0$ uniformly for small $\epsilon$. The induced conformal metrics of the sections are uniformly positive definite in regular coordinates. Their defining functions have bounded second derivatives and independent gradients, so $\theta_{\bar h,F}(k)=O(1+|\bar\Gamma|)=o(1/y)$. Using the transformation of the area form under the conformal change of metric, we conclude that
\begin{equation}
                  \theta_{g,F}(k)
               =\theta_{\bar h,F}(k)-2\,k(y)/y>0
 \label{outer}
\end{equation}
for $\epsilon$ sufficiently small.

On the other hand, let $l$ denote the affine tangent to the geodesic, which at $q$ is a positive multiple of $k$. With the convention $\theta(l)=\tr g(\nabla_{\cdot}l,\cdot)$, the null index inequality with endpoints free on the two surfaces gives
\begin{equation}
     \theta_{g,F}(l)-\theta_{g,Q}(l)
          +\int \Ric(l,l)\,d\lambda\leq0 .
 \label{index}
\end{equation}
For completeness, we recall the proof of \eqref{index} following \cite{I}. We take two parallel orthonormal screen fields along the geodesic and add multiples of $l$ so that their initial and final values are tangent to the corresponding surfaces. The first variation of the squared speed vanishes pointwise for each of these variations. We claim that the integral of the second variation of half the squared speed is nonnegative. Otherwise we could add to the variation acceleration a field vanishing at both endpoints such that the derivative of its pairing with $l$ equals the mean of the second variation density minus the density itself. Such a field is obtained by integration using a parallel null vector field whose pairing with $l$ equals one. The resulting second variation density would be strictly negative everywhere, yielding a timelike variation, a contradiction.

Since the derivatives of the variation fields vanish in the screen quotient, summing the two index forms gives a curvature contribution $-\int\Ric(l,l)\,d\lambda$. Differentiating the orthogonality relation at either endpoint, we obtain that the pairing of the endpoint acceleration with $l$ equals the negative of the corresponding null second fundamental form evaluated on the variation field. Thus the sum of the final boundary terms minus the initial ones is $\theta_{g,Q}(l)-\theta_{g,F}(l)$, proving \eqref{index}. In view of \eqref{outer}, the null convergence condition and the sign of the initial expansion, this gives a contradiction.
\end{proof}

Applying \Cref{escape} to $\pT$ using \eqref{avoid} and the vacuum Einstein equations, we obtain $\pT\subset\Breg$. In fact, since both future null expansions are strictly negative, we can deform $\pT$ slightly to the timelike past within $I^+(\Sig)$ to obtain another trapped surface. By \Cref{escape} no point on the deformed surface can send a causal signal to any of the ends under consideration. Its chronological future is open, contains $\pT$ and is disjoint from $\Vis$. Thus
\[
               \pT\subset\operatorname{int}\Breg,\qquad
               \Vis\ne\varnothing,\qquad \mathcal H^+\ne\varnothing ,
\]
where the last assertion follows from connectedness. The same argument applies to each individual continuation of the asymptotically flat end.

\subsection{The two topologies on the original Cauchy hypersurface}\label{sec:comparison of topologies}

We return to the comparison of the two topologies on $\Sig$ discussed in \Cref{sec:regularity of perturbations}. In order to obtain a lower bound for the higher order Sobolev norms of the perturbation, we can avoid estimating the higher derivatives of the solution of the backwards Cauchy problem. Indeed, it suffices to use the existence of the trapped surface $\pT$ and the stability of the absence of trapped surfaces in the stronger topology.

\begin{proposition}\label{gap}
Let $j$ be any finite order for which the neighborhood of the given initial data in \cite[Theorem A]{I} is open in the corresponding topology, and assume that the weighted norms of the background at this order are finite. Then there exists $c_*>0$ such that for all sufficiently large $T$,
\begin{align*}
 \|h_T-h_*\|_{H^{S-3}_{1/2}}+
 \|K_T-K_*\|_{H^{S-4}_{3/2}}&\longrightarrow0,\\
 \|h_T-h_*\|_{H^j_{1/2}}+
 \|K_T-K_*\|_{H^{j-1}_{3/2}}&\geq c_* .
\end{align*}
In particular $j>S-3$. Moreover, for any $m>j$, the corresponding norm of the difference at order $(m,m-1)$ tends to infinity as $T\to\infty$.
\end{proposition}
\begin{proof}
The convergence in the first line follows from \eqref{propagate} with $m=S-3$. By the stability of the absence of trapped surfaces, there exists a ball of positive radius about the background in the relative topology of the smooth vacuum constraint set at order $j$ such that none of the corresponding developments contain a closed weakly future trapped surface. Since our perturbed data are smooth, have the prescribed behavior at infinity and give rise to a trapped surface, they lie outside this ball. This proves the lower bound. Monotonicity of the norms on the fixed support yields $j>S-3$. Finally, denoting the sum of the two norms of the difference at order $i$ by $d_i$, we obtain by Sobolev interpolation with $\lambda=(j-S+3)/(m-S+3)$,
\[
                    c_*\leq d_j\leq C d_{S-3}^{1-\lambda}d_m^\lambda .
\]
Since $d_{S-3}\to0$ and $0<\lambda<1$, this implies $d_m\to\infty$ as claimed.
\end{proof}

\begin{proof}[Conclusion of the proof of \Cref{ext}]
It remains to prove past timelike and null geodesic completeness. Recall that the open set of \cite{I} is chosen inside the neighborhood of past completeness given by \cite[Theorem~15.1]{II}. More precisely, the reference data are fixed at order $5000$ and the smallness condition is imposed at order $1000$ in the weighted norms of \Cref{sec:regularity of perturbations}. Since $S-3>1000$ and the perturbations are supported in a fixed compact set, it follows from \eqref{mainnorm} that this strict inequality continues to hold for all $T$ sufficiently large. This proves past completeness and concludes the proof of \Cref{ext}.
\end{proof}

\begin{remark}
We do not know whether the loss of derivatives in passing from $C^{S-1}$ on $\cN$ to $H^{S-3}\times H^{S-4}$ on $\Sigma$ can be improved. A more general question is whether one can prove instability to black hole formation in a stronger topology by considering a different class of perturbations. Indeed, \Cref{localized obstruction} only applies to a particular class of pulses and we do not know whether \eqref{localized energy} is necessary for the formation of a trapped surface. In any case, determining the optimal regularity for the instability of these examples would still leave open the question of generic completeness of $\mathcal I^+$ in the weaker topology.
\end{remark}

\appendix
\section{Local existence for the characteristic initial value problem}\label{local proof}

In this appendix, we prove \Cref{local} in the double null gauge of \Cref{sec:characteristic problem}. We emphasize that the initial null hypersurfaces are fixed independently of $q_T$. We first use the local existence result of Luk and Rodnianski \cite{impulse,LR} to obtain a common region of existence for smooth approximations of the initial data. In order to pass to the limit, we prove estimates for the difference of two solutions in this region. For this purpose, we use the system of equations for the frame, the connection coefficients and the curvature components of Cabet, Chru\'sciel and Tagne Wafo \cite{CCTW}.

\subsection{The initial data and the equations for the null frame}

Recall that we fix $\Phi$ and its first derivative at the sphere of intersection. The Raychaudhuri equation along the outgoing null hypersurface is given by
\begin{equation}
 \partial_w(\Omega^{-2}\partial_w\Phi)
   =-\tfrac18\Omega^{-2}|\partial_w\widehat\gamma|_{\widehat\gamma}^{\,2}\Phi .
 \label{ray}
\end{equation}
We consider \eqref{ray} as a linear system for $(\Phi,\Omega^{-2}\partial_w\Phi)$. Commuting the system with up to eight angular derivatives and applying Gronwall's inequality we obtain continuous dependence of these quantities in $C^0_w C^8_y$. Using \eqref{ray} once more we obtain continuous dependence of $\Phi$ in $C^2_w C^8_y$. In particular, since the interval is compact, $\Phi$ remains strictly positive. For the ordinary $C^R$ norm the same argument gives control of $(\Phi,\partial_w\Phi)$ in $C^{R-1}$, as the coefficient in \eqref{ray} involves one derivative of $\widehat\gamma$. We then solve the remaining constraint equations on the two initial null hypersurfaces.

We verify the assumptions of the local existence theorem. We have bounds for six angular derivatives of $\Phi$, $\partial_w\Phi$ and $\log\Omega$, as well as bounds for $\partial_w\widehat\gamma$ and $\partial_w\log\Omega$ in $L^2_wW^{5,2}_y$. At the sphere of intersection the torsion and lapse determine the required derivative of the shift. To approximate the conformal metrics on the two initial null hypersurfaces we regularize the trace-free logarithms relative to $\mathring\gamma$. We take a common smooth value at the sphere of intersection, adding to each logarithm its discrepancy from this value with the appropriate sign, multiplied by a fixed cut-off function equal to one near the sphere. We approximate the remaining data there simultaneously and solve the constraints again. On the fixed portions of the data we take the approximation in the higher norms available there. By \cite[Theorem~3.2]{LR}, all the corresponding smooth solutions exist in a common rectangle, which we take sufficiently small to lie in the double null coordinate neighborhood of the background.

We use the notation of \Cref{sec:null equations} with $t=1$. We set $h=\Omega^2$, $N=\partial_u$, $L=\partial_v+b$, and take the following normalization of the two null vectors
\[
                  E_3=N,\qquad E_4=h^{-1}L,\qquad g(E_3,E_4)=-2 .
\]
On $u=0$ we apply the positive inverse square root of $\mathring\gamma^{-1}\gamma$ to fixed local orthonormal frames for $\mathring\gamma$. We extend the resulting frames $E_a$, $a=1,2$, by parallel transport with respect to the projected connection in the $E_3$ direction. Thus the changes of frame are given by fixed rotations which depend only on $y$. We use a finite atlas and a partition of unity on $\mathbb S^2$, so that derivatives falling on the rotations give lower order terms with fixed coefficients.

We denote by $F=(\varphi,\psi)$ the frame, connection and curvature components. More precisely, writing $\nabla_{E_i}E_k=\Gamma_i{}^j{}_k E_j$, we include the frame, $\Gamma_i{}^a{}_b$ and $\Gamma_i{}^a{}_3$ in $\varphi$, and $\Gamma_i{}^a{}_4$ and $\Gamma_i{}^3{}_3$ in $\psi$. The remaining coefficients are determined by metric compatibility. We group the null curvature components according to the four pairs of Bianchi equations
\[
 (\alpha,\beta),\quad(\beta,(\rho,\sigma)),\quad
 ((\rho,\sigma),\underline\beta),\quad(\underline\beta,\underline\alpha).
\]
Here $\alpha$ is the curvature component with two $E_4$ indices. In each pair we include the first component in $\varphi$ and the second one in $\psi$, allowing the intermediate curvature components to appear twice.

Using the weights of \cite[Appendix~A]{CCTW} and multiplying the equations by $h$, we obtain
\begin{align}
 h\,\partial_u\varphi+\sum_A M^A(F)\partial_A\psi&=P_1(F),\notag\\
 (\partial_v+b^A\partial_A)\psi+\sum_A (M^A(F))^\top\partial_A\varphi&=P_2(F).
 \label{framepair}
\end{align}
We omit the fixed smooth dependence on the coordinates. The equations for the frame follow by computing its commutators with $E_3$. In the first set of equations for the connection the differentiated connection terms cancel by our choice of parallel transport and $\nabla_{E_3}E_3\parallel E_3$. In the second set of equations we use $\nabla_{E_4}E_4=0$ and $g(\nabla_{E_4}E_3,E_4)=0$. For the curvature terms we use the symmetry of the angular operators in the Bianchi equations and the equations obtained by interchanging the null directions. In particular, commuting \eqref{framepair} with angular derivatives does not introduce either $\partial_v\varphi$ or $\partial_u\psi$. We also have $\partial_u h=h\,\Gamma_3{}^3{}_3$.

We now estimate $\varphi$ on $u=0$ and $\psi$ on $v=0$. We give the details for the first initial hypersurface. The induced connection and the frame require at most one angular derivative of the metric. The null second fundamental form tangent to the outgoing hypersurface requires one generator derivative. By the mixed null structure equations, the transport for the torsion requires one angular derivative, and the transports for the transversal second fundamental form and the transversal derivative of the lapse require at most two. We obtain the rotation of the frame along the generator by differentiating the square root defining the initial frame.

For the curvature components we use the following observations.
\begin{enumerate}
    \item The null Riccati equation determines $\alpha$ in terms of at most two generator derivatives. The Codazzi equations for $\beta,\underline\beta$ involve one angular derivative of the respective null second fundamental form and lower order terms.
    \item The Gauss equation and the curl equation for the torsion determine $\rho,\sigma$ in terms of at most two angular derivatives. We do not need to solve the Bianchi equation for $\underline\alpha$ along $u=0$, since this curvature component occurs only in $\psi$.
\end{enumerate}
Along $v=0$ we use the fixed ingoing data and the equation for the parallel frame, with the roles of the two null directions interchanged in the curvature estimates. Thus we have used at most three of the eight angular derivatives on the outgoing hypersurface. In particular the initial values of $\varphi$ and $\psi$ converge in $C^0_vH^s_y$ and $C^0_uH^s_y$, respectively, for $s=5$. For $C^{100}$ data we take $s=80$ and obtain in addition convergence in $C^{90}$ on the respective hypersurfaces. Indeed, the equation for the area factor costs one derivative, the equations for the torsion and transversal derivatives at most three more, and the curvature equations at most two additional derivatives. For derivatives in the direction of integration we use the transport equations themselves.

\subsection{Energy estimates}

In the following, all Sobolev norms are taken on $\mathbb S^2$. We first estimate the difference $D=F-F_*$ of a smooth solution and the fixed background solution. We denote by $\iota$ an upper bound for the initial differences in the two $C^0H^s$ norms above. We make the bootstrap assumption
\[
     \sup_{u,v}\|D\|_{H^{s-1}}\leq\epsilon,
\]
where $\epsilon>0$ is sufficiently small so that $h$ and the eigenvalues of the induced metric are bounded above and away from zero. We use the principal matrices of $F$ in the difference equation. We claim that after commuting the equations with up to $s$ angular derivatives, the $L^2_y$ norms of the source and commutator terms are bounded by $C\|D\|_{H^s}$ on each sphere.

Indeed, the differences of the coefficients multiply derivatives of the smooth background solution. In particular, $\partial_A F_*$ and $\partial_u\varphi_*$ are bounded in $H^s$ uniformly on the rectangle for each of the two choices of $s$. The only commutator involving a null derivative is $[\mathring\nabla^j,h]\partial_uD_\varphi$. By the first equation in \eqref{framepair}, we can bound the $H^{s-1}$ and $L^\infty$ norms of $\partial_uD_\varphi$ by $C\|D\|_{H^s}$ and $C\|D\|_{H^{s-1}}$, respectively. When all $s$ derivatives fall on $h$, we use
\[
   \|h\|_{H^s}\leq C(1+\|D\|_{H^s}),\qquad
   \|D\|_{H^{s-1}}\leq\min\{\epsilon,\|D\|_{H^s}\}.
\]
We estimate the terms involving the angular matrices and the shift similarly. In the angular integration by parts we use that the two matrices in \eqref{framepair} are transposes of each other. Derivatives falling on the cut-off functions give bounded coefficients. The only null derivative of a principal matrix occurring in the divergence is $\partial_u h$, which we have expressed algebraically in terms of $F$.

We integrate the energy identity on $[0,u]\times[0,v]\times\mathbb S^2$ with weight $e^{-\lambda_0(u+v)}$. Taking $\lambda_0$ sufficiently large, the term obtained by differentiating the weight absorbs the spacetime integral of $C\|D\|_{H^s}^2$. Since the rectangle is fixed we can remove the weight and obtain
\begin{equation}
 \sup_u\|D_\varphi(u,\cdot)\|_{L^2_v H^s}
 +\sup_v\|D_\psi(\cdot,v)\|_{L^2_u H^s}
 \leq C\iota .
 \label{angflux}
\end{equation}
In order to improve the bootstrap assumption we integrate the first equation of \eqref{framepair} in $u$ at fixed $v$ and use the second equation as a transport equation in $v$ at fixed $u$. Estimating also the commutator with $b$ in this latter equation we obtain
\begin{align*}
 \|D_\varphi(u,v)\|_{H^{s-1}}
 &\leq C\iota+C\int_0^u(\|D_\varphi\|_{H^{s-1}}+\|D_\psi\|_{H^s})(u',v)\,du',\\
 \|D_\psi(u,v)\|_{H^{s-1}}
 &\leq C\iota+C\int_0^v(\|D_\psi\|_{H^{s-1}}+\|D_\varphi\|_{H^s})(u,v')\,dv'.
\end{align*}
By Cauchy--Schwarz and \eqref{angflux}, the integral involving $\|D_\psi\|_{H^s}$ in the first estimate and the one involving $\|D_\varphi\|_{H^s}$ in the second are bounded by $C\iota$. Applying Gronwall's inequality gives $\sup_{u,v}\|D\|_{H^{s-1}}\leq C\iota$. Taking $\iota$ sufficiently small in terms of $\epsilon$ and applying a continuity argument proves the desired estimate on the entire rectangle.

We now consider the difference of two smooth solutions in this neighborhood. We repeat the estimates with $s$ replaced by $s-2$. Indeed, using the first equation to substitute for $\partial_u\varphi$ of the second solution, we see that the differences of the coefficients multiply at most one angular derivative of this solution. Thus the uniform $H^{s-1}$ bound suffices and we obtain
\[
       \|F_1-F_2\|_{C^0_{u,v} H^{s-3}_y}
        \leq C\left(\|\varphi_1-\varphi_2\|_{C^0_v H^{s-2}(u=0)}
           +\|\psi_1-\psi_2\|_{C^0_u H^{s-2}(v=0)}\right).
\]
In particular, the fields of the approximating solutions converge strongly in $C^0_{u,v}H^{s-3}_y$ and the limit depends continuously on the initial values. In what follows we first apply all differential identities to the smooth solutions. By convergence in $H^r$ we will mean convergence in $C^0_{u,v}H^r_y$.

\subsection{Recovery of the metric and uniqueness}

\begin{proof}[Proof of \Cref{local}]
    We first take $s=5$. Interpolating between the uniform bound in $H^4$ and convergence in $H^2$, we obtain convergence in $H^r$ for $r=7/2$. In order to recover two derivatives of the metric we have to avoid differentiating the extreme curvature components in the directions for which we do not have Bianchi equations.

    By the expressions for the connection in \Cref{sec:remaining equations}, the quantities
\[
 \gamma,b,h,U,V,\eta,\bhe,Z_u,\quad dZ=(\eta+\bhe)/2
\]
    are algebraic functions of $F$. In particular we recover $\gamma_u,\gamma_v,b_u$ from the definitions and \eqref{shift}. In the orthonormal frame we have $2\eta_a=\Gamma_3{}^a{}_4$ and $2\bhe_a=\Gamma_4{}^a{}_3$. The first equation in \eqref{framepair} gives the $u$ derivatives of $U,\bhe$ and the second one gives the $v$ derivatives of $V/h,\eta$ in $H^{r-1}$. To pass from frame components to coordinate components we use the commutators $[L,E_a]$ and $[N,E_a]$, which only involve the connection and first angular derivatives.

    We claim that $A=\partial_u(LZ)$ converges in $H^r$. Indeed, by \eqref{lapse} with $t=1$ and the Gauss equation, in the conventions of \Cref{sec:remaining equations} we have
\[
 A=h\left(2\eta\cdot \bhe-|\bhe|^2+R_{1212}\right).
\]
    Here we used $-\tfrac12\tr(\widehat V\widehat U)+\tfrac14\tr V\tr U=(\tr U\tr V-\tr(UV))/2$. Since $R_{1212}$ is a multiple of the middle curvature component $\rho$ in vacuum, we obtain the claim. Integrating in $u$ from the outgoing initial hypersurface and subtracting $b\cdot dZ$ gives convergence of $Z_v$ in $H^r$. This also determines $V_v$. The two mixed null structure equations give $V_u,U_v$ in terms of at most one angular derivative of the torsions and first derivatives of the lapse. Moreover,
\[
 \eta_u=2dZ_u-\bhe_u,\qquad \bhe_v=2dZ_v-\eta_v .
\]
    Differentiating \eqref{shift} in $v$ and integrating from $b|_{u=0}=0$ we obtain convergence of $b_v$ in $H^{r-1}$. We have thus obtained convergence of all first derivatives of $\gamma,b,Z,U,V,\eta,\bhe$ in $H^{r-1}$. Since $\rho$ occurs in both equations in \eqref{framepair}, both its null derivatives converge in $H^{r-1}$. In particular $A_u,A_v$ converge in this space. The definitions of the two null second fundamental forms and \eqref{shift} now give the second derivatives of $\gamma$ in $H^{r-2}$ and $b_{uu},b_{uv}$ in $H^{r-1}$.

    For the remaining second derivatives of $Z$ we use
\[
 \partial_u\partial_v(LZ)=A_v,\qquad
 L Z_{uu}=A_u-2b_u\cdot dZ_u-b_{uu}\cdot dZ .
\]
    We integrate the first equation from $u=0$ and subtract $\partial_v(b\cdot dZ)$ to recover $Z_{vv}$. We integrate the second equation along $L$ starting from $v=0$. In both cases we use the two prescribed generator derivatives of the initial lapse. Since $Z_v$ converges in $H^r$, the first equation gives convergence of $Z_{vv}$ in $H^{r-1}$. The second equation gives a uniform bound for $Z_{uu}$ in $H^{r-1}$ and convergence in $H^{r-2}$, where we allow for the derivative in the term involving the difference of the transport coefficients.

    Finally, by the equation $\Ric(L,\cdot)|_S=0$ in \Cref{sec:remaining equations} we have
\[
    \partial_v \eta=\diver(\gamma V)-d\tr V+(\tr V)\bhe-\mathcal L_b \eta .
\]
    Differentiating in $v$ and using the estimate for $V_v$ we obtain convergence of $\eta_{vv}$ in $H^{r-2}$, without differentiating the extreme curvature components. It remains to integrate
\[
      \partial_u b_{vv}=\partial_v^2\{4h\gamma^{-1}(\eta-dZ)\}
\]
    from $u=0$. We have convergence of $dZ_{vv}$ in $H^{r-2}$, and $H^{r-2}$ is an algebra since $r-2=3/2>1$. Consequently the right hand side converges in $H^{r-2}$. By the Sobolev embedding $H^{3/2}(\mathbb S^2)\hookrightarrow C^0(\mathbb S^2)$ we obtain convergence of the metric in spacetime $C^2$, including all mixed derivatives of order at most two. In particular the limiting metric solves \eqref{vacuum equations}.

    We next prove the higher regularity statement. For $s=80$ we have a uniform bound in $H^{79}$ and convergence in $H^{77}$. We claim that for every $0\leq j\leq30$, the null derivatives of $F$ of total order $j$ are uniformly bounded in $H^{79-2j}$ and converge in $H^{77-2j}$. We proceed by induction on $j$. By \eqref{framepair} we first recover the derivatives of $\varphi$ involving at least one $\partial_u$ and the derivatives of $\psi$ involving at least one $\partial_v$, with a loss of one angular derivative. To obtain the two remaining derivatives we commute the first equation $j$ times with $\partial_v$ and the second one $j$ times with $\partial_u$. The terms $\partial_v^j\psi$ and $\partial_u^j\varphi$ are already controlled, even after one more angular differentiation. When all $j$ derivatives fall on a coefficient the resulting term is linear in the unknown derivative. We estimate all the other products using the induction hypothesis.

    Thus we have linear transport equations in the $u$ direction for $\partial_v^j\varphi$ and along $L$ for $\partial_u^j\psi$, with the required initial values on $u=0$ and $v=0$, respectively. For instance, dividing the first equation by $h$ before commuting, the only term on the right hand side involving $j$ null derivatives and one angular derivative is a known matrix times $\partial_A\partial_v^j\psi$. By the first step at order $j$ we have a uniform bound for this term in $H^{79-2j}$. The same holds for the corresponding term in the second equation. Applying Gronwall's inequality we obtain the desired uniform bounds. In the difference of the transport equations the additional term
\[
             (b_1-b_2)\cdot d\,\partial_u^j\psi_2
\]
    is controlled by the uniform bound and convergence of the coefficients. The remaining terms converge in $H^{77-2j}$ by the preceding estimates, proving the claim. Since $77-2j\geq17$ for $j\leq30$, we recover convergence of the metric in spacetime $C^{30}$ by Sobolev embedding.

    It remains to verify uniqueness and continuous dependence. The frame transport equations and $C^2$ convergence of the metric identify the limiting fields with the frame, connection and curvature of the limit. For any classical solution in the class in \Cref{local}, the Cartan and Bianchi equations hold in the sense of distributions. In particular, the two transport derivatives in \eqref{framepair} are continuous in $H^{5/2}$ by the equations. The initial values entering the energy are determined by the constraint equations as above. Hence we can apply the weighted energy estimate at order zero to the difference of two solutions with the same initial data. This gives uniqueness in the fixed gauge. Applying the difference estimates and the recovery of the metric derivatives to a diagonal sequence of smooth approximations of any convergent sequence of initial data proves continuous dependence.
\end{proof}

\begin{remark}
In the above proof, we only used the local existence theorem of Luk and Rodnianski to obtain a common region of existence for the smooth approximations. In order to apply the uniqueness result in the angularly regular class of \cite{LR}, one would also have to match the initial data and verify the renormalized Bianchi equations and the auxiliary equations. We point out that in our setting the strong convergence of the first derivatives of the free data implies convergence of the weights by \eqref{ray} and convergence in $L^1$ of the squares of the shears. In particular, the initial dust measures vanish. The estimates in this appendix give continuous dependence in spacetime $C^2$ under the angular regularity assumptions of \Cref{local}. Smallness in the ordinary $C^2$ norm alone does not imply this angular regularity.
\end{remark}

\end{document}